\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.13in,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,booktabs,tikz}
\usepackage{amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{HTML}{143F57}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.65em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus 0.5ex}{1.25ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus 0.4ex}{0.9ex}
\hypersetup{plainpages=false}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\cL}{\mathcal L}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\av}[1]{\langle #1\rangle}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\tm}{T_{\rm mix}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Pgd}{P_{\mathrm{GD}}}
\newcommand{\tv}{d_{\mathrm{TV}}}

\newtheorem*{boundaryclaim}{Claim (Influence of a boundary update)}
\newtheorem*{markclaim}{Claim (Energy of a marked region)}

\hypersetup{pdftitle={The Mixing Transition of Glauber Dynamics for the Hard-Core Model on Random Regular Graphs},pdfauthor={Chengzong Zhang},pdfdisplaydoctitle=true}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{0.57in}
{\LARGE\bfseries The Mixing Transition of Glauber Dynamics\\[6pt]
for the Hard-Core Model on Random Regular Graphs\par}
\vspace{0.32in}
{\large Chengzong Zhang\par}
\vspace{5pt}
{\normalsize School of Mathematics, Nanjing University\par}
\vspace{0.48in}
{\large\bfseries Abstract\par}
\vspace{0.16in}
\begin{minipage}{0.94\linewidth}
\setlength{\parindent}{1.2em}
\noindent
We locate the transition from optimal to exponentially slow mixing
of single-site Glauber dynamics in the hard-core model on a uniformly
random $\Delta$-regular graph under worst-case initialization. The transition approaches
activity one from above as $\Delta$ grows. For every sufficiently large
fixed $\Delta$, with high probability the mixing time is
$\Theta_\Delta(n\log n)$ simultaneously for all $0<\lambda\le 1$.
For each fixed $\lambda>1$ and all sufficiently large fixed $\Delta$,
with high probability every maximum independent set is an exponentially
slow start, and the worst-case mixing time satisfies
\[
  \log T_{\rm mix} =
  \left(\log\frac{(1+\lambda)^2}{4\lambda}
  +o_\Delta(1)+o_n(1)\right)\frac{n\log\Delta}{\Delta},
\]
where $n$ tends to infinity first.

We further bracket the transition in log activity around a center
asymptotic to $4\log\log\Delta/\log\Delta$. On the slow side we
determine the leading barrier, including a regime in which it grows
as the $3/2$ power of the distance from the center. These results
rule out rapid mixing up to the tree reconstruction threshold,
a possibility raised by Chen, Chen, Chen, Yin and Zhang (FOCS 2025).

The lower bound counts configurations at a prescribed distance
outside a large independent set. For the matching upper bound we
vary the activity on the same graph. Two changes of measure express
the derivative of the log inverse spectral gap as a difference of
occupation numbers. Integrating bounds on empirical Gibbs laws
recovers the same rate. At activity one, rigidity of these laws
and estimates on insertion gradients yield the entropy inequality
that gives the optimal mixing time.
\end{minipage}
\end{titlepage}
\hypersetup{pageanchor=true}
\section{Introduction}
Consider the following Markov chain on the independent sets of a graph. Choose a vertex uniformly and, if its neighbors
are vacant, toss a fair coin to decide whether to occupy it.
On a typical large regular graph, how long does this sampler take
if its starting set can be chosen after seeing the graph? How does
the answer change if the coin is biased towards occupation?

The distinction between generating a sample and forgetting an
initial state is particularly sharp here. On random $\Delta$-regular
graphs, Chen, Chen, Chen, Yin and Zhang~\cite{brchen} proved rapid
mixing well beyond tree uniqueness. Their activity scale $\Delta^{-1/2}$
already exceeds the tree uniqueness scale $e/\Delta$ by an unbounded
factor. They raised the possibility of
rapid mixing all the way to the tree reconstruction threshold
\cite[before Theorem~1.1]{brchen}, also discussed in~\cite{brgobel}.
This threshold diverges with the degree~\cite[Theorem~2]{bst}.
Galanis and Zhang~\cite{brgz} have since given a polynomial-time
sampler throughout non-reconstruction. Their procedure constructs
the graph in stages. Does the heat bath on the completed graph
forget even an adversarial initial condition over the same range?

We show that it does not. The fair coin gives optimal-order mixing.
Any fixed bias towards occupation gives exponentially slow mixing
once the degree is sufficiently large. The obstruction can be seen
from a maximum independent set $S$. Deletions from $S$ are easy,
but to leave its vicinity the chain must also occupy vertices outside
$S$. The loss of choices inside $S$ can outweigh the gain from these
new vertices. We compute this loss and show why, to leading order,
no other obstruction costs more time.
\paragraph{Model and quantifiers.}
Let $G=(V,E)$ be uniform on simple labelled $\Delta$-regular graphs with
$V=[n]$. Fix $\Delta$ and take $n\to\infty$ along $n\Delta$ even.
High probability refers to this draw of $G$, held fixed throughout
the dynamics. Following \cite{brchen}, write $\mathcal I=\mathcal I(G)$
for its independent sets. At fugacity (activity) $\lambda>0$ the Gibbs law is
\[
 \mu(S)=\mu_{G,\lambda}(S)=\lambda^{|S|}/Z_{G,\lambda},\qquad
 Z=Z_{G,\lambda}=\sum_{S\in\mathcal I}\lambda^{|S|}.
\]
Write $\mu_\lambda=\mu_{G,\lambda}$ when the graph is clear.
Given $S_t$, the Glauber chain $\Pgd=\Pgd(G,\lambda)$ picks a uniform
$v\in V$ and puts $S'=S_t\setminus\{v\}$. If $S'\cup\{v\}\in\mathcal I$,
then $S_{t+1}=S'\cup\{v\}$ with probability $\lambda/(1+\lambda)$
and $S_{t+1}=S'$ otherwise. A blocked update gives $S_{t+1}=S'$.
We write $\Pgd(\lambda)$ when only the activity varies and $P$ when
the chain is clear.

For laws $\xi,\xi'$ put $\tv(\xi,\xi')=\tfrac12\sum_S|\xi(S)-\xi'(S)|$.
For a kernel $P$ stationary for $\mu$, let
\[
 \tm(P,\varepsilon)=\max_{S\in\mathcal I}\min\{t\ge0:
 \tv(P^t(S,\cdot),\mu)\le\varepsilon\},\qquad \tm(P)=\tm(P,1/4).
\]
As in the introduction of~\cite{brchen} we use $\le$ at the target
accuracy. All bounds also hold with $<$ as in their Section~2.1,
by using half the target error for upper bounds. We take $\min\varnothing=\infty$.
One step counts one kernel application. For reversible $P$, write
$\operatorname{gap}(P)$ for the largest constant satisfying
\[
  \operatorname{gap}(P)\Var_\mu[f]\le\mathcal E_P(f,f),\qquad
  \mathcal E_P(f,g)=\langle f,(I-P)g\rangle_\mu .
\]
Thus $\lambda$ alone denotes the activity and $\operatorname{gap}(P)$ the spectral gap.
All logarithms are natural. Subscripts on asymptotic bounds indicate allowed parameter dependence.

\subsection{The transition for fixed activities}
The distinction between $\lambda=1$ and any fixed $\lambda>1$
is a large-degree statement. The degree is fixed before the graph grows.

\begin{thm}[Fixed activities]\label{intro:fixed}
For all sufficiently large fixed $\Delta$, with high probability, simultaneously
for $0<\lambda\le1$ and $0<\varepsilon\le1/2$,
\[
 \tm(\Pgd(\lambda),\varepsilon)=\Theta_\Delta\big(n\log(n/\varepsilon)\big).
\]
For each fixed $\lambda>1$ define $I_\lambda=\log((1+\lambda)^2/(4\lambda))$.
For every $0<r<I_\lambda<R$, for all sufficiently large fixed
$\Delta$ depending on $\lambda,r,R$, with high probability
\[
 e^{r n\log\Delta/\Delta}\le \tm(\Pgd(\lambda))\le e^{R n\log\Delta/\Delta}.
\]
At time $\lceil e^{r n\log\Delta/\Delta}\rceil$ every maximum independent set has
total variation distance at least $1-e^{-\Omega_{\lambda,r}(n\log\Delta/\Delta)}$.
\end{thm}

The rate is positive since $(1+\lambda)^2-4\lambda=(\lambda-1)^2$.
Theorem~\ref{thm:critical-rate} in Appendix~\ref{sec:critical-rate} gives the same coefficient for the inverse
gap. These are leading terms as the degree increases. At an individual
fixed degree the bounds need not identify a limiting exponent.

In particular, there are graphs on which the sampler of
Galanis and Zhang~\cite[Theorem~1.1 and Corollary~1.2]{brgz} runs in
polynomial expected time but Glauber dynamics takes exponential time
from every maximum independent set. For each fixed $\lambda>1$ both
guarantees hold with high probability on the same graph once $\Delta$
is sufficiently large. The sampler changes its target as edges are
introduced. Our lower bound concerns the stationary dynamics on the
completed graph. It leaves open the time from the empty set.

\paragraph{Comparison with optimal mixing bounds.}
For the same random regular graph model, Xu~\cite[Corollary~1.2]{xu26}
uses approximate tensorization of entropy to show that, for fixed
$\Delta\ge3$ and $\delta\in(0,1)$, with high probability
\[
 \tm\le e^{O_\delta(\sqrt{\Delta})}n\big(\log n+\log\log(1/\lambda)\big)
 \quad\text{for}\quad
 0<\lambda\le\frac{1-\delta}{2\sqrt{\Delta-1}-1}.
\]
This gives order $n\log n$ as an upper bound for fixed activity
in that range. For sufficiently large fixed $\Delta$,
Theorem~\ref{intro:fixed} gives this order uniformly through activity one.
The distinction between typical and worst-case graphs matters even
at the tree uniqueness threshold $\lambda_c(\Delta)\sim e/\Delta$.
At this activity, Chen, Shao and Shi~\cite[Theorem~A]{css26} show that
the maximum mixing time over all $n$-vertex graphs of maximum degree
at most $\Delta$ is $\Theta(n^{3/2}/\sqrt{\Delta}+n\log n)$.
For sufficiently large fixed $\Delta$, Theorem~\ref{intro:fixed}
gives $\Theta_\Delta(n\log n)$ with high probability at
the same activity.

\paragraph{How far above one?}
Let $\log\lambda=a\log\log\Delta/\log\Delta$ for a fixed real $a$.
For all sufficiently large fixed degrees, mixing takes order
$n\log n$ if $a<4$ and exponential time in $n$ if $a>4$, with high
probability. Sections~\ref{overview:fast} and~\ref{overview:near}
give the finer bounds. The rate for fixed activities alone cannot
yield this conclusion because its error can exceed the barrier.

\subsection{One exponent from two calculations}
Fix $\lambda>1$ and write $b=\log\lambda$. Consider leaving a large
independent set by occupying $xn/\Delta$ vertices outside it.
Delete all edges between exterior vertices. This relaxation can only
increase the weight of a layer. After dividing by the weight of the
subsets of the starting set, the leading term in a first-moment
upper bound on the log weight, in units of $n\log\Delta/\Delta$, gives
\[
 \min_{x\ge0}\left\{x+2\log\frac{1+e^{b-x}}{1+e^b}\right\}
 =-I_\lambda .
\]
The derivative of this leading profile at zero is
$1-2\lambda/(1+\lambda)$. At $\lambda=1$ the gain from exterior
choices balances the loss of interior choices to leading order.
The leading term alone cannot locate a transition at a fixed degree.
For $\lambda>1$ the minimum is at $x=b$. Only the estimate at this bounded value
is needed. It bounds the cost of a departure layer without assuming
an exact formula for the free energy of the original graph.

For the opposite bound we vary the log activity from zero to $b$
on the same graph. The derivative of the log inverse gap measures
the difference in particle counts seen by a slow eigenfunction and
its gradient, up to a unit correction. The leading upper bound on
this difference in the same units integrates to
\[
 \int_0^b\left(\frac{2e^t}{1+e^t}-1\right)\,\dd t=I_\lambda .
\]
The integrand at $t=b-x$ is the negative derivative of the expression
in braces. What needs proof is that these two calculations constrain
the same dynamics. We use a coupling from each maximum set for the
first and bounds on empirical Gibbs measures for the second.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.05cm,y=2.35cm]
\begin{scope}
\draw[->] (0,0)--(2.80,0) node[right] {$x$};
\draw[->] (0,-0.67)--(0,0.24);
\draw[ink,very thick,domain=0:2.58,samples=65] plot (\x,{\x+2*ln((1+exp(1.5-\x))/(1+exp(1.5)))});
\draw[densely dashed] (0,-0.516532)--(1.5,-0.516532)--(1.5,0);
\node[above] at (1.5,0) {$b$};
\node[left] at (0,-0.516532) {$-I_\lambda$};
\node at (1.32,-0.91) {Exterior layer bound};
\end{scope}
\begin{scope}[xshift=7.5cm,yshift=-1.25cm]
\fill[ink!12] (0,0)--plot[domain=0:1.5,samples=48] (\x,{(exp(\x)-1)/(exp(\x)+1)})--(1.5,0)--cycle;
\draw[->] (0,0)--(2.28,0) node[right] {$t$};
\draw[->] (0,0)--(0,0.83);
\draw[ink,very thick,domain=0:1.86,samples=48] plot (\x,{(exp(\x)-1)/(exp(\x)+1)});
\draw[densely dashed] (1.5,0)--(1.5,0.635149);
\node[below] at (1.5,0) {$b$};
\node at (1.04,0.20) {$I_\lambda$};
\node at (1.08,-0.378) {Spectral response bound};
\end{scope}
\end{tikzpicture}
\caption{The two leading-order expressions at $b=\log\lambda=1.5$.
The depth on the left equals the shaded area on the right.
The curves represent analytic bounds, not simulated data.}
\label{fig:rate}
\end{figure}

\section{How a maximum independent set delays mixing}
\label{overview:slow}
Set $L=\log\Delta$, $N=n/\Delta$ and $b=\log\lambda>0$.
The natural scale of a large independent set is $NL$. To distinguish
the initial state from the set used in the count, let $X_0$ be any
maximum independent set and choose an \emph{anchor} $S\subseteq X_0$
of deterministic size $m_0$. We choose $m_0$ just below the first-moment
threshold, so that $m_0=(2+o_\Delta(1)+o_n(1))NL$ and
$|X_0\setminus S|=o_\Delta(N)+o_n(N)$. See Appendix~\ref{app:A}
for the counting estimates.

\paragraph{Counting the possible exits.}
Write $j=\lfloor bN\rfloor$ and consider
$\mathcal A=\{X:|X\setminus S|\le j\}$. For large $\Delta$ and then
large $n$, $X_0\in\mathcal A$. A single-site chain must visit layer
$j$ before it exits. The stationary mass of $\mathcal A$ is tiny:
its total weight is at most
$(1+\lambda)^{m_0}\sum_{i\le j}\binom ni\lambda^i=\exp(O_\lambda(NL))$,
whereas the partition function is at least $\exp(\Omega(NL^2))$.
What matters for escape is the weight of layer $j$ \emph{relative}
to the mass available inside the cut.

Erase the edges with both endpoints outside $S$. In this relaxed graph,
fixing an exterior set $B$ of size $j$ leaves every subset of
$S\setminus N_G(B)$ available. Dividing by $(1+\lambda)^{m_0}$ gives
the relative weight
\[
 W_j^0(S,\lambda)=\sum_{\substack{B\subseteq V\setminus S\\ |B|=j}}
 \lambda^j(1+\lambda)^{-|S\cap N_G(B)|}.
\]
One must bound this sum even when $X_0$ is chosen after inspecting
the graph. To see how this is possible, expand the weight into a
sum over occupied subsets of $S$ and count all anchors at once.
In the pairing model, the expected number of anchors contributes
only $\exp(o_\Delta(NL)+o_n(NL))$. Avoiding edges from an occupied
anchor vertex to $B$ costs a factor $e^{-j/N}$ in the upper estimate.
Summing over occupied subsets produces the ratio
$((1+e^{b-j/N})/(1+e^b))^{m_0}$. The choice of $B$ contributes the
linear term $x=j/N$ in Figure~\ref{fig:rate}.
The count in Appendix~\ref{sec:critical-rate} is uniform over anchors, giving
\[
 \log W_j^0(S,\lambda)\le
 (-I_\lambda+o_\Delta(1)+o_n(1))NL .
\]

\paragraph{From a rare boundary to a prescribed start.}
A stationary flow estimate gives some slow start in $\mathcal A$.
Obtaining the claim for \emph{every} maximum set requires an additional
step. Write $D_0=X_0\setminus S$. In the relaxed graph the vertices of
$D_0$ are isolated. Start its heat bath $Y$ from equilibrium conditioned
on $\mathcal A$ and $D_0\subseteq Y$. The conditioning event has
unnormalized weight at least $\lambda^{|D_0|}(1+\lambda)^{m_0}$.

Use the same update sites and coins for the two chains. Inductively,
\[
 X_t\cap S\supseteq Y_t\cap S,\qquad
 X_t\setminus S\subseteq Y_t\setminus S .
\]
Indeed, a legal insertion inside $S$ for $Y$ is legal for $X$.
Outside $S$, an insertion legal for $X$ is legal for $Y$ since
the latter checks only neighbors in $S$. The relaxed chain exits no later than the original chain. A union bound in the stationary relaxed process,
divided by its conditioning probability, bounds the chance of exit
by time $t$ by $tW_j^0$. This proves the slow-start conclusion at
every rate below $I_\lambda$. Lemma~\ref{lem:relax} records the coupling.

\section{Rapid mixing through and beyond activity one}\label{overview:fast}
To resolve activities approaching one, keep the edges between exterior
vertices. They contribute $-x^2/2$ to the log weight in units of $N$.
Write $\ell=\log L$, let $s>0$ solve $\log(e\Delta/s)=s/2$, and put
$h(t)=e^t/(1+e^t)$. The resulting approximation $F_1$ to the log
layer weight, given in \eqref{eq:profile}, has slope
\[
 g(x,b)=L-\log x+b-x-s h(b-x),\qquad b=\log\lambda .
\]
A decreasing interval first appears locally at the unique
$b_\star\in(0,\log(1.05))$ satisfying
\[
 \min_{1/L\le x\le4/L}g(x,b_\star)=0,\qquad
 b_\star=\frac{4\ell}{L}+O\!\left(\frac{\ell^2}{L^2}\right)
 \quad\text{(Lemma~\ref{th:turn}).}
\]
The error in this expansion exceeds the width of our bounds.
We therefore use the implicit definition throughout.

\begin{thm}[Rapid mixing]\label{main:lsi}
For all sufficiently large fixed $\Delta$, with high probability,
simultaneously for $b\le b_\star-\Delta^{-0.24}$ and $0<\varepsilon\le1/2$,
\[
 \tm(\Pgd(e^b),\varepsilon)=\Theta_\Delta(n\log(n/\varepsilon)),\qquad
 \operatorname{gap}(\Pgd(e^b))=\Theta_\Delta(1/n).
\]
For $\lambda=e^b\ge1/(2\Delta)$ in this interval and all real $f$,
\[
 \Ent_\mu(f^2)\le C_\Delta D(f),\qquad
 D(f)=\E_\mu\sum_{i\notin N[X]}\lambda(f(X+i)-f(X))^2 .
\]
Here $N[X]$ is the closed neighborhood, $X+i=X\cup\{i\}$ and
$\Ent_\mu u=\mu(u\log u)-\mu(u)\log\mu(u)$, with $0\log0=0$.
\end{thm}

On this last interval $D(f)=n(1+\lambda)\mathcal E_{\Pgd}(f,f)$.
Thus the classical log-Sobolev inequality also gives the modified
inequality $\rho_0(\Pgd)\Ent_\mu u\le\mathcal E_{\Pgd}(u,\log u)$
for $u>0$, with $\rho_0(\Pgd)\ge c_\Delta/n$ in the normalization
of~\cite{brchen}. Apply the classical inequality to $\sqrt u$ and use
$(x-y)(\log x-\log y)\ge4(\sqrt x-\sqrt y)^2$ on each edge.
Small activities below $1/(2\Delta)$ enter the time bound by coupling.
A uniform classical inequality down to zero would fail. Indeed,
for $f(X)=\one_{\{i\in X\}}$, detailed balance gives $D(f)=\mu(f)$, so
$\Ent_\mu(f^2)/D(f)=\log(1/\mu(f))$ diverges as $\lambda\downarrow0$.

\subsection{What can a slow mode see?}
A typical configuration at equilibrium may miss a set of exponentially
small mass. This is precisely where we found the slow starts above.
To handle worst-case initialization, we study the local configurations
seen under changes of measure. If $\mu F^2=1$ and $D(F)=o(n)$, sample
a configuration with law $F^2\mu$ and root it at a uniform vertex.
Resampling one uniform site costs $o(1)$ in mean square for $F$.
To retain this information in each limiting empirical law, we test
the \emph{square} of a spatially averaged resampling error.
The result in Appendix~\ref{m:rig} is that almost every limiting
empirical law satisfies the Gibbs equations on the regular tree.

The tree itself need not have a unique Gibbs measure in this range.
The useful restriction is that these laws arise from configurations
on a typical regular graph. To explain how we use this, let $p_i$
be the marginal occupation at vertex $i$ conditional on the tail
of the tree configuration. Conditioning first on vacancy at $i$
separates the branches, giving
\[
 \log\frac{\lambda(1-p_i)}{p_i}
   =\sum_{j\sim i}-\log\left(1-\frac{p_j}{1-p_i}\right).
\]
The right side measures how severely the neighbors constrain $i$.
A region of high occupation therefore requires many neighbors with
low occupation. Appendix~\ref{m:rig} controls both the size of such
a region and the products of vacancy probabilities on its boundary.
It then uses signed deviations from the homogeneous solution to rule
out even a sparse exceptional set. In the range $1/(2\Delta)\le
\lambda\le\exp(b_\star-\Delta^{-0.24})$, Theorem~\ref{th:refine}
leaves only the homogeneous tree Markov law among empirical Gibbs limits.
Through activity one the coarser Theorem~\ref{th:critical-rigidity} suffices.

\subsection{Detecting gradients missed by a uniform vertex}
Rigidity of the spins alone does not give a spectral gap. The
variation of a function might be carried by a vanishing fraction of
the vertices. For each available insertion $i$ at $X$ write
$\nabla_i f(X)=f(X+i)-f(X)$. We also allow fields $\omega_i(X)$
which need not be gradients. Put
\[
 E(\omega)=\E_\mu\sum_{i\notin N[X]}\lambda\omega_i(X)^2.
\]
For a gradient this is $D(f)$. With $\mathcal L=n(1+\lambda)(P-I)$
the square of the generator has the representation
\[
 \|\mathcal L f\|_{L^2(\mu)}^2=K(\nabla f),\qquad
 K(\omega)=(1+\lambda)E(\omega)+
 \lambda^2\E_\mu\!\sum_{\substack{i\sim j\\ i,j\notin N[X]}}
 \omega_i(X)\omega_j(X)+H(\omega).
\]
The sum is ordered. The nonnegative term $H$ adds the squared
changes in $\omega_i$ when a compatible vertex $j$ is inserted,
with weight $\lambda^2\mu(X)$.

Discarding $H$ and bounding the middle term by the bottom adjacency
eigenvalue gives only $K/E\ge 1+\lambda+\lambda\lambda_{\min}(A_G)$.
This explains the $\Delta^{-1/2}$ scale of the direct spectral
estimate in~\cite{brchen,brgobel}. At activity one the resulting
lower bound is negative. Our argument uses the cost $H$ of changing
the field between configurations. Cutting off a gradient can destroy
the identity of its mixed differences. The discrete Hodge identity
\eqref{df:hodge} keeps track of this defect as a squared curl.

\paragraph{Large coordinates.}
Normalize $E(\omega)=1$. At any $X$, only a small fraction of sites
can carry a coordinate much larger than the root mean square.
The set of those sites can change with $X$. Repartitioning it
after each update could therefore consume the energy we seek to
bound. Appendix~\ref{m:field} uses local partitions of sparse sets
and freezes the selected blocks during each comparison. Forest
and single-cycle inequalities on these blocks give the sparse
support estimate of Theorem~\ref{df:main}.

\paragraph{Spread coordinates.}
For the remaining coordinates we can take a local limit after
normalizing by the field norm at the configuration. We sample the
configuration in proportion to this squared norm times $\mu$.
The spin limit is homogeneous by the preceding rigidity argument.
To compare fields before and after a local insertion, we record
their values under local modifications of the configuration.
Appendix~\ref{app:transfer} proves that the auxiliary information
in this record can be removed on legal insertion events.
A tree inequality then bounds the limiting energy from below.
The degree-independent forest estimate of Appendix~\ref{app:tree}
is used here to keep the constants under control as the degree grows.

Together the two estimates imply $K(\omega)\ge c_\Delta E(\omega)$
on the finite graph. For a gap eigenfunction, $K(\nabla f)/E(\nabla f)$
is the gap of $-\mathcal L$. This proves a discrete gap of order $1/n$.

\subsection{Why the time is of order \texorpdfstring{$n\log n$}{n log n}}
Using this gap with the smallest stationary probability would give
only a quadratic upper bound at fixed activity. Appendix~\ref{m:entropy}
instead considers a minimizer of $D(f)/\Ent_\mu(f^2)$ along a hypothetical
sequence where this quotient vanishes. The gap rules out degeneration
to a constant. The Euler equation bounds the ratio of the values of
$f$ at adjacent configurations. Two further steps are essential.

First, marking sites with probabilities proportional to the squared
relative gradients lets us choose smoothing regions from a fixed
set of marks. This controls nearby second differences. Second, we
average a squared gradient coordinate conditionally over a ball and
take its square root. The energy bound for the result has coefficient
\emph{one} on the energy outside the ball. On summation this term
cancels the distant second differences at finite $n$. A larger
coefficient would leave a term with no uniform bound. The remaining
truncated form contradicts Proposition~\ref{br:compact}. This yields
the entropy inequality of Theorem~\ref{main:lsi}.

For a density $h$ with $\mu h=1$, the entropy lost in one update
is at least the average conditional entropy over sites. The latter
controls $D(\sqrt h)/(n(1+\lambda))$. Thus entropy contracts by a
factor at most $1-c_\Delta/n$ per step. Initial entropy is $O_\Delta(n)$
in this activity interval, giving the claimed mixing bound.
Appendix~\ref{m:entropy} also proves the matching time lower bound,
including the small-activity regime where the stationary particle
count can be much smaller than the number of initially occupied
sites not yet visited.

\section{Why the geometric rate is sharp}\label{overview:rate}
An upper bound for $\lambda>1$ must rule out a slower mechanism anywhere
on the graph. We do this by tracking how fast the inverse gap can grow
from its value at activity one. Fix the graph throughout. Write
$\gamma_n(b)=n(1+e^b)\operatorname{gap}(\Pgd(e^b))$.
In the Rayleigh quotient of $-\mathcal L$, unnormalized vertex masses
are $e^{b|X|}$ and the conductance of the insertion edge from $X$
to $X+i$ is $e^{b(|X|+1)}$.

\subsection{Two ways to sample a slow mode}
Take a minimizing eigenfunction $f$ with $\mu f=0$ and $\mu f^2=1$.
The denominator and numerator of its Rayleigh quotient induce
two probability laws on configurations,
\[
 \rho(X)=\mu(X)f(X)^2,\qquad
 \sigma(X)=\frac{\mu(X)}{\gamma_n(b)}
 \sum_{i\notin N[X]}e^b\big(f(X+i)-f(X)\big)^2.
\]
The first selects configurations where the eigenfunction is large.
The second selects lower endpoints of edges where it changes.
At almost every $b$,
\begin{equation}\label{eq:response-main}
 \frac{\dd}{\dd b}\log\frac1{\gamma_n(b)}
 =\E_\rho |X|-\E_\sigma |X|-1 .
\end{equation}
Indeed, the Rayleigh quotient at fixed $f$ bounds the gap from above
with equality at the chosen parameter. At differentiability points
their derivatives agree. Centering cancels the derivative of the
optimal additive constant, and the extra particle in the edge
conductance gives the $-1$. Comparing weights shows that the log gap
is locally Lipschitz. Thus we can integrate even if the minimizing
eigenspace changes dimension.

Both laws fit the empirical Gibbs argument. For $\rho$ this follows
from $D(|f|)\le\gamma_n(b)$. For $\sigma$, the square root of the
density relative to $\mu$ is the length of the normalized insertion
gradient. The reverse triangle inequality bounds the change in that
length by the change of the vector. Its surviving coordinates cost
second differences, and a coordinate is lost only at a site in its
closed neighborhood. The algebraic identity for $K$ bounds the total
cost at fixed $\Delta$ and bounded activity. This argument does not
require a positive uniform gap above activity one.

\subsection{The width of the occupancy interval}
At $\lambda>1$ we no longer require that the
two empirical laws coincide. It suffices that their possible occupation
numbers lie in a common short interval. For fixed $B>1$ and
$1\le e^b\le B$, Lemma~\ref{lem:critical-band} bounds the mean
root occupation $p$ in every limiting component by
\[
 L-O_B(\log L)\ \le\ \Delta p\ \le\
 2h(b)L+O_B(\log L).
\]
The upper endpoint comes from bounding the mass of sites with high
occupation. Simply retaining all these sites would admit too many
internal edges. The proof retains them at random, with probability
slightly larger than their occupation divided by $h(b)$ when there
is slack. The excess pays for the remaining internal edges in the
random graph estimate. On the other sites, testing the tree recursion
against vacancy products gives the lower endpoint and controls the
remaining contribution to the upper endpoint.

Insert the upper endpoint for $\rho$ and the lower one for $\sigma$
in~\eqref{eq:response-main}. Proposition~\ref{r:ode} makes the
integration uniform by applying it to the positive part of
$N^{-1}\log(1/\gamma_n)-N^{-1/2}$. Only parameters where
$\gamma_n<e^{-\sqrt N}$ then require a bound. Starting at $b=0$ with
Theorem~\ref{main:lsi}, we get, for each fixed $b>0$,
\[
 \frac{\log(1/\gamma_n(b))}{NL}
 \le \int_0^b(2h(t)-1)\,\dd t
       +O_B\!\left(\frac{1+b\log L}{L}\right)+o_n(1).
\]
The integral is $I_{e^b}$. Passing to the discrete update clock and
then to total variation adds only $O_B(\log n)$ to the unscaled
upper bound. This matches the cost of escape from a maximum set
in Section~\ref{overview:slow}. The argument identifies the
exponential rate without assuming that every slow mode is described
by a single exterior count.

\section{The barrier just above the transition}\label{overview:near}
For $0\le b\le\log(1.05)$ define the depth of the decreasing
part of the profile by
\[
 \mathcal B_\Delta(b)=\int_0^{0.09}[-g(x,b)]_+\,\dd x,
 \qquad [z]_+=\max\{z,0\}.
\]
The cutoff includes the entire decrease near the origin in this range.
Put $v_*=\Delta^{-1/3}L^{-2/3}$.

\begin{thm}[Slow mixing and the barrier]\label{main:slow}
There are absolute $K,c>0$ such that for all sufficiently large
fixed $\Delta$, with high probability, the following hold simultaneously.
\begin{enumerate}
\item For $K v_*\le v\le 0.01/L$ and $b\ge b_\star+v$, writing $P=\Pgd(e^b)$,
\[
 \tm(P)\ge\exp(cN\sqrt L\,v^{3/2}),\qquad
 \operatorname{gap}(P)\le\exp(-cN\sqrt L\,v^{3/2}).
\]
\item For $b_\star+\Delta^{-0.24}\le b\le\log(1.05)$, the following estimate
holds uniformly for both $Q=\tm(\Pgd(e^b))$ and
$Q=1/\operatorname{gap}(\Pgd(e^b))$:
\[
 N^{-1}\log Q=(1+o_\Delta(1))\mathcal B_\Delta(b)+o_n(1).
\]
For $v=b-b_\star\ge \Delta^{-0.24}$ with $Lv\to0$,
$\mathcal B_\Delta(b)=(4/3+o_\Delta(1))\sqrt L\,v^{3/2}$.
\end{enumerate}
\end{thm}

\paragraph{What remains between the bounds.}
The rapid and exponential guarantees leave
$(b_\star-\Delta^{-0.24},b_\star+K v_*)$ unresolved.
From $b_\star+K v_*$ up to $b_\star+\Delta^{-0.24}$ we have an exponential
lower bound without a matching coefficient. The proof requires no
monotonicity of the mixing time in the activity.
The guarantee from each maximum set in Theorem~\ref{intro:fixed}
does not extend by this argument to the full slow window.

The fast-side margin absorbs the $O(\Delta^{-0.241})$ error in
Theorem~\ref{th:refine} because $-g_b\ge L/3$ near the minimum.
On the slow side, the layer error per unit $N$ in Lemma~\ref{fine:layer}
is $O((\Delta L)^{-1/2})$. Equating this scale with $\sqrt L\,v^{3/2}$
gives $v_*$.
\subsection{Why the same slope controls both bounds}
For $b>b_\star$ in the range of part 2, let $x_-<x_+$ be the two zeros
of $g$ in $(0,0.09)$. The chain must pass the layer at $x_+$ to leave
the region containing the layer at $x_-$. Their log weight difference
in units of $N$ is approximately
$F_1(x_-,b)-F_1(x_+,b)=\mathcal B_\Delta(b)$.
This time we need a lower estimate on the inner layer as well as
an upper estimate on the outer one. To count a target layer $j$,
give the anchor vertices activity $\exp(b+(i-j)/N)$ at intermediate
layer $i$. Increasing this activity as exterior vertices are added
compensates for the loss of available anchor vertices. The insertion
ratios then telescope to the required precision (Proposition~\ref{r:insert}).

For the reverse inequality, differentiate the depth. The terms
involving derivatives of the endpoints vanish by stationarity, leaving
\[
 \mathcal B_\Delta'(b)=\log(x_+/x_-).
\]
This is also the width of the interval of possible values of
$L+b-\log x$ for $g(x,b)\le0$ in $(0,0.09)$. The connection to the
spectral argument is quantitative. For $0\le b\le5\ell/L$,
Theorem~\ref{th:refine} assigns each nonhomogeneous empirical Gibbs
limit a number $M\in(0,0.04]$ satisfying
\[
 g(M,b)\le C\Delta^{-0.241},\qquad
 \Delta\Pr(o\in X)=L+b-\log M+O(\Delta^{-0.242}).
\]
A small increase in $b$ absorbs the first error. When the gap is
small, localization of the gradient excludes the homogeneous
component under $\sigma$. Under $\rho$ such a component can only
lower the upper estimate on occupation. Thus the difference in
\eqref{eq:response-main}, divided by $N$, is bounded above by the
width at the shifted activity up to a small error. Appendix~\ref{sec:barrier}
integrates this estimate and treats larger $b$ using the coarser
occupancy bound.

\newpage
\paragraph{Origin of the power law.}
At the minimum $x_*\sim2/L$ for $b=b_\star$ we have
$g_{xx}\sim L^2/4$ and $-g_b\sim L/2$. For $v=b-b_\star>0$ with $Lv\to0$,
Taylor expansion gives $x_\pm=x_*\pm(2+o_\Delta(1))\sqrt{v/L}$.
The width is therefore asymptotic to $2\sqrt{Lv}$. Integration
from zero to $v$ gives the factor $4/3$ in Theorem~\ref{main:slow}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.35cm]
\fill[ink!13] (-1,0) -- plot[domain=-1:1,samples=61] (\x,{\x*\x-1}) -- cycle;
\draw[->] (-1.55,0)--(1.72,0) node[right] {$y$};
\draw[->] (0,-1.16)--(0,1.14);
\draw[ink,very thick,domain=-1.38:1.38,samples=75] plot (\x,{\x*\x-1});
\node[above right] at (1.48,.58) {$y^2-1$};
\node[above right] at (-1,0) {$-1$};
\node[above left] at (1,0) {$1$};
\node[fill=ink!13,inner sep=1pt] at (0,-.46) {$4/3$};
\end{tikzpicture}
\caption{The limiting shape of the slope. Write $x=x_*+2y\sqrt{v/L}$.
Then $2g(x,b_\star+v)/(Lv)\to y^2-1$ for bounded $y$ as
$\Delta\to\infty$ and $Lv\to0$. The shaded area gives the leading
coefficient of the barrier after rescaling.}
\end{figure}

\paragraph{Guide to the proofs.}
For Theorem~\ref{intro:fixed}, follow the first two lines below.
The arrows indicate which estimates feed into the next step.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Target & Proof dependencies\\
\midrule
Fast mixing through one & $(\mathrm{C},\mathrm{E},\mathrm{J})\to\mathrm{F}\to\mathrm{G}$\\
Fixed-activity rate and starts &
$(\mathrm{A},\mathrm{B.1\!-\!B.4},\mathrm{F},\mathrm{H.1})\to\mathrm{I}$\\
\midrule
Extended fast interval & $\mathrm{C}\to\mathrm{D}\to\mathrm{F}\to\mathrm{G}$\\
Slow lower bound & $\mathrm{A}\to\mathrm{B.1\!-\!B.7}$\\
Near-critical rate & $(\mathrm{B},\mathrm{C},\mathrm{D},\mathrm{F},\mathrm{H.1\!-\!H.3})\to\mathrm{H.4}$\\
\bottomrule
\end{tabular}
\end{center}
For the first two lines use the restriction in Appendix~F.1 and
the first-moment bound \eqref{r:first} in B.4. The fixed-activity
argument skips D, the short-layer estimate in B.6 and the exclusion
of homogeneous gradient mass in H.2.

\paragraph{Research process.}
The statement at the end of the paper describes my contributions,
the use of AI and the scope of the Lean verification.
\clearpage
\appendix
\section{Random regular graphs and large independent sets}\label{app:A}
We establish simultaneous graph events for the layer arguments.
All comparisons between the pairing and simple graph models are
at fixed degree. Throughout the appendices $N=n/\Delta$,
$L=\log\Delta$, $\ell=\log L$ and $\log(e\Delta/s)=s/2$.

\subsection{Large independent sets and the cost of choosing an anchor}\label{sec:overlap}
Write $m_0=\lfloor(s-\Delta^{-0.33})N\rfloor$ and $b=\log\lambda$.
\begin{lem}\label{lem:anchor-second}
For all sufficiently large fixed $\Delta$, with high probability there are two independent $m_0$-sets with
intersection smaller than $m_0/20$.
\end{lem}
\begin{proof}
Work in the uniform pairing. Write $k=\lfloor(s-\Delta^{-0.35})N\rfloor$,
$p=k/n$, $q=\mathrm{Bernoulli}(p)$, and let $Z_k$ count independent
$k$-sets. Write $D$ for relative entropy and $H$ for entropy. For one
or two such sets let $\pi$ be the empirical law of vertex labels
(membership bits) and $M$ that of the two endpoint labels on a uniform
oriented edge. The expected count at fixed types is
\[
 \exp\{n[H(\pi)-(\Delta/2)D(M\Vert\pi\otimes\pi)]+O_\Delta(\log n)\}.
\]
Indeed there are $\binom n{n\pi}$ vertex labellings and the probability
of the edge type is
$2^{a}\binom{n\Delta/2}{n\Delta M^*/2}/\binom{n\Delta}{n\Delta\pi}$
for feasible types, where $M^*$ merges reversed entries into an
unordered law and $a$ counts mixed edges. This follows by randomly
ordering the stubs into successive pairs. Each mixed pair admits two
orders. Stirling gives the formula.
The one-set edge law $Q$ has $Q_{11}=0$ and both marginals $q$.
For two sets put $r=\pi_{11}$, $I=D(\pi\Vert q^{\otimes2})$.
Subtracting twice the single exponent per vertex gives
$(\Delta-1)I-(\Delta/2)D(M\Vert Q^{\otimes2})$,
since each coordinate edge has law $Q$. Tilt $Q^{\otimes2}$ by
$h(x)h(y)$ on endpoint labels $x,y$, with $h=\pi/q^{\otimes2}$.
Nonnegativity of relative entropy against this normalized tilt gives
\[
 D(M\Vert Q^{\otimes2})\ge 2I-\log\left(1+
              \frac{(r-p^2)^2}{(1-p)^4}\right).
\]
Indeed $h(x)=1+(r-p^2)(x_1-p)(x_2-p)/[p(1-p)]^2$
and the coordinate edge covariance is $-p^2$.

Thus it suffices to bound $I$ below by $\Delta(r-p^2)^2/[2(1-p)^4]$.
For $0\le r\le p/L^2$ this follows from $I(p^2)=I'(p^2)=0$
and $I''(r)\ge 1/r$ in the interior. Otherwise put $t=r/p$,
$A=\log(1/p)+1$. Expansion of the $00$ term gives
\[
 I/p=tA+t\log t+2(1-t)\log(1-t)+O(p)
 \ge t^2 A+t(1-t)[A-2\ell-3+2\log(1-t)]+O(p),
\]
using $\log u/(1-u)\ge\log u-1$ twice, with endpoints by continuity.
The bracket times $1-t$ is bounded below by $-O(L\sqrt p)$
by minimizing $u(A-2\ell-3+2\log u)$ over $u\ge0$. Since $A-\Delta p/[2(1-p)^4]\ge\Delta^{-0.35}/3$
for large degrees by the equation for $s$, and $t\ge L^{-2}$,
the errors after division by $t^2$ are $O(L^3\sqrt p+pL^4)=o(\Delta^{-0.35})$.
Also $(r-p^2)^2\le r^2$ in this range. This proves the claim with
uniform strict slack for $r\ge p/30$ at fixed degree.

Summing polynomially many types gives
$\E Z_k^2\le n^{O_\Delta(1)}(\E Z_k)^2$,
with exponentially small relative contribution from $r\ge p/30$.
By Paley--Zygmund and Markov, with at least inverse polynomial
probability $Z_k\ge\E Z_k/2$ and fewer than $(\E Z_k)^2/4$
ordered pairs have intersection at least $k/30$.
Maximize the smaller size of two independent sets subject to intersection
at most $k/30$. This maximum changes by at most two under a transposition
of stubs, by deleting one endpoint per new edge from each set.
Exposing the random permutation one entry at a time thus has martingale
increments bounded by two by transposition coupling. Azuma gives a
mean at least $k-O_\Delta(\sqrt{n\log n})$ and a value at least $m_0$
with high probability. Trim both sets to $m_0$, noting $k/30<m_0/20$.
Conditioning on simplicity preserves high probability as explained below.
\end{proof}
\paragraph{Pairing estimates.}
For completeness the number
of potential loops and double edges actually present in a pairing
has a limiting Poisson law of mean $(\Delta-1)/2+(\Delta-1)^2/4$.
Indeed their candidate counts are $n\binom \Delta2$ and
$2\binom n2\binom \Delta2^2$, respectively. Prescribing $e$ disjoint
pairs costs $\prod_{i=1}^e(n\Delta-2i+1)^{-1}$. In each fixed factorial
moment the vertex-disjoint choices therefore yield the corresponding
power of the mean. Every compatible overlap among distinct events
has more pairs than vertices in some component, so its total cost
is $O_\Delta(n^{-1})$ at fixed order. Factorial moments give the claim.
Simplicity is the zero event, and each simple graph has the same
number of pairing representations.

In the uniform pairing
of $\Delta n$ labelled stubs, let $Y$ count independent $m_0$-sets.
A loop forbids occupation. Matching the $\Delta m_0$ stubs out of their set
injectively and pairing the rest gives
\[
 \E Y=\binom n{m_0}\frac{(\Delta(n-m_0))!\,(\Delta n/2)!\,2^{\Delta m_0}}
                       {(\Delta(n-2m_0)/2)!\,(\Delta n)!}.
\]
For $x=m_0/N\asymp L$, Stirling's formula gives
$\log\E Y=N[x\log(e\Delta/x)-x^2/2+O(L^3/\Delta)]+O_\Delta(\log n)$.
In fact the exponent per vertex at density $p=x/\Delta$ is
\[
 \Phi_\Delta(p)=-p\log p-(1-p)\log(1-p)+
 \Delta[(1-p)\log(1-p)-(1-2p)\log(1-2p)/2].
\]
This function vanishes at zero, has right derivative $+\infty$ there
and is negative at $3L/\Delta$ for large $\Delta$. Since
$\Phi_\Delta''(p)=-1/[p(1-p)]-\Delta/[(1-p)(1-2p)]<0$
on $(0,1/2)$, its unique positive root $p_{\rm FM}$ satisfies
$\Delta p_{\rm FM}=s+O(L^2/\Delta)$
by bracketing at $L,3L$ in the $x$ variable and using the derivative
$-s/2-1$ of the leading expression at $s$. Thus
\begin{equation}\label{eq:cost}
 \log\E Y=O(NL\Delta^{-0.33})+O_\Delta(\log n),\qquad s=2L-O(\ell).
\end{equation}

The same first moment at $\lceil(s+\Delta^{-0.33}/2)N\rceil$ is
exponentially small in $n$ for fixed large $\Delta$, giving an upper
bound for the independence number.

Uniformly for $\lambda\ge1$, the full partition function satisfies $Z\ge\exp(\Omega(NL^2))$ with high probability.
For any independent set of size $i\le t=\lfloor NL/2\rfloor$, its
external partners are obtained by marking external stubs independently
at rate $i/(n-i)$ conditional on the total being $\Delta i$. This costs at
most $n\Delta+1$, since the mean is a binomial mode. Before conditioning,
the untouched vertex count outside has binomial mean
$(n-i)(1-i/(n-i))^\Delta\ge (1-o_\Delta(1))n/\sqrt \Delta$.
The Chernoff lower tail below $n/(3\sqrt \Delta)$ beats the
$\exp(O(NL^2))$ choices of sets. On the simple graph every untouched
vertex is available. Inserting $t$ vertices therefore gives at least
$(n/(3\sqrt \Delta))^t/t!$ independent sets, each of weight at least one.
This proves the claim.

\section{Slow starts from the exterior layers}\label{m:layer}
We prove part 1 of Theorem~\ref{main:slow}.
Set $m_0=\lfloor(s-\Delta^{-0.33})N\rfloor$. On one graph event we can
find two independent $m_0$-sets with intersection smaller than $m_0/20$,
and $Z_{G,\lambda}\ge\exp(\Omega(NL^2))$ for all $\lambda\ge1$.
Appendix~\ref{sec:overlap} proves the claims by counting pairs of
anchors and greedy insertions, respectively. The second anchor will
be needed only for large activities.

\subsection{Counting the layers}
For each independent
$m_0$-set $S$ let $G_1=G$ and let $G_0$ retain only the edges across
$(S,V\setminus S)$. For $\sigma\in\{0,1\}$ define
\[
 W^\sigma_j(S,\lambda)=
 \sum_{\substack{B\subseteq V\setminus S,\ |B|=j\\ B\text{ independent in }G_\sigma}}
       \lambda^j(1+\lambda)^{-|S\cap N_G(B)|}.
\]
These are the layer weights for $|X\setminus S|=j$ on $G_\sigma$
divided by $(1+\lambda)^{m_0}$. In particular $W^\sigma_0=1$.
Put $b=\log\lambda$, $a=j/N$, and
\begin{equation}\label{eq:profile}
 F_\sigma(a,b)=a\log(e\Delta/a)+ab-\sigma a^2/2+
               s\log\frac{1+\exp(b-a)}{1+\exp b},
\end{equation}
with continuous extension at zero.

\begin{thm}[Layer weights]\label{th:profile}
With high probability, uniformly for both graphs, every such $S$,
$1\le\lambda\le 1.05$ and $0\le j\le 0.09N$,
\[
 \left|N^{-1}\log W^\sigma_j(S,\lambda)-F_\sigma(j/N,\log\lambda)\right|
              \le C \Delta^{-0.302}.
\]
Here $C$ is absolute and $\Delta$ is sufficiently large and fixed.
\end{thm}
\subsection{Passing from layers to initial states}
Let $A$ be a region of positive mass at most $1/2$ and let $D_A\subset A$
contain every possible departure state. For the heat bath,
a union bound in a stationary trajectory gives
\[
 \Pr_{\mu(\cdot\mid A)}(\text{exit by time }t)
    \le t\,\mu(D_A)/\mu(A).
\]
By convexity some point in $A$ has TV distance at least
$1-\mu(A)-t\mu(D_A)/\mu(A)$ at time $t$. By reversibility,
testing $\one_A$ also gives $\operatorname{gap}(P)\le 2\mu(D_A)/\mu(A)$.
For $A=\{X:|X\setminus S|\le j\}$ a single update can exit
only from layer $j$. It suffices to compare its weight with that
of one layer inside $A$.

\subsection{Comparison with the bipartite relaxation}
\begin{lem}\label{lem:relax}
On any finite graph $G$ fix an independent set $S$. Delete every
edge disjoint from $S$, leaving a graph $\widetilde G$ on the same
vertices, and keep the same positive activities. Let $\widetilde\mu$
be its hard-core law. On configurations order the bits on $S$
by inclusion and those on $V\setminus S$ by reverse inclusion.
Fix an independent $X_0\supseteq S$ in $G$ and an increasing event
$\mathcal A$ in this order. Let $\mathcal D_{\rm exit}\subseteq\mathcal A$
contain all departure states of the relaxed chain. Take
$D_0=X_0\setminus S$ and assume
$\widetilde\mu(\mathcal A\cap\{Y:D_0\subseteq Y\})>0$.
Then the original heat bath satisfies
\[
 \Pr_{X_0}\{X_j\notin\mathcal A\text{ for some }0\le j\le t\}
 \le \frac{t\,\widetilde\mu(\mathcal D_{\rm exit})}
 {\widetilde\mu(\mathcal A\cap\{Y:D_0\subseteq Y\})}.
\]
\end{lem}
\begin{proof}
Put $\mathcal C=\mathcal A\cap\{Y:D_0\subseteq Y\}$.
Start the relaxed chain $Y$ from $\widetilde\mu(\cdot\mid\mathcal C)$
using the same sites and coins as the original chain $X$. Initially
$X_0\cap S\supseteq Y_0\cap S$ and $X_0\setminus S\subseteq Y_0\setminus S$.
These inclusions persist. Inside $S$, availability in $Y$ implies
availability in $X$. Outside $S$, availability in $X$ implies
availability in $Y$, which checks only neighbors in $S$.
Thus $Y$ must exit no later than $X$. For stationary $Y$, an exit
by time $t$ starting in $\mathcal C$ requires a visit to
$\mathcal D_{\rm exit}$ before $t$. A union bound and division by
$\widetilde\mu(\mathcal C)$ prove the result.
\end{proof}

\subsection{The local weight profile and a moving activity}\label{sec:profile}

\begin{prop}[A single insertion estimate]\label{r:insert}
For sufficiently large fixed $\Delta$ take $m=\lfloor yN\rfloor$, $0<y\le s$, $0<A\le 0.09$ and
$0\le b\le b'\le\log(1.05)$. Set $d=L(s-y)$,
$V=\exp(s h(b')^2)$, $h(t)=e^t/(1+e^t)$ and
\[
 \eta=K\left(\frac{L^2}{\Delta}
       +\sqrt{\frac{A\log(e\Delta/A)}{\Delta}}
       +\sqrt{\frac{Vd}{\Delta}}+\frac{AV}{\Delta}\right)
\]
for a sufficiently large absolute $K$. Suppose $\eta\le 0.01$.
With high probability simultaneously for every independent $m$-set,
both graphs and $j/N=a\le A$, throughout this activity interval,
\[
 |N^{-1}\log W_j^\sigma-F_\sigma(a,b)|
      \le C(d+a\eta+L/\Delta).
\]
All parameters are fixed before $n$ grows.
\end{prop}
\begin{proof}
Fix the terminal $j$ and take a mesh of spacing at most $1/\Delta$
in $b$ including the endpoints. At $i\le j$ use odds
$w_i=e^{b+(i-j)/N}$. For admissible exterior sets $B$ of size $i$ put
$R=S\setminus N_G(B)$, $r=|R|$ and define
\[
 H_i=\sum_B(1+w_i)^r,\quad
 A_i=\frac{n^i}{i!}e^{-\sigma i^2/(2N)}(1+e^{b-a})^m,\quad
 u_i=H_i/A_i .
\]
In the pairing model
\begin{equation}\label{r:first}
 \E\sum_{S\ {\rm independent},\ |S|=m}H_i
 \le (n\Delta+1)^4\binom nm e^{-m^2/(2N)} A_i
 \le A_i\exp(CNd+O_\Delta(\log n)).
\end{equation}
Indeed expand over $T\subseteq S$ of size $t$ receiving weight $w_i^t$.
For fixed disjoint colors $T,S\setminus T,B$ and the remainder,
give consecutive paired positions independent colors in their stub
proportions, then condition on the totals. This costs at most
$(n\Delta+1)^4$ by successive binomial modes and gives exactly the
uniform pairing counts. A pair is forbidden with probability
$(m^2+2ti+\sigma i^2)/n^2$. Exponentiating and summing gives the
claim since $w_i e^{-i/N}=e^{b-a}$ and $\binom ni\le n^i/i!$.
For the final inequality use $\binom nm\le(en/m)^m$ and concavity
of $x\log(e\Delta/x)-x^2/2$ at its zero $s$.
Markov with extra log slack $NL/\Delta$ supplies the upper bound
for $u_j$ even after a union bound over $j$ and the mesh.

For the reverse inequality define $C_\sigma$ by removing $S\cup B$
and, if $\sigma=1$, also $N_G(B)$ from $V(G)$. For $i<j$ put $w=w_{i+1}$,
$\theta=w/(1+w)$. We call an insertion bad if
\begin{equation}\label{eq:insert}
 \sum_{v\in C_\sigma}(1+w)^{-\deg_R(v)}
 < (1-5\eta)n\exp(-\sigma i/N-\theta r/N).
\end{equation}
Count stubs until conditioning on simplicity.
For $\sigma=1$ expose the pairs incident to $B$ conditional on its
independence. Before removing $S$, the number untouched outside $B$
has the law obtained by independently marking exterior stubs at rate
$i/(n-i)$ and conditioning on the total $\Delta i$ (cost at most
$n\Delta+1$). Its unconditioned binomial mean is
$n e^{-i/N}(1+O(1/\Delta))$. Chernoff at relative loss $\eta$ pays for
all $B$ since their count is at most $(n+1)e^{NA\log(e\Delta/A)}$.
This failure is charged separately, before conditioning on independence
of $S$. Removing $S$ costs $O(nL/\Delta)$. On each successful
exposure permitting that independence, condition on it. The remaining
$S$ stubs inject uniformly into the remaining exterior stubs by equal
completion counts. For $\sigma=0$ instead condition on independence
of $S$ and expose precisely its matches into $B$, so the other
$S$ stubs inject uniformly into $C_0$.

In both cases $r$ is fixed and the $\Delta r$ partners of $R$ form
a uniform sample from $M=n\Delta(1+O(L/\Delta))$ stubs containing
all stubs of $C_\sigma$, where $|C_\sigma|\ge(1-2\eta)n e^{-\sigma i/N}$.
Mark independently at rate $p=\Delta r/M$ and condition on the total
at cost $M+1$. Before conditioning the summands $U$ are independent,
with
\[
 \E U=(1-\theta p)^\Delta=e^{-\theta r/N+O(L^2/\Delta)},\qquad
 \frac{\E U^2}{(\E U)^2}
 =\frac{(1-(2\theta-\theta^2)p)^\Delta}{(1-\theta p)^{2\Delta}}
 \le 2V .
\]
Using $e^{-tU}\le1-tU+t^2U^2/2$ with $t=\eta\E U/\E U^2$
bounds the conditional failure probability by
$(M+1)e^{-cNQ}$, $Q=\Delta\eta^2/V$.
Let $D_i$ count the part of $H_i$ failing \eqref{eq:insert} on
successful first exposures. Its summand weight was fixed before
the last sample. Thus \eqref{r:first} also bounds its summed
expectation with this extra factor. Since $Q\ge K^2d$ and
$Q\ge KA\eta$, Markov and a polynomial union bound over $i,j$
and the mesh give $D_i/A_i\le e^{-cNQ/2}$ for every $S$ at once
after increasing $K$. Intersect with first-exposure success and
condition on simplicity.

Count each $(i+1)$-set by its last insertion. Its contribution
summed over extensions of $B$ is $(1+w)^r$ times the left side
of \eqref{eq:insert}. Taylor's theorem for $\log(1+e^t)$ gives
$(1+w)^r e^{-\theta r/N}\ge(1+w_i)^r e^{-m/(8N^2)}$.
Dividing by $(i+1)A_{i+1}$ yields
$u_{i+1}\ge(1-6\eta)u_i-e^{-cNQ/2}$ for large $n$.
From $u_0=1$ we get
$u_j\ge e^{-12j\eta}-j e^{-cNQ/2}\ge e^{-12j\eta}/2$
by the second lower bound on $Q$ with $K$ large.
Finally $W_j^\sigma=e^{bj}H_j/(1+e^b)^m$.
Stirling costs $O_\Delta(\log n/N)$ after scaling, replacing $m/N$
by $s$ costs $O(d+1/N)$ and interpolation costs $O(L/\Delta)$
by $|\partial_b\log W_j^\sigma|\le m+j$ when the layer is nonempty and $|\partial_b F_\sigma|\le s+a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:profile}]
Use $A=0.09$, $b'=\log(1.05)$, $y=s-\Delta^{-0.33}$.
Then $V\le\Delta^{0.53}$, and $d+\eta=O(\Delta^{-0.302})$.
\end{proof}
\subsection{The onset of a decreasing interval}\label{sec:turn}
\begin{lem}\label{th:turn}
There is a unique $b_\star$ with
\begin{equation}\label{eq:turn}
 0<b_\star<\log(1.05),\qquad \min_{1/L\le a\le4/L} g(a,b_\star)=0.
\end{equation}
Its minimizer $a_*$ satisfies
\begin{equation}\label{eq:expand}
 b_\star=4\ell/L+O(\ell^2/L^2),\qquad a_*=2/L+O(\ell/L^2).
\end{equation}
\end{lem}
\begin{proof}
Write $g=\partial_a F_1=L-\log a+b-a-s h(b-a)$.
On the rectangle in \eqref{eq:turn}, $-L\le\partial_b g\le -L/3$
for large $\Delta$. Moreover
\[
 \partial_a g=-1/a-1+s h(1-h),\qquad
 \partial_{aa}g=1/a^2-s h(1-h)(1-2h),
\]
with $h=h(b-a)$. Thus $\partial_{aa}g$ is between $L^2/20$ and
$2L^2$, and $\partial_a g$ has opposite signs (negative, then
positive) at the endpoints. The minimum is positive at $b=0$,
where $g=2\ell+O(1)$, and negative at $b=\log(1.05)$.
This proves uniqueness and existence. The equation for $s$ gives
$s/2=L-\ell+1-\log 2+O(\ell/L)$. At $(2/L,4\ell/L)$, expansion of
$h(t)=1/2+t/4+O(t^3)$ yields $g=O(\ell^2/L)$ and $g_a=O(\ell)$.
The curvature bound implies that minimizing in $a$ lowers this value
by at most $O(\ell^2/L^2)$. The bound on $g_b$ now gives the first
estimate in \eqref{eq:expand}. At $b=b_\star$ we still have
$g_a(2/L,b_\star)=O(\ell)$, so the curvature bound gives the second.
\end{proof}

\subsection{Resolving a small drop in layer weight}
Set $\zeta=(\Delta L)^{-1/2}$ and $m_1=\lfloor(s-\Delta^{-2/3})N\rfloor$.
\begin{lem}[Short range of layers]\label{fine:layer}
With high probability there exists an independent $m_1$-set and
simultaneously for every such set $S$, $0\le b\le b_\star+\Delta^{-1/10}$
and $0\le j\le5N/L$,
\[
 \left|N^{-1}\log W^1_j(S,e^b)-F_1(j/N,b)\right|
 \le C\zeta
\]
with an absolute constant $C$.
\end{lem}
\begin{proof}
Write $\alpha_*$ for the limiting independence ratio at fixed
$\Delta$. We use only the order of the correction in Ding, Sly and
Sun~\cite[Theorem~1 and Proposition~3.5, (44)]{dss}.
All numbering refers to arXiv:1310.4787v1. Their $\alpha_\circ$
is the zero $p_{\rm FM}$ of the first-moment exponent above.
Conditioning on simplicity preserves convergence in probability,
since its probability stays bounded away from zero at fixed degree. Thus
\[
 \alpha(G)/n\xrightarrow{\mathbb P}\alpha_*,
 \qquad 0\le p_{\rm FM}-\alpha_*=O(L^2/\Delta^2).
\]

Here $\alpha(G)$ denotes the independence number. By
Appendix~\ref{sec:overlap}, $\Delta\alpha_*=s+O(L^2/\Delta)$.
Thus $\Delta\alpha_*>s-\Delta^{-2/3}/2$ for large $\Delta$.
At each such fixed degree, convergence in probability gives
$\alpha(G)\ge m_1$ with high probability, as required.
Use Proposition~\ref{r:insert} with $A=5/L$ and
$b'=b_\star+\Delta^{-1/10}$, taking $y$ from the corresponding
anchor size before rounding. Then $d=O(\zeta)$. By \eqref{eq:expand},
$h(b')\le1/2+\ell/L+O(\ell^2/L^2)$ and
$s h(b')^2\le L/2+3\ell/2+O(1)$. Thus
$V=O(\sqrt\Delta L^{3/2})$, $\eta=O(\sqrt{L/\Delta})$ and
$A\eta=O(\zeta)$ as required.
\end{proof}

\begin{lem}\label{fine:strip}
Part 1 of Theorem~\ref{main:slow} holds for $b\le\log(1.05)$.
\end{lem}
\begin{proof}
Put $u=\min\{b-b_\star,0.01/L\}\ge v$ and $w=\sqrt{u/L}/10$.
On $[a_*-2w,a_*]\subset[1/L,4/L]$, Taylor's theorem at $a_*$
and the derivative bounds of Lemma~\ref{th:turn} give
\[
 g(a,b)\le L^2(2w)^2-Lu/3\le-Lu/4 .
\]
Thus $F_1$ drops by at least $\sqrt L\,u^{3/2}/40$ across this interval.
Round both endpoints down to multiples of $1/N$ at cost $O_\Delta(1/N)$.

If $u\ge\Delta^{-1/5}$, use an independent $m_0$-set $S$ and
Theorem~\ref{th:profile}. Its error $O(\Delta^{-0.302})$ is
$o_\Delta(\sqrt L\,u^{3/2})$. Otherwise $b=b_\star+u\le b_\star+\Delta^{-1/10}$.
Use an independent $m_1$-set and Lemma~\ref{fine:layer} instead.
Since $\sqrt L\,u^{3/2}\ge K^{3/2}\zeta$, a sufficiently large
absolute $K$ absorbs both layer errors. The ratio of the last to
the first layer weight is therefore at most
$\exp(-\Omega(N\sqrt L\,v^{3/2}))$ in either case.

The region $A=\{X:|X\setminus S|\le a_*N\}$ has mass
$e^{-\Omega(NL^2)}$ by Appendix~\ref{sec:overlap}, since
$(2.05)^{|S|}\sum_{i\le 0.09N}\binom ni1.05^i\le\exp(O(NL))$.
Applying the exit and gap estimates above to $A$ proves both claims.
\end{proof}

\subsection{A cut valid for unbounded activities}
\begin{proof}[Proof of Theorem~\ref{main:slow}, part 1]
Lemma~\ref{fine:strip} settles $b\le\log(1.05)$. We give a
separate argument for all larger activities at once. Write
$\theta=\lambda/(1+\lambda)$ and revert to $m_0$ of
Appendix~\ref{sec:overlap}.

Take $S_1,S_2$ from Lemma~\ref{lem:anchor-second}.

For either $S$ put $z=0.01$, $\lambda_0=1.05$, and
\[
 \mathcal B_S=\{X: |X\setminus S|\le zN,\quad |X\cap S|>m_0/4\}.
\]
These two events are disjoint since $m_0/20+zN<m_0/4$. All weight
bounds below are divided by $(1+\lambda)^{m_0}$. The weight of
$\mathcal B_S$ is at least $1-e^{-\Omega(NL)}$ on $G$
by subsets of $S$ alone. At $\lambda_0$, with high probability
for every independent $m_0$-set $S$ and $zN/2\le j\le zN$,
$W^0_j(S,\lambda_0)\le e^{-c_1NL}$ for an absolute $c_1>0$.
Indeed the first-moment bound from Proposition~\ref{r:insert} is
valid here too. Its limiting exponent in units $NL$ for $a=j/N$ is
\[
 a+2\log((1+\lambda_0 e^{-a})/(1+\lambda_0)).
\]
This function vanishes at zero and has strictly negative derivative
up to $0.01<\log\lambda_0$. The gap on $[0.005,0.01]$ is uniform.
For any $B$ contributing to such a layer, $|S\cap N_G(B)|\ge2j$,
since a single contrary term would be at least
$\lambda_0^j(1+\lambda_0)^{-2j}=\exp(-O(N))$.
Consequently every term decreases for all $\lambda\ge\lambda_0$
by logarithmic differentiation. This proves the bound simultaneously
without discretizing the unbounded range.

The second departure strip, $|X\cap S|\le m_0/4+zN/2$ within
$\mathcal B_S$, has weight at most
\[
 \sum_{j\le zN}\binom nj\lambda^j\,
    \Pr\{\operatorname{Bin}(m_0,\theta)\le m_0/4+zN/2\}.
\]
In the expanded sum every term is decreasing for $\lambda\ge1$
since $m_0/4+3zN/2<m_0/2$. At one the logarithm divided by $NL$ is
at most $z-2D_{\rm KL}(1/4\Vert1/2)+o_\Delta(1)+o_n(1)<-0.2$.
Both strips together cover all single-site exits.
Here $D_{\rm KL}(p\Vert q)=p\log(p/q)+(1-p)\log((1-p)/(1-q))$.
Choose the event of smaller probability, at most $1/2$ by disjointness.
Its stationary one-step exit probability conditional on the event
is at most $e^{-\Omega(NL)}$. At time $t$ the conditional stationary
start thus has distance at least $1/2-t e^{-\Omega(NL)}$.
The indicator gives the same exponential upper bound on the reversible
gap up to a factor two. Since $\sqrt L\,v^{3/2}\le 0.001/L$,
this implies the claimed bounds.
\end{proof}

\section{Recovering the slope from empirical Gibbs laws}\label{m:rig}
We turn to the upper bounds. An estimate that only locates a
typical equilibrium configuration would be of little use here.
The densities of interest can be large precisely where equilibrium
assigns very little mass. We first explain what remains true under
such a change of measure.

An empirical law is obtained from a deterministic
independent set by rooting its occupation indicators at a uniform
vertex and pulling the indicators back to the infinite $\Delta$-regular
tree by a random covering map. Use a uniform bijection at the root
and independent uniform bijections at subsequent vertices between
children and the remaining neighbors. These laws are invariant under
rooted automorphisms and rerooting across an edge, by uniformity of
the directed image edge and the two continuations. Limits mean weak
limits of these laws along graph sequences. A Gibbs law at activity
$\lambda$ means that, given the exterior of each finite set, the
interior has probabilities proportional to $\lambda^{|X|}$ among
legal completions.

\subsection{Local resampling under a tilt}
Let $F^2\mu$ be a probability law with $D(F)=o(n)$, at activities
converging to a positive finite limit. For any bounded test $\chi_i$
of a fixed neighborhood of vertex $i$, put $a_i=\chi_i-P_i\chi_i$,
where $P_i$ resamples site $i$ conditionally on its exterior, and
$A_0=n^{-1}\sum_i a_i$. Write $X^{[i]}$ for this resampling of $X$.
Conditional centering gives
\[
 \E_\mu F^2 A_0^2=n^{-1}\sum_i\E_\mu a_i
 \left[F(X)^2A_0(X)-F(X^{[i]})^2 A_0(X^{[i]})\right].
\]
Changing a site changes $A_0$ by $O_{\Delta,\chi}(1/n)$.
Moreover $\sum_i\E_\mu(F(X)-F(X^{[i]}))^2=2D(F)/(1+\lambda)$
by the conditional variance identity. Factoring the difference
of squares and applying Cauchy--Schwarz therefore bounds the left
side by $O_{\Delta,\chi}(n^{-1}+\sqrt{D(F)/n})$.

Apply this to the local tests averaged over the random covering.
At every fixed radius the fraction of nontree balls vanishes on the
events of Appendix~\ref{sec:critical-rigidity}. Every subsequential
distributional limit of the empirical law thus satisfies root
resampling almost surely, by a countable family of cylinder tests.
Rerooting gives the same property at every vertex. With the exterior of a finite region fixed, the heat bath inside the
region is irreducible by deletion, so the conditional law is Gibbs.
This conclusion holds for each limiting component. A statement
about the average of the components would be weaker.

\subsection{Which occupancies can occur?}
For a limiting Gibbs law write $p_i$ for the probability of occupation
at site $i$ conditional on the tail, the intersection of the exterior
sigma fields of growing balls. Put $\theta=\lambda/(1+\lambda)$,
$z(p)=\log(\lambda(1-p)/p)$ and
$\phi(s,t)=-\log(1-t/(1-s))$ on $s+t<1$. Then
\begin{equation}\label{cr:bp}
 \frac{\lambda}{\lambda+(1+\lambda)^\Delta}\le p_i\le\theta,
 \qquad z_i=z(p_i)=\sum_{j\sim i}\phi(p_i,p_j).
\end{equation}
Indeed the upper and lower bounds follow from conditioning off one
site and off its closed neighborhood. Given the exterior of a finite
ball and vacancy at its center, the branches are independent. A
neighbor's conditional occupation probability then equals its marginal
given the exterior divided by one minus the corresponding center
marginal. The odds of center occupation are $\lambda$ times the
conditional probability of vacancy at all neighbors given center
vacancy. Reverse martingale convergence for cylinders proves
\eqref{cr:bp} and retains branch independence. The joint vacancy
probability at two adjacent sites is at least $(1+\lambda)^{-2}$
by the two-site conditional law, so the logarithms are finite.

The key point is to recover both the exterior mass $x$ and the
reduced activity $e^{b-x}$ of high-marginal sites directly from
the Gibbs equations. Their common origin is a weighted count of
outside vertices hit by a small, arbitrarily chosen part of the
high-marginal set. We retain relative precision in that count even
when the mean vacancy product is of order $\Delta^{-1}$ up to powers
of $L$.

\begin{lem}[Profile constraint on empirical Gibbs limits]\label{lem:critical-profile}
On the simultaneous high-probability graph events of Appendix~\ref{sec:critical-rigidity}, with the absolute $c>0$ in Theorem~\ref{th:critical-rigidity}, let $1/(2\Delta)\le\lambda\le1.05$ and
$b=\log\lambda$. If an empirical Gibbs limit is different from
the homogeneous Markov law, there exists $0<x\le 0.15$ with
$b-x\ge-0.1$ such that
\begin{equation}\label{cr:profile}
 g(x,b)\le \Delta^{-2c},\qquad
  \left|\Delta\,\Pr\{o\in X\}-(L+b-\log x)\right|\le \Delta^{-2c}.
\end{equation}
\end{lem}
The events are independent of $\lambda$. Thus one may also pass
to a convergent subsequence of activities in this interval and test
the Gibbs property at the limiting activity.

The first estimate must also handle small fugacities, where high
occupancies need not be near $1/2$. We show that a nonhomogeneous
limit requires scaled high-site mass $B\ge 0.985L$. In the range
$b\le5\ell/L$ this forces $\lambda\ge.999$ and nearly saturates
the available high-site mass. Only then can Appendix~\ref{sec:refined}
integrate an occupation tail near the extremal configuration and
reduce the profile error to $O(\Delta^{-0.241})$. For fixed
$\lambda>1$, Appendix~\ref{sec:critical-rate} instead needs an interval of possible
occupancies, so coarser estimates suffice.

\subsection{The occupancy constraint for empirical Gibbs laws}\label{sec:critical-rigidity}
Let $N=n/\Delta$, $L=\log \Delta$, and let $s>0$ solve $\log(e\Delta/s)=s/2$.
Use the logistic function $h(u)=e^u/(1+e^u)$. The function
\begin{equation}\label{cr:g}
 g(x,b)=L-\log x+b-x-s h(b-x)
\end{equation}
is the derivative of the exterior weight profile with internal
exterior edges retained. Write $b_\star$ for the solution in
$(0,\log(1.05))$ of $\min_{1/L\le x\le4/L} g(x,b_\star)=0$.
Indeed $s/2=L-\log L+O(1)$, and on this interval of $x$
we have $g(x,0)=2\log L+O(1)$ and
$g(x,5\log L/L)=-\frac12\log L+O(1)$. Throughout this rectangle
extended to $0\le b\le\log(1.05)$, $g_b\le-L/3$ for large $\Delta$.
In particular $0<b_\star<5\log L/L$.

\begin{thm}[Coarse rigidity]\label{th:critical-rigidity}
There is an absolute $c>0$ such that for all sufficiently large
fixed $\Delta$, there are events of probability $1-o_n(1)$ on which
the following assertion holds along every sequence. For every
$1/(2\Delta)\le\lambda\le\exp(b_\star-\Delta^{-c})$, every empirical limit
which is a Gibbs law at activity $\lambda$ is the homogeneous
tree-indexed Markov law at that activity.
\end{thm}

We prove Lemma~\ref{lem:critical-profile} and the resulting rigidity
theorem here, using the empirical laws of Appendix~\ref{m:rig}.
For each limiting Gibbs law take the tail marginals $p_i$,
$\theta=\lambda/(1+\lambda)$, $z_i$ and $\phi$ as in \eqref{cr:bp}.

Let $A=A_G$ denote adjacency or, on the tree, neighbor summation. Write
$\av{x}$ for the vertex average or root expectation. In particular
$\av{xAy}=\av{yAx}$ by invariance. We need graph estimates for
vectors formed from $p$. For each fixed radius $r$ the center
occupation probability given the exterior of its ball is a function
of the radius-$(r+1)$ marked ball. Use that function at finite
vertices, setting it to zero on nontree balls. We require a vanishing
fraction of nontree balls at every fixed radius. At each fixed radius
the expected fraction is $O_{\Delta,r}(1/n)$ by sequential exposure,
so one may impose this event up to a radius growing sufficiently
slowly. Taking $n\to\infty$ then $r\to\infty$ gives a diagonal
sequence of finite vectors converging jointly in every fixed
neighborhood to $p$. Thus graph estimates pass to bounded continuous
functions of these vectors and to thresholds at nonatoms. Additional
vertex marks on the approximating graphs may be taken along a further
subsequence by compactness, without changing the original marginals.

\paragraph{Transferring several thresholds.}
For finitely many tests of bounded continuous local observables,
choose continuity levels of their limiting laws simultaneously.
For $\{p>t\}$ take levels decreasing to $t$, and for $\{p<t\}$
take levels increasing to $t$. Use complements for weak inequalities.
At each fixed choice the union of the boundary events is null,
so joint local convergence applies also to bounded continuous
weights times Boolean combinations of the tests. Then pass to the
desired levels by bounded convergence. Use the same perturbed
level on both sides of a partition. When applying a graph estimate
with hypotheses, first check that they persist at the perturbed
levels (for instance by strict slack) and that its error bounds
are uniform or converge in this passage.

\subsubsection{Uniform graph estimates}
In this section put
\[
 \delta_0=\Delta^{-\beta},\qquad y=\Delta^{-\eta},\qquad
 a_0=\frac{10^{-6}}{C+1},\quad
 \beta=\frac{a_0}{10^4},\quad \eta=\frac{\beta}{100},\quad
 \kappa_0=\frac{a_0^2}{10^4},\quad c=\frac{\kappa_0}{10},
\]
where $C\ge1$ is the absolute cut constant below. For instance
$C=1000$ suffices. These choices prioritize a uniform power saving.
Set $\delta=0.01$. All estimates with $\Delta$ tending to infinity are
uniform on $1/(2\Delta)\le\lambda\le1.05$.
We use a uniform pairing of $n\Delta$ labelled half-edges. Conditioning
on simplicity gives the required model and costs a bounded factor
at fixed $\Delta$ \cite{dfjan}. Write $e(U,V)=\one_U^\top A\one_V$,
counting a loop twice.

\subsubsection{Cuts, small sets, and spectral norm}
With high probability $\alpha(G)\le 2nL/\Delta$. For a prescribed set of
$k=\lceil2nL/\Delta\rceil$ vertices, sequentially pairing its stubs bounds
the probability of independence by
$\exp[-\Delta k(\Delta k-1)/(2n\Delta)]$ since the conditional failure probability
at step $j+1$ is $(\Delta k-j-1)/(n\Delta-2j-1)$. Multiply by $(en/k)^k$.
We also require, for each fixed constant $K$ used below, that any set
inducing maximum degree at most $K$ have size at most
$(2+\delta)nL/\Delta$. Indeed it suffices to exclude sets of size
$k=\lceil(2+\delta)nL/\Delta\rceil$ with at most $Kk/2$ internal
edges. Color the endpoints of each of $n\Delta/2$ independent pairs
independently with probability $k/n$, conditioning the total to be
$\Delta k$ at cost $n\Delta+1$. The internal count before conditioning is
binomial of mean $\Delta k^2/(2n)$. The lower tail has exponent
$(1-o_\Delta(1))\Delta k^2/(2n)$ by the binomial Chernoff bound, which exceeds
$k\log(en/k)$ with linear slack.

There is an absolute constant $C$ such that for all sets $U,V$,
including overlapping sets, and $t=1/2,\Delta^{-\beta/2},L^{-4}$,

\begin{equation}\label{cr:cut}
 |e(U,V)-\Delta|U||V|/n|
 \le t\,\Delta|U||V|/n+C L t^{-1}(|U|+|V|).
\end{equation}
For $k=|U|+|V|\ge n/\Delta$ let $Z=e(U,V)$, of mean
$\mathfrak m=(\Delta^2|U||V|-\Delta|U\cap V|)/(n\Delta-1)$. For a prescribed stub pair
force it into the matching and join its former partners if necessary.
The result is uniform conditional on that pair by symmetry. Choosing
the pair with probability proportional to its contribution if present
thus gives the size-biased law of $Z$, with an increase of at most
four. For $\mathfrak m>0$, integrating the logarithmic derivative of
$\E e^{a Z}$ gives
$\log\E e^{a(Z-\mathfrak m)}\le\mathfrak m(e^{4a}-1-4a)/4$ for either sign of $a$.
For negative $a$ the derivative inequality reverses and integration
from zero also reverses. Thus for $|a|\le1/8$ this is at most
$4\mathfrak m a^2$. Taking $a=\pm t/16$ gives
$|Z-\mathfrak m|\le t\mathfrak m/2+100Lt^{-1}k$ except with probability at most
$2e^{-6Lk}$. This beats $\binom{2n}k\le(2e\Delta)^k$.
The case $\mathfrak m=0$ is deterministic, and $|\mathfrak m-\Delta|U||V|/n|\le 3$.
For $k<n/\Delta$ it suffices to bound the number of pairs inside any
$k$-set by $10Lk$. With $j=\lceil10Lk\rceil$, the union bound
for a violation, if $j\le \Delta k/2$, is at most
\[
  (en/k)^k\left(\frac{2e\Delta k^2}{nj}\right)^j
  \le\left[e\Delta\left(\frac{e}{5L}\right)^{10L}
                  (\Delta k/n)^{10L-1}\right]^k .
\]
These bounds are summable and tend to zero for fixed $k$.
This proves \eqref{cr:cut}. By integrating its level sets, for any
$0\le x,y\le M$ we obtain, with $A^\circ y=Ay-\Delta\av y$,
\begin{equation}\label{cr:weighted}
 |\av{x A^\circ y}|\le
 t\Delta\av x\av y+C L M t^{-1}(\av x+\av y).
\end{equation}
We also use Friedman's bound $\|A^\circ y\|_2\le3\sqrt \Delta\,\|y\|_2$
\cite[Theorem~1]{brfried}, where the norm uses vertex averages.

\subsubsection{Counting a dense set of high marginals}
The following estimate pays for moderate marginals as well as the
cost of allowing some internal edges among large marginals.
\begin{lem}\label{cr:joint}
With high probability, for every pair of disjoint sets $S,T$,
write $r=|S|/N$, $u=|T|/N$, $t=e(S,S)/(2N)$. If
$1.9L\le r\le2.02L$ and $e(S,T)\le 0.001 L |T|$, then
\begin{equation}\label{cr:joint-bound}
                 r+\tfrac12u\le s+2\kappa_0 t+\Delta^{-\kappa_0/3}.
\end{equation}
\end{lem}
\begin{proof}
For fixed cardinalities and prescribed $tN$, color each of the
$n\Delta$ stubs in consecutive pairs independently with probabilities
$r/\Delta,u/\Delta,1-(r+u)/\Delta$. Conditioning on the totals costs at most
$(n\Delta+1)^3$ by successive binomial mode bounds and gives the
correct pairing distribution of the colors. Before conditioning,
the internal and crossing counts are entries of a multinomial
vector with means $r^2 N/2$ and $ruN$. For nonpositive exponents
their joint moment generating function is bounded by the product
of the Poisson moment generating functions with these means,
by $1+v\le e^v$. Use exponents $-\kappa_0 L$ and $-6$ respectively.
After a union bound over the sets the logarithm of the probability
divided by $N$ is at most
\[
 J(r)+\kappa_0 L t+\Delta^{-\kappa_0} r^2/2
 +u\log(e\Delta/u)-(1-e^{-6})ru+0.006Lu+o_n(1),
 \quad J(r)=r\log(e\Delta/r)-r^2/2 .
\]
Here $u\log(e\Delta/u)\le1.02Lu+\Delta^{-0.02}$ for all $u\ge0$ by
maximization. The last three terms in $u$ total at most
$-0.75Lu+\Delta^{-0.02}$. By concavity,
$J(r)\le-(1+s/2)(r-s)$. Since $1+s/2\sim L$, violation of
\eqref{cr:joint-bound} would give an exponent at most
$-L \Delta^{-\kappa_0/3}/2$ for large fixed $\Delta$ and all sufficiently large
$n$. There are polynomially many triples of counts. This proves
the assertion.
\end{proof}

\subsubsection{Weighted vacancy products}
For ${\mathcal H}\subseteq V$ let $0\le w_i\le 0.514$ be supported on ${\mathcal H}$.
Define
\[
 B=\Delta\av{w},\qquad R_j=\one_{\{j\notin {\mathcal H}\}}\prod_{i\sim j}(1-w_i),
 \qquad r_j=\min\{R_j,\delta_0^2\},\qquad \deg_Y=A\one_Y .
\]
A hitting test uses a subset $Y\subseteq {\mathcal H}$ of size $\lfloor yN\rfloor$.
Write $\overline{w}_Y$ for the arithmetic mean on $Y$.
\begin{lem}\label{cr:products}
With high probability all the following estimates hold simultaneously.
\begin{enumerate}
\item If $|{\mathcal H}|\le 5NL\Delta^\beta$ and $B\le 0.986L$,
then $\av R\ge \Delta^{-0.99}$ and
\[
     \av{R\one_{\{\deg_Y>0\}}}\ge 0.25y\av R
\]
whenever every member of $Y$ has at least $0.9\Delta$ neighbors outside ${\mathcal H}$.
\item If $|{\mathcal H}|\le 10NL$ and $0.984L\le B\le (1+\beta/4)L$,
then with $r_0=\Delta\av r$,
\begin{align}
 r_0&=(1+O(\Delta^{-\beta/3}))\Delta e^{-B}, \qquad
 |\{j:R_j>\delta_0^2\}|\le L^2N,\label{cr:r0}\\
 \av{r\one_{\{\deg_Y>0\}}}/\av r
 &\ge y(1-\overline{w}_Y-O(y)) \label{cr:y}
\end{align}
whenever each member of $Y$ has at least $(1-y)\Delta$ neighbors outside ${\mathcal H}$.
\item If $|{\mathcal H}|\le10NL$ and $B\ge(1+\beta/6)L$, then
$\Delta\av r\le2\Delta^{-\beta/6}$ and $|\{j:R_j>\delta_0^2\}|\le L^2N$.
\end{enumerate}
\end{lem}
\begin{proof}
Round the weights down to multiples of $\Delta^{-3}$. This changes $B$
by at most $\Delta^{-2}$ and all nonzero products by a relative
$O(\Delta^{-2})$. For the exceptional count below use the upper bound
on the number of rounded products above the threshold, since the
rounding increases products. Expose all internal pairs of ${\mathcal H}$ and
the fact that all remaining stubs there go outside. The remaining
external partners are a uniform injection into the $\Delta(n-|{\mathcal H}|)$
exterior slots. Assign a color to each remaining stub in ${\mathcal H}$ according
to its weight and membership in $Y$. Draw colors and the remaining
blank color independently at exterior slots with probabilities given
by their prescribed proportions, then condition on the totals.
The conditioning costs $(n\Delta+1)^{O_\Delta(1)}$ by the binomial mode
bound. Before conditioning, products on different exterior vertices
are independent.

Let $q$ be the mean factor at an exterior slot (one on blanks)
and $v$ its expectation multiplied by the indicator of a color
from $Y$. Then the exterior product has mean $q^\Delta$ and the
product restricted to a hit by $Y$ has mean
$q^\Delta-(q-v)^\Delta$. We have $\Delta(1-q)\le B/(1-|{\mathcal H}|/n)$.
In the first case $q^\Delta\ge \Delta^{-0.987}$ and $\Delta v/q\ge 0.42y$
for large $\Delta,n$. The mean restricted to a hit is at least
$0.40y q^\Delta$. Relative errors up to $0.1$ for the two sums cost
at most $4\exp(-\Omega(n y \Delta^{-0.987}))$ in failure probability
by the bounded-variable Chernoff bound. This pays for the
$\exp(O(NL^2\Delta^\beta))$ choices, for conditioning, and for rounding.
The first bound needs no $Y$.

In the last two cases use only exposures having
$e({\mathcal H},{\mathcal H})=O(NL^2)$, since \eqref{cr:cut} ensures this simultaneously.
This restricts only the initial exposure. Hence
$\Delta(1-q)=B+O(L^2/\Delta)$, so $q^\Delta=(1+O(L^2/\Delta))e^{-B}$.
When the hitting test in case 2 is used, $\Delta v/q\ge y(1-\overline{w}_Y-O(y))$ and $\Delta v/q=O(y)$.
If $U$ is the product at one exterior vertex then, since
$1-(1-w_i)^2\ge1.486 w_i$,
\[
 \E U^2\le \exp\{-1.486 B+O(L^2/\Delta)\}\le \Delta^{-1.45}.
\]
Truncating to $\delta_0^2$ costs at most $\delta_0^{-2}\E U^2$ in either mean,
and $\Pr(U>\delta_0^2)\le \delta_0^{-4}\E U^2\le \Delta^{-1.4}$. A binomial upper
tail for more than $L^2N$ exceptional vertices is at most
$\exp(-\Omega(NL^3))$. For the two truncated sums take errors
of $n e^{-B} \Delta^{-\beta/3}$. By Bernstein's inequality the failure
probability is bounded by
\[
 4\exp\!\left\{-\Omega\left(
 n\min\{e^{-2B}\Delta^{-2\beta/3+1.45},
           e^{-B}\Delta^{5\beta/3}\}\right)\right\}.
\]
In case 2 we have $e^{-B}\ge \Delta^{-1-\beta/4}$. Both exponents dominate
$NL^2$ by a factor tending to infinity with $\Delta$. This pays for
all $\exp(O(NL^2))$ choices of sets and rounded weights.
Finally $\Delta^{-\beta/3}=o(y^2)$, so the ratio of sums gives
\eqref{cr:y} by $1-(1-v/q)^\Delta\ge \Delta v/q-(\Delta v/q)^2/2$.
In case 3 use the same Bernstein bound with absolute errors
$n \Delta^{-1-\beta/6}/2$ for the sum of truncated products, whose
mean is at most $(1+O(L^2/\Delta))n \Delta^{-1-\beta/6}$. The two
exponents again dominate $NL^2$ by a diverging factor.
The bounds are uniform conditional on the indicated initial
exposures and hence require no union over the exposed pairs.
\end{proof}

\subsubsection{The Gibbs equations force the profile inequality}
In the limiting field \eqref{cr:bp}, fix nonatoms
$\tau\in[\delta_0/2,\delta_0]$ and $a\in[a_0,2a_0]$ of the law of $p$.
Let $b=\log\lambda$ with $1/(2\Delta)\le\lambda\le1.05$.
Use the following sets and variables, where sets now describe
root events and the corresponding equivariant sets of vertices:
\begin{gather*}
 {\mathcal H}=\{p>\tau\},\qquad S=\{p>a\},\qquad T={\mathcal H}\setminus S,\\
 w=p\one_{\mathcal H},\qquad m=p\one_{{\mathcal H}^c},\qquad
 B=\Delta\av{w},\quad M=\Delta\av m .
\end{gather*}
Use $R,r,r_0$ from Lemma~\ref{cr:products}. We have $B+M\le2L$
by the independence bound; in particular $\av{\one_{\mathcal H}}\le4L\Delta^{\beta-1}$
and $M>0$. All comparisons of averages below follow from the
finite approximants to $p$. In particular estimates on hitting
arbitrary sets $Y$ may be applied by selecting these sets on the
approximants and retaining their marks along a further subsequence.
The strict slack in the hypotheses below permits these passages.

Put $r_S=\Delta\av{\one_S}$, $u=\Delta\av{\one_T}$ and
$t=\Delta\av{\one_S A\one_S}/2$. Since $Ap\le z$, the maximum degree
within $S$ is at most $K=\lceil\log(1.05/a_0)/a_0\rceil$.
Any vertex of $T$ has at most
$(\beta L+\log(2.1))/a_0<0.001L$ neighbors in $S$.
These degree statements are for the limiting field. In the
approximants delete the vanishing fraction violating the indicated
bounds before applying graph estimates. This does not affect the
limits of any of the counts at fixed $\Delta$. Thus $r_S\le2.01L$.
For $v=p\one_T$, we have $Av\le\beta L+\log(2.1)$ on its support,
so \eqref{cr:weighted} with relative error $1/2$ gives
\[
 \tfrac12\Delta(\av v)^2-8Ca_0L\av v\le\av{vAv}
       \le(\beta L+\log(2.1))\av v .
\]
In particular $\Delta\av v\le 0.001L$.

On the low sites the Gibbs equation reads
\begin{equation}\label{cr:low}
 \log(\lambda R_i/m_i)=(Am)_i+\xi_i,\qquad
 0\le\xi_i\le C' \delta_0(L+(Am)_i).
\end{equation}
Indeed the first argument in $\phi$ costs $O(p_i(Ap)_i)$
by differentiation when $p_i\le \delta_0$ and $p_j\le 0.514$.
Here $p_i(Ap)_i\le p_i z_i=O(\delta_0 L)$. The other errors are

$-\log(1-p_i)$ and, on low neighbors,
$\phi(0,p_j)-p_j=O(\delta_0 p_j)$, all nonnegative.

We will use two versions of an exterior test $r'$ in the following ranges.
\[
 \begin{array}{c|cc}
 &r'&r'_0\\ \hline
 B<0.985L & R & \Delta\av R\\
 0.985L\le B\le (1+\beta/5)L & r & \Delta\av r
 \end{array}
\]
In the first case Lemma~\ref{cr:products} gives $r'_0\ge \Delta^{0.01}$.
Whenever $B\ge 0.985L$, $r_S\ge(0.985-0.001)L/0.514>1.9L$.
Thus Lemma~\ref{cr:joint} applies, implying
\begin{equation}\label{cr:sbound}
 r_S+\tfrac12u\le s+2\kappa_0 t+\Delta^{-\kappa_0/3}.
\end{equation}
As $t\le Kr_S/2$ and $\kappa_0 K<0.001$, this gives $r_S+u<10L$.
Also, for $i\in S$, $z_i\ge a_0(A\one_S)_i$. Since
$p_i=h(b-z_i)$, $b=\log\lambda$, and
$h'(v)=h(v)(1-h(v))\ge a_0/3$ between $b-z_i$ and $b$,
\[
 B\le \theta r_S-\tfrac23a_0^2t+2a_0u
   \le \theta s+O(\Delta^{-\kappa_0/3}).
\]
Here $\theta\ge 0.48$ follows already from $B\ge.985L$ and
$\Delta\av v\le 0.001L$. For all $B\ge 0.985L$ define $x>0$ by
\begin{equation}\label{cr:exterior}
            x e^x=\lambda \Delta e^{-B},
 \qquad g(x,b)=B-s h(b-x).
\end{equation}
The exceptional-count bound of Lemma~\ref{cr:products} passes to
the open event $R>\delta_0^2$. In the additional regime $B>(1+\beta/5)L$
apply part 3 of that lemma. Consequently $x\le1.05\Delta^{-\beta/5}$ and
$M\le 1.05\Delta\av r+\delta_0 L^2=O(\Delta^{-\beta/6})$ by \eqref{cr:low}

and $m\le \delta_0$. Hence
$g(x,b)\le O(\Delta^{-\kappa_0/3}+L \Delta^{-\beta/5})$ and
$\Delta\av p=B+M=L+b-\log x+O(\Delta^{-\beta/6})$.
As $\theta\ge 0.48$ implies $b>-0.09$, this proves
\eqref{cr:profile} with the required bounds on $x$ in this regime.
For the two cases in the table, return to $r',r'_0$.
In the second case Lemma~\ref{cr:products}, part 2, gives
$r'_0\ge\tfrac12 \Delta^{-\beta/5}$.

In both cases let $q'=r'/r'_0$ and $m'=M q'$. The vectors
$q',m',m$ are bounded by $\delta_0$ and have averages at most $2L/\Delta$.
For $q'$ and $m'$ this follows from the displayed lower bounds
on $r'_0$ and the bound $r'\le \delta_0^2$ in the second case.
For any two of these three vectors, \eqref{cr:weighted} implies
\[
 \Delta|\av{x A^\circ x'}|\le O(\Delta^{-\beta/2}L^2),
\]
using relative error $\Delta^{-\beta/2}$. In \eqref{cr:low} replace
$R$ with $r'$ and $\xi$ with $\xi'=\xi-\log(R/r')$. In all
tests take integrands to be zero on ${\mathcal H}$. The extra cost is
supported on at most $L^2/\Delta$ of the vertices, and its size there
is at most $2\beta L$. Thus $\Delta\av{x|\xi'|}=O(\delta_0 L^3)$ for each of
the three test vectors, using \eqref{cr:low} and the cut bound.
By Jensen's inequality under the density $\Delta q'$,
\begin{equation}\label{cr:J}
 \log(\lambda r'_0/M)\le \Delta\av{q'\log(\lambda r'/m)}
                          \le M+O(\Delta^{-\beta/2}L^2).
\end{equation}
Subtract $\log(\lambda r'_0/M)$ from the equation for $r'$
and test against $m'-m$. The means coincide, so
\[
 2\Delta\left\langle\frac{(m'-m)^2}{m'+m}\right\rangle
 \le \Delta\av{(m'-m)\log(m'/m)}
 = \Delta\av{(m'-m)(Am+\xi')}
 \le O(\Delta^{-\beta/2}L^2).
\]
By Cauchy--Schwarz this gives
\begin{equation}\label{cr:l1}
                 \Delta\av{|m'-m|}\le \Delta^{-\beta/5}.
\end{equation}

\paragraph{If $B<0.985L$.}
If $\lambda\le \delta_0/2$ then ${\mathcal H}$ is empty. Otherwise $M\ge 0.005L$ by
\eqref{cr:J}, $r'_0\ge \Delta^{0.01}$ and $M\le2L$.
Suppose $\av{\one_{\mathcal H}}>2y/\Delta$. Select $Y\subseteq {\mathcal H}$ as in
Lemma~\ref{cr:products}, part 1. This is possible since the average
internal degree of ${\mathcal H}$ is $O(L\Delta^\beta)$ by \eqref{cr:cut}.
By \eqref{cr:l1}, the hitting estimate, and $Ap\le z$ on $Y$,
\[
 y(\beta L+\log(2.1))\ge \Delta\av{\one_Y Am}
 \ge \Delta\av{\one_{\{\deg_Y>0\}}m}
 \ge 0.25y M-\Delta^{-\beta/5},
\]
a contradiction. Hence $\av{\one_{\mathcal H}}\le 2y/\Delta$ in this case.

\paragraph{If $0.985L\le B\le (1+\beta/5)L$.}
Here $x$ from \eqref{cr:exterior} satisfies
\begin{equation}\label{cr:X}
                     |M-x|\le \Delta^{-\beta/5}.
\end{equation}
To see this, put $F(z)=z+\log z$. Equations \eqref{cr:r0}
and \eqref{cr:J} imply $F(x)-F(M)\le O(\Delta^{-\beta/3})$,
which suffices if $x\ge M$ since $F'\ge1$.
On the other hand, Jensen under the density $\Delta m/M$ gives
\[
 M\log(\lambda r'_0/M)
 \ge \Delta\av{m\log(\lambda r'/m)}
 =\Delta\av{m(Am+\xi')}\ge M^2-O(\Delta^{-\beta/2}L^2).
\]
It follows that if $M>x$ then
$M-x\le M\log(M/x)\le M(F(M)-F(x))
 \le O(\Delta^{-\beta/2}L^2+M \Delta^{-\beta/3})$.
This proves \eqref{cr:X}, including the case of a small $M$.
We claim that all but $2y/\Delta$ of the total root mass satisfy, on ${\mathcal H}$,
\begin{equation}\label{cr:good}
          (Am)_i\ge (1-p_i)(M-\sqrt{y}).
\end{equation}
Indeed the fraction of vertices in ${\mathcal H}$ with more than $y\Delta$ neighbors
there is $O(L^2/(y\Delta^2))=o(y/\Delta)$ by \eqref{cr:cut}.
If the claim fails we can select $\lfloor yN\rfloor$ remaining
violators in the approximants, taking a subsequential limit marked
by $Y$. To see this, use the open set of strict violations and the
discrete internal degrees, with threshold membership converging
jointly. On the limit mark $Y$ a weak violation holds by closedness.
Now use \eqref{cr:y} and \eqref{cr:l1} to obtain
\[
 y(1-\overline{w}_Y)(M-\sqrt y)
 \ \ge\ \Delta\av{\one_Y Am}\ \ge\ \Delta\av{\one_{\{\deg_Y>0\}}m}
 \ \ge\ y(1-\overline{w}_Y-O(y))M-\Delta^{-\beta/5}.
\]
This is impossible since $1-\overline{w}_Y\ge 0.486$, $M\le2L$ and
$\Delta^{-\beta/5}=o(y^{3/2})$.

For $i\in S$ satisfying \eqref{cr:good}, the low neighbors in
\eqref{cr:bp} contribute at least $(Am)_i/(1-p_i)$, and the neighbors
in $S$ at least $a_0(A\one_S)_i$. Therefore
\[
 p_i\le h(b-M+\sqrt y-a_0(A\one_S)_i)
 \le h(b-M+\sqrt y)-\tfrac13a_0^2(A\one_S)_i .
\]
The derivative bound holds since $p_i\ge a_0$ and
$h(b-M+\sqrt y)\le 0.52$. There are good sites in $S$, and
averaging first without the degree penalty shows
$h(b-M+\sqrt y)\ge (B-0.001L-O(y))/(2.01L)>0.48$.
Including the penalty, using the uniform degree bound $K$ to charge
the exceptional vertices, and then applying \eqref{cr:sbound}, gives
\begin{align*}
 B&\le h(b-M+\sqrt y)r_S-\tfrac23a_0^2t+2a_0u+O(y)\\
  &\le s h(b-M)+O(L\sqrt y+\Delta^{-\kappa_0/3}).
\end{align*}
This is where the price of edges inside $S$ absorbs the extra
entropy of possible sets. The coefficient $1/2$ of $u$ in
\eqref{cr:sbound} similarly absorbs the contribution of $T$.
By \eqref{cr:exterior} and \eqref{cr:X},
\[
 g(x,b)\le O(\Delta^{-\kappa_0/3}+L\sqrt y+L\Delta^{-\beta/5}),\qquad
 \Delta\av p=B+M=L+b-\log x+O(\Delta^{-\beta/5}).
\]
Finally $h(b-M+\sqrt y)>0.48$ gives $b-x\ge-0.1$ and
$0<x\le 0.15$. This proves \eqref{cr:profile} in this case as well.
We have proved that either the high sites have mass at most $2y/\Delta$,
or the profile constraint holds.
\subsubsection{From a small high set to exact rigidity}
In the remaining case put $P_{\mathcal H}=\av{\one_{\mathcal H}}\le 2\Delta^{-1-\eta}$. Write $p_0$ for the unique root of
$z(p_0)=\Delta\phi(p_0,p_0)=z_0$ in $(0,\min\{\theta,1/2\})$. The two sides have
opposite monotonicities. Since $\Delta p_0\le z_0\le\log(1.05/p_0)$,
we have $\Delta p_0\le 2L$ and hence $z_0=O(L)$. If $P_{\mathcal H}>0$ then
$\lambda>\delta_0/2$ and $\Delta p_0\ge(1-2\beta)L$ for large $\Delta$ by
substituting $(1-2\beta)L/\Delta$ in the equation.
We separate the deviations on low and high sites.
Set $v_0=\phi(p_0,p_0)$ and
\[
 \varrho=(\phi(p_0,p)-v_0)\one_{{\mathcal H}^c},\qquad
 \upsilon=(\phi(p_0,p)-v_0)\one_{\mathcal H},\qquad
 \varpi=(p+p_0)\one_{{\mathcal H}^c}.
\]
In particular $0\le \upsilon\le C'\one_{\mathcal H}$ and $\varrho\ge-v_0$.
Define
\[
 \mathfrak E=\av{\varrho^2/\varpi},\qquad \mathfrak D=\av{|\varrho||z-z_0|}.
\]
Here zero quotients are set to zero. On low sites
$|p_i-p_0|\le |\varrho_i|\le2|p_i-p_0|$, and
$|z_i-z_0|\ge |p_i-p_0|/(p_i+p_0)$ by integrating the derivative.
Thus $\mathfrak D\ge \mathfrak E/2$. The first argument of $\phi$ is
increasing. Multiplying \eqref{cr:bp} minus the reference equation by
$\varrho_i$ and averaging therefore gives
\begin{equation}\label{cr:defect}
 \mathfrak D\le-\av{\varrho A\varrho}-\av{\varrho A\upsilon}\le-\av{\varrho A\varrho}+O(L P_{\mathcal H}).
\end{equation}
The final bound uses $v_0\Delta=z_0$.

We can now absorb the low-site interaction by keeping the sign
of its large entries. Since $B\le\Delta P_{\mathcal H}\le 2y$,
$\av R\ge1-P_{\mathcal H}-B\ge1/2$ by the union bound on the vacancy product.
Thus $m'=MR/(\Delta\av R)\le4L/\Delta$ in \eqref{cr:l1}.
Choose a nonatom $d\in[8L/\Delta,9L/\Delta]$ and split
$\varrho=u+v$, where $v=\varrho\one_{\{p>d\}}$.
On its support $p>4p_0$ and $m=p>2m'$, so
$0\le v\le 4|m-m'|$ and $v\le 2\varrho^2/\varpi$.
In particular $\Delta\av v\le4\Delta^{-\beta/5}$ and
$\av v\le2\mathfrak E$. Also
$\|u\|_2^2\le(11L/\Delta)\mathfrak E$ and
$\|v\|_2^2\le2\delta_0\mathfrak E$ by the bounds on $\varpi$.
Friedman's estimate and $\av{vAv}\ge0$ give
\[
 -\av{\varrho A\varrho}
 \le 3\sqrt\Delta(\|u\|_2^2+2\|u\|_2\|v\|_2)+\Delta(\av v)^2
 =o_\Delta(1)\mathfrak E .
\]
The last term comes from
subtracting the constant part of $A$. By \eqref{cr:defect}
and $\mathfrak D\ge\mathfrak E/2$ this gives $\mathfrak E\le C' L P_{\mathcal H}$.

Suppose $P_{\mathcal H}>0$. Then
\[
 \Delta\av{|\varrho|}\le \Delta\sqrt{\av{\varpi} \mathfrak E}\le O(L\sqrt{\Delta P_{\mathcal H}})=o_\Delta(1),
 \qquad
 \av{(A^\circ \varrho)^2}\le9\Delta\av{\varrho^2}
      \le O(\Delta^{1-\beta}L P_{\mathcal H}).
\]
The second estimate follows by the spectral bound.
Let $k=A\one_{\mathcal H}$ and sample a neighbor of a high site, i.e.,
use the density $k/(\Delta P_{\mathcal H})$ with expectation denoted by $\nu$.
By the same spectral bound,
$\av{k^2}\le(\Delta P_{\mathcal H})^2+9\Delta P_{\mathcal H}$.
Thus $\nu k\le9+o_\Delta(1)$,
$\nu({\mathcal H})=O(\Delta^{-1/2})$ and
$\nu|A\varrho|=o_\Delta(1)$, the latter two by Cauchy--Schwarz
(using the separate mean and centered estimates above).
On low sites the first-argument error in \eqref{cr:bp} is at most
$O(p_i z_i)=O(\delta_0L)$ from above, by monotonicity if $p_i\le p_0$
and differentiation otherwise. As $\upsilon\le\one_{\mathcal H}$ for large degree,
$z\le z_0+|A\varrho|+k+O(\delta_0L)$ there.
Since $h(t-u)\ge e^{-u}h(t)$ for $u\ge0$, Jensen gives
$\nu p\ge p_0(\exp(-9-o_\Delta(1))-\nu({\mathcal H}))$.
By invariance
\[
 (\beta L+O(1))P_{\mathcal H}\ge\av{\one_{\mathcal H} z}\ge\av{k p}
      =\Delta P_{\mathcal H}\,\nu p\ge \tfrac12 e^{-9} \Delta P_{\mathcal H} p_0 ,
\]

which is impossible. Hence $P_{\mathcal H}=0$, and $\mathfrak E=0$ forces $p=p_0$
almost surely. On each finite ball the conditional law given its
exterior factors down the tree, with child occupation probability
zero given an occupied parent and otherwise equal to the child's
marginal divided by the parent's vacancy probability. Passing to
the limit for fixed interior cylinders gives the homogeneous
Markov law with root probability $p_0$ and child probability
$p_0/(1-p_0)$ given a vacant parent.

This completes the proof of Lemma~\ref{lem:critical-profile}.
To conclude Theorem~\ref{th:critical-rigidity}, suppose a
nonhomogeneous limit exists in its activity interval, and take
$x$ given by the lemma. On $0<v\le1/L$ the derivative
$g_v=-1/v-1+s h'(b-v)$ is negative. On $4/L\le v\le x$
it is positive since $h'(b-v)>0.24$ there.
Thus $g(x,b)\ge\min_{[1/L,4/L]}g(v,b)$.
On that interval $g_b\le-L/3$ also for $-0.1\le b\le0$.
Since $b\le b_\star-\Delta^{-c}$ we have $g(x,b)\ge L\Delta^{-c}/3$,
contradicting \eqref{cr:profile}.\hfill$\square$

\section{The refined occupancy constraint}\label{app:refinement}

\begin{thm}[Exterior mass and occupancy]\label{th:refine}
On simultaneous high-probability events for all sufficiently large
fixed $\Delta$, every nonhomogeneous empirical Gibbs limit at
$1/(2\Delta)\le e^b\le\exp(5\ell/L)$ admits a number $0<M\le 0.04$ with
\begin{equation}\label{fine:occupancy}
 g(M,b)\le C \Delta^{-0.241},\qquad
 \left|\Delta\Pr(o\in X)-(L+b-\log M)\right|\le C \Delta^{-0.242}.
\end{equation}
Consequently every empirical Gibbs limit in this range is homogeneous for
$b\le b_\star-\Delta^{-0.24}$.
\end{thm}

\subsection{Refining the occupancy constraint near one}\label{sec:refined}

We prove Theorem~\ref{th:refine} with a common witness for both
inequalities in \eqref{fine:occupancy}.

\paragraph{Entering the high-mass case.}
We first transfer the information from the preceding appendix to a
finer cutoff. There the exponent $\beta_{\rm old}=10^{-10}/(C+1)$
is smaller than $10^{-9}$. By the proof of
Lemma~\ref{lem:critical-profile}, a nonhomogeneous law must have
$B\ge 0.985L$ and the associated $x$ in \eqref{cr:exterior} satisfies
$x\le 0.15$, $b-x\ge-0.1$. Thus
\[
 B=L+b-x-\log x\ge L-0.1,\qquad B\le\theta s+O(\Delta^{-\kappa_0/3}).
\]
In particular $\lambda\ge.999$ for all sufficiently large $\Delta$,
since $s\sim 2L$ and $0.999/1.999<1/2$.
Every high set at the new cutoff contains the former one for large
$\Delta$, so its scaled occupation is at least $(1-6\cdot10^{-7})L$.
Write $\psi$ for the high-site field and keep $h$ for the logistic
function. The bounded induced degree
estimate of Appendix~\ref{sec:critical-rigidity} applies also with
$\delta=10^{-7}$ by its proof. We impose that event for the fixed
degree bound used below.
\subsubsection{A near-extremal bound on the mass of high sites}
\label{crit:high}

Let $L=\log \Delta$, $\ell=\log L$, $\delta=10^{-7}$,
$\beta=\delta/100$ and $\eta=\beta/8$. Assume
$0.999\le\lambda\le\exp(5\ell/L)$, so
$0.4995\le\theta=\lambda/(1+\lambda)\le 0.5001$
for all sufficiently large $\Delta$. Write $s$ for the positive
solution of $\log(e\Delta/s)=s/2$. In particular $s\sim 2L$ and
$s\le2L$ for large $\Delta$. Use a nonatom
$\tau\in[\Delta^{-\beta}/2,\Delta^{-\beta}]$ and set
\begin{gather*}
 {\mathcal H}=\{p>\tau\},\quad \psi=p\one_{\mathcal H},\quad
 T=\{p>0.35\},\qquad U={\mathcal H}\setminus T,\\
 t=\Delta\av{\one_T},\quad u=\Delta\av{\one_U},\quad
 D_T=\Delta\av{(\theta-p)\one_T}.
\end{gather*}
Here $p$ denotes the tail conditional occupation field.
We prove that whenever $\Delta\av \psi\ge(1-6\delta)L$, one has
\begin{equation}\label{crit:saturation}
\begin{split}
 1.95L\le t&\le s+\Delta^{-0.01},\qquad
 u\le1.1(s-t)_++\Delta^{-0.01},\\
 \Delta\av \psi&\le\theta s-D_T-0.04(s-t)_++\Delta^{-0.01}.
\end{split}
\end{equation}

First choose a small fixed $a_0>0$ with $8Ca_0\le\delta/4$
in \eqref{cr:weighted}, and a nonatom $a\in[a_0/2,a_0]$,
where $a_0<0.35$. On $\{p>a\}$ the inequality $Ap\le z$
from \eqref{cr:bp} bounds the induced degree by a fixed integer
depending only on $a_0$. Thus
$\Delta\av{\one_{\{p>a\}}}\le(2+\delta)L$
by the bounded induced degree estimate. Indeed in finite
approximants delete the vanishing fraction of points violating
this degree bound, using convergence at the nonatom.
For $x=p\one_{\{\tau<p\le a\}}$ we have $Ax\le\beta L+O(1)$
on its support. By \eqref{cr:weighted} with relative error $1/2$,
\[
 (\beta L+O(1))\av x\ge\av{xAx}
   \ge \Delta(\av x)^2/2-4Ca_0 L\av x.
\]
It follows that $\Delta\av x\le\delta L$, and hence
\[
 (1-6\delta)L\le \Delta\av \psi
 \le\delta L+0.35(2+\delta)L+(\theta-0.35)t.
\]
Since $\theta\le.5001$ this implies $t\ge1.95L$.

For precision close to $s$, impose one extra graph event.
Write $N=n/\Delta$. For any disjoint sets $T',U'$ of sizes
$t'N,u'N$, with $T'$ independent, we require
\begin{equation}\label{crit:joint}
 \frac{(t')^2}2+0.999t'u'
       -(\log1000)e(T',U')/N
 \le t'\log(e\Delta/t')+u'\log(e\Delta/u')+\Delta^{-1}.
\end{equation}
Zero times a logarithm is interpreted by continuity.
To verify this simultaneously, color the two ends of each of
$n\Delta/2$ pairs independently with the three probabilities
$t'/\Delta,u'/\Delta,1-(t'+u')/\Delta$. Conditional on the three totals being
their means this gives the pairing-model counts for the fixed
sets. The conditioning costs a factor at most $(n\Delta+1)^2$ by
two successive binomial mode bounds, also when some colors are
absent. Before conditioning, the expectation of the indicator
of no pair of the first color times $0.001$ to the number of pairs
between the two specified colors is
\[
 \left(1-(t'/\Delta)^2-1.998t'u'/\Delta^2\right)^{n\Delta/2}
 \le \exp[-N((t')^2/2+0.999t'u')].
\]
Markov's inequality and the two binomial bounds for the choices
of sets give failure probability at most
$(n\Delta+1)^2(n+1)^2\exp(-N/\Delta)$ after summing over sizes.
This tends to zero for fixed $\Delta$, even after conditioning on
simplicity.

On an edge $ij$, $p_i\le\theta(1-p_j)$ by conditioning on
vacancy at $j$ and using the one-site occupation bound.
Since $0.5001(1-0.35)<0.35$, $T$ is independent. On $U$, the number of neighbors in $T$ is at
most $(\beta L+O(1))/0.35\le3\beta L$, since $Ap\le z$.
Consequently \eqref{crit:joint} passes to the limit with
$t',u'$ replaced by $t,u$ and $e(T',U')/N$ bounded by $3\beta L u$.
For this passage, first replace $0.35$ by a nonatom just above it.
In finite approximants remove from $T'$ vertices incident to
internal edges, and from $U'$ those with too many neighbors
in $T'$. The fractions removed vanish by local convergence.
Then decrease the nonatom to $0.35$, using continuity from below
for $T$ and from above for $U$.

Put $F(y)=y\log(e\Delta/y)-y^2/2$. Applying \eqref{crit:joint}
with the second set empty gives $F(t)\ge-\Delta^{-1}$, hence
$t\le s+2/(\Delta L)$ because $F(s)=0$ and
$F'(y)=\log(\Delta/y)-y\le-0.9L$ for $y\ge1.95L$.
If $u\ge \Delta^{-0.02}$, then
\[
 0.92 L u
 \le \big(0.999t-3\beta L\log1000-\log(e\Delta/u)\big)u
 \le F(t)+\Delta^{-1}.
\]
The first inequality uses $\log(e\Delta/u)\le 1+1.02L$.
Since $-F'$ is increasing and $-F'(s)=1+s/2\le1+L$,
$F(t)\le(1+L)(s-t)_+$. Including $u<\Delta^{-0.02}$ gives
$u\le1.1(s-t)_++\Delta^{-0.02}+2/(\Delta L)$.
Finally $\Delta\av \psi\le\theta t-D_T+0.35u$ and
$\theta-0.385>0.04$. This proves \eqref{crit:saturation}.

\subsubsection{Uniform weighted tests near the critical activity}
\label{sec:critical-hit}
Write $L=\log \Delta$, $\ell=\log L$, $\delta=10^{-7}$, and use
$\langle\cdot\rangle$ for the average over all $n$ vertices.
In the pairing model count edges with multiplicity, loops twice.
For a set $Y$ put $\deg_Y(i)=\sum_{j\sim i}\mathbf1_{\{j\in Y\}}$.

\begin{lem}\label{lem:critical-hit}
With high probability the following assertions hold simultaneously.
Let $0\le p_i\le0.5002$, ${\mathcal H}\subseteq V$, $\psi=p\mathbf1_{\mathcal H}$,
and let $T_*$ be any subset of ${\mathcal H}$ on which $p_i>0.498$.
Write $t_*=\Delta|T_*|/n$ and $w=\Delta\langle \psi\rangle$, and suppose
\[
 |{\mathcal H}|\le2nL^4/\Delta,\qquad t_*\ge1.9992L,\qquad
 (1-8\delta)L\le w\le L+3\ell .
\]
Then for every such $T_*$, even without specifying ${\mathcal H}$ or $p$
provided that $1.9992L\le t_*\le3L$, at most $L^4 n/\Delta$ vertices
outside $T_*$ have $\deg_{T_*}(i)<0.36L$. Set
\[
 R_i=\mathbf1_{\{i\notin {\mathcal H}\}}\prod_{j\sim i}(1-\psi_j),
 \qquad R'_i=\min\{R_i,\Delta^{-0.247}\}.
\]
Then for every $Y\subseteq {\mathcal H}$ with $\Delta|Y|/n\le3L$ we have
\begin{align}
 |\Delta\langle R'\rangle-\Delta e^{-w}|&\le \Delta^{-0.243},\label{eq:critical-mean}\\
 \Delta\langle R'\min(\deg_Y,20L)\rangle
 &\ge \Delta e^{-w}\,\Delta\langle\mathbf1_Y(1-p)\rangle-\Delta^{-0.243}.\label{eq:critical-Y}
\end{align}
Moreover $\Delta\langle (R')^2\rangle\le \Delta^{-0.492}$.
\end{lem}
\begin{proof}
Work in a uniform pairing and condition on simplicity at the end.
The ambient upper cut bound $e(I,I)\le C(L|I|+\Delta|I|^2/n)$
gives $e({\mathcal H},{\mathcal H})=O(nL^8/\Delta)$ simultaneously for all indicated ${\mathcal H}$.
We discard violating internal pairings when testing each ${\mathcal H}$,
without conditioning on the global cut event.

Fix ${\mathcal H},T_*,Y$ and round $\psi$ down on ${\mathcal H}$ to multiples of $\Delta^{-4}$,
retaining the original membership indicators. Denote the rounded
weights by $\widehat \psi$ and the products using them by
$\widehat R,\widehat R'$. Expose the exact internal pairing of ${\mathcal H}$,
including that its remaining stubs must pair externally. These
stubs are injected uniformly into the $\Delta(n-|{\mathcal H}|)$ exterior slots.
Each color specifies a rounded weight and membership in $T_*,Y$.
Unused slots have a blank color with weight and indicators zero.
Equivalently, color the slots independently at the prescribed
proportions and condition their totals to agree with the given
counts. This costs at most $(n\Delta+1)^{O_\Delta(1)}$, since each successive
color count is binomial with integer mean equal to a mode.

Under independent coloring let $\sigma$ be the mean of the single-slot
factor $1-\widehat \psi$, and $v_I$ its mean multiplied by the indicator
of membership in $I$, for $I=T_*,Y$. Put
$a_I=\Delta\langle\mathbf1_I(1-p)\rangle$. Counting the missing stubs,
\[
 \Delta(1-\sigma)=w+O(L^8/\Delta),\qquad \Delta v_I=a_I+O(L^8/\Delta).
\]
Indeed the loss from internal stubs is at most $e({\mathcal H},{\mathcal H})/(n-|{\mathcal H}|)$,
the change in normalization is $O(L|{\mathcal H}|/n)$, and rounding costs
$O(\Delta^{-3})$. Consequently
\[
 \sigma^\Delta=e^{-w}(1+O(L^8/\Delta)),\qquad \Delta v_I/\sigma=a_I+O(L^8/\Delta).
\]

For a binomial variable of mean $mL$, the probability of a
lower deviation to $aL$ for $a<m$, or an upper deviation to $aL$
for $a>m$, is at most
\[
 \exp[-L\,J(m,a)],\qquad J(m,a)=m-a+a\log(a/m).
\]
This follows from the exponential moment bound with parameter
$\log(a/m)$, and $J$ increases as $m$ moves away from $a$.

At an exterior vertex reweight the independent slot law by
$\widehat R_i/\sigma^\Delta$. This leaves the slots independent, with
probability $v_I/\sigma$ of a color in $I$. Under this law the mean
number of $T_*$ colors is at least $0.4998t_*-o_\Delta(1)\ge0.998L$.
Thus the probability of fewer than $0.36L$ colors in $T_*$ is at
most $\Delta^{-0.26}$ since $J(0.998,0.36)>0.26$. Otherwise
$\widehat R_i\le(0.502+\Delta^{-4})^{0.36L}\le \Delta^{-0.247}$.
For every $Y\subseteq {\mathcal H}$ with $\Delta|Y|/n\le3L$ its color count has mean at most
$3.1L$ for large $\Delta$, so the expected excess of $\deg_Y$ over
$20L$ is at most $\Delta\exp[-L J(3.1,20)]\le \Delta^{-2}$.
Returning to the independent coloring gives
\[
 \mathbb E\widehat R'_i=\sigma^\Delta(1+O(\Delta^{-0.26})),\qquad
 \mathbb E[\widehat R'_i\min(\deg_Y(i),20L)]
       =\sigma^\Delta\big(\Delta v_Y/\sigma+O(L\Delta^{-0.26})\big).
\]
The factor $1-|{\mathcal H}|/n$ from averaging is $1+O(L^4/\Delta)$.
Since $\Delta e^{-w}\le \Delta^{8\delta}$, the errors in both target
expressions after multiplication by $\Delta$ are $o_\Delta(\Delta^{-0.243})$.

We use the second moment of the product for concentration.
Since every slot weight is at most $0.5002$, its factor satisfies
$(1-\widehat \psi)^2\le 1-1.4998\widehat \psi$. Thus
\[
 \mathbb E[(\widehat R'_i)^2]\le (1-1.4998(1-\sigma))^\Delta\le \Delta^{-1.499}.
\]
For either average the summands are independent across vertices,
bounded by $20L \Delta^{-0.247}$ with variances at most
$400L^2\Delta^{-1.499}$. Bernstein's inequality shows that an absolute
deviation greater than $\Delta^{-1-0.243}/4$ costs at most
\[
 2\exp\{-c n \Delta^{-1+0.004}/L^2\}.
\]
For the average of $(\widehat R'_i)^2$ the summands are bounded by
$\Delta^{-0.494}$ and the variances by $\Delta^{-0.494-1.499}$. The same
inequality at upper threshold $\Delta^{-1-0.492}/2$ gives failure
probability at most $\exp(-c n \Delta^{-1+0.002})$.
Both bounds pay for the polynomial conditioning cost at fixed $\Delta$
and the $\exp(O(nL^5/\Delta))$ choices of supports, rounded colors and
subsets for all sufficiently large $\Delta$. The error bounds are uniform
in the exposed internal pairing, so no union over those pairings is
needed. Undoing the rounding changes each product, including its
truncated version, by a relative factor $1+O(\Delta^{-3})$ since every
factor is at least $0.49$. This proves the estimates, in fact with
an absolute error in \eqref{eq:critical-Y}.

For the exceptional-set assertion, use a separate union bound over $T_*$
alone. In fact we prove that for every set $T_*$ with
$1.9992L\le \Delta|T_*|/n\le3L$, at most $L^4n/\Delta$ vertices outside
$T_*$ have $\deg_{T_*}<0.36L$. The upper size restriction holds
in the lemma because $t_*\le w/0.498$. Expose the internal
pairing of $T_*$ and color slots outside $T_*$ as before,
using just membership in $T_*$. On internal pairings with
$e(T_*,T_*)=O(nL^2/\Delta)$, the number of $T_*$ hits at each
exterior vertex under independent coloring has binomial mean
$(\Delta|T_*|-e(T_*,T_*))/(n-|T_*|)\ge1.999L$ for large $\Delta$.
Since $J(1.999,0.36)>1.02$, the probability of fewer than
$0.36L$ hits is at most $\Delta^{-1.02}$. The probability of at
least $L^4 n/\Delta$ such exterior vertices is therefore at most
\[
  \left(\frac{e\,\Delta^{-0.02}}{L^4}\right)^{L^4 n/\Delta}
     =\exp(-\Omega(n L^5/\Delta))
\]
by the binomial upper tail. This covers both conditioning and
all $\exp(O(nL^2/\Delta))$ choices of $T_*$.
The simplicity probability stays positive for fixed $\Delta$,
completing the proof.
\end{proof}

\subsubsection{A second-moment version of the cut estimate}
\label{sec:critical-cut}
An additional simultaneous graph event, using the proof of
\eqref{cr:cut}, is
\[
 |e(I,J)-q_{IJ}|\le C(\sqrt{Lk q_{IJ}}+Lk),\qquad
 k=|I|+|J|,\quad q_{IJ}=\Delta|I||J|/n .
\]
Indeed for $k\ge n/\Delta$ apply the same exponential moment argument
to each fixed pair with deterministic parameter
$\min\{1/2,\sqrt{Lk/q_{IJ}}\}$, omitting the trivial empty pair.
The exceptional probability bound and union bound are unchanged,
as the parameter depends on sizes only. If $k<n/\Delta$ use the
small-set estimate and $q_{IJ}\le k$.

For nonnegative $x,y\le1$, set
$X=\Delta\langle x\rangle$, $X_2=\Delta\langle x^2\rangle$, and
$X(a)=\Delta\langle\mathbf1_{\{x>a\}}\rangle$ for levels $a>0$.
Use analogous notation for $y$. After multiplication by $\Delta/n$
the cut estimate on levels $a,b$ has right side at most
\[
 C\big(\sqrt L(X(a)\sqrt{Y(b)}+Y(b)\sqrt{X(a)})+L(X(a)+Y(b))\big).
\]
Moreover
\[
 \int_0^{\|x\|_\infty}\sqrt{X(a)}\,\dd a
      \le \Delta^{-3/2}+\sqrt{L X_2},
\]
by bounding $X(a)\le \Delta$ below $\Delta^{-2}$ and applying Cauchy--Schwarz
with $\int_{\Delta^{-2}}^1\dd a/a=2L$ and
$\int_0^1 a X(a)\,\dd a=X_2/2$ above this cutoff.
Integration thus gives, with $A^\circ y=Ay-\Delta\langle y\rangle$,
\begin{equation}\label{eq:critical-cut}
 |\Delta\langle x A^\circ y\rangle|
 \le C L\big[X(\sqrt{Y_2}+\|y\|_\infty+\Delta^{-3/2})
             +Y(\sqrt{X_2}+\|x\|_\infty+\Delta^{-3/2})\big].
\end{equation}
When passing to empirical limits the suprema can be replaced by
any deterministic upper bounds holding in the limit, by clipping
the finite approximants at these bounds before applying the estimate.

\subsubsection{Refining the near-extremal case}
\label{crit:high2}

Suppose $\Delta\av \psi\ge(1-6\delta)L$ at the original cutoff.
Keep $T,t,D_T$ unchanged and put
$T_*=\{p>0.498\}$ and $t_*=\Delta\av{\one_{T_*}}$.
Since $\theta s\le L+2\ell-\Delta^{-0.01}$ for large $\Delta$, by
$s/2=L-\ell+O(1)$ and $\theta\le1/2+5\ell/(4L)$,
\eqref{crit:saturation} gives
\[
 D_T+0.04(s-t)_+\le6\delta L+2\ell .
\]
Using $\theta\ge.4995$ and $\delta=10^{-7}$ we obtain
\begin{equation}\label{crit:tstar}
 t\ge s-\frac{6\delta L+2\ell}{0.04}\ge1.9999L,\qquad
 t_*\ge t-\frac{D_T}{0.0015}\ge1.9994L .
\end{equation}
We replace counting separate occupation bands by integrating a
single tail estimate. Choose a nonatom
$\tau_f\in[\Delta^{-0.245}/2,\Delta^{-0.245}]$, put $d=10^{-6}$ and
reset ${\mathcal H}=\{p>\tau_f\}$, $\psi=p\one_{\mathcal H}$, $w=\Delta\av\psi$. Write
$u=\Delta\Pr(d<p\le 0.35)$ and $J=\Delta\av{p\one_{\{\tau_f<p\le d\}}}$.
Then
\begin{equation}\label{crit:second}
\begin{split}
 0.35u&\le 0.468(s-t)_++O(\Delta^{-0.241}),\\
 J&\le 0.0001(s-t_*)_++O(\Delta^{-0.241}),\qquad \Delta\Pr({\mathcal H})\le L^4,\\
 (1-6\delta)L\le w&\le \theta s-\tfrac12D_T-0.02(s-t)_++O(\Delta^{-0.241}).
\end{split}
\end{equation}
Indeed use \eqref{crit:joint} with $T$ and $\{d<p\le 0.35\}$.
Each such site sees at most $40$ neighbors in $T$ by \eqref{cr:bp}
since each costs at least $-\log(0.65)$. If $u\ge\Delta^{-0.241}$,
the coefficient on the left after moving the entropy term over
is at least $0.999t-40\log1000-1-1.241L\ge 0.75L$.
Since the right side is at most $(1+L)(s-t)_++\Delta^{-1}$,
this gives the first line.

For $\tau_f\le y\le d$ let $q(y)=\Delta\Pr(y<p\le d)$.
Use \eqref{crit:joint} for $T_*$ and this set with pair weight
$r=0.18$ in place of $0.001$ (replace $0.999,\log1000$ by
$1-r,\log(1/r)$ in the same proof). There is just one additional
graph event for all sets. The passage by nonatoms above each
threshold as in \eqref{crit:saturation} therefore works for every $y$.
By \eqref{cr:bp} each site counted has at most
$\log(\lambda/y)/0.689$ neighbors in $T_*$, since $-\log(0.502)>0.689$.
If $q(y)\ge\Delta^{-0.246}/y$, its coefficient is at least
\[
 (1-r)t_*-\frac{\log(1/r)}{0.689}\log(\lambda/y)
       -1-1.246L+\log(1/y)\ \ge\ 0.02L .
\]
Indeed $\log(1/y)\le 0.245L+\log2$ and
$0.82\cdot1.999-1.246-(2.49-1)\cdot.245>0.02$.
Thus $q(y)\le 51(s-t_*)_++O(1/(\Delta L))+\Delta^{-0.246}/y$.
At $\tau_f$ this gives the population bound since $q(\tau_f)=O(L)$. For the mass, layer cake gives
$J=\tau_f q(\tau_f)+\int_{\tau_f}^d q(y)\,\dd y$.
The integrated error is $O(L\Delta^{-0.246})$ and $51d<0.0001$.
Finally $w\le\theta t-D_T+0.35u+J$ and the original high mass
is retained. Use $t\le s+2/(\Delta L)$,
$(s-t_*)_+\le(s-t)_++t-t_*$ and $D_T\ge 0.0015(t-t_*)$
to obtain the last line.
\subsubsection{Recovering the exterior density and the effective field}
Apply the preceding estimates along the empirical approximation.
Use nonatoms decreasing to each strict occupation threshold in
the case of atoms. In particular thresholds above $0.498$ give
admissible approximating sets $T_*$. The hypotheses in
Lemma~\ref{lem:critical-hit} have slack in the sizes and both
bounds for $w$ by \eqref{crit:tstar} and \eqref{crit:second}.
Indeed $(1-6\delta)L\le w\le\theta s+O(\Delta^{-0.241})\le L+2\ell$.
All statistics are bounded at fixed $\Delta$.

Put $m=p\one_{{\mathcal H}^c}$, $M=\Delta\av m$ and $b=\log\lambda$.
For $p>0.35$ the logistic derivative gives $\theta-p_i\ge 0.22z_i$
since $p_i$ and $\theta$ lie in $[0.35,0.5001]$. Thus
\[
 0.22\Delta\av{\deg_T m}\le D_T\le6\delta L+2\ell .
\]
Outside ${\mathcal H}$ at most $L^4/\Delta$ of the vertex mass has $\deg_{T_*}<0.36L$.
As $\deg_T\ge \deg_{T_*}$ and $m\le \Delta^{-0.245}$, we have
\[
 0<M\le L^4 \Delta^{-0.245}+\frac{6\delta L+2\ell}{0.0792L}<0.0002
\]
for large $\Delta$. Here ${\mathcal H}^c$ has positive mass. The low-site identity
\eqref{cr:low} (by the same pointwise calculation) applied at the refined threshold reads
$m_i=\lambda R_i\exp(-(Am)_i-\xi_i)$, with
$0\le\xi_i\le C \Delta^{-0.245}(L+(Am)_i)$ there.
On low sites with $\deg_{T_*}\ge.36L$ we have $R_i=R'_i$, hence
$m_i\le\lambda R'_i$. The second moment in
Lemma~\ref{lem:critical-hit} gives
\[
 \Delta\av{m^2}\le \lambda^2 \Delta^{-0.492}+L^4\Delta^{-0.490}\le \Delta^{-0.489}.
\]
For any nonnegative test $v\le \Delta^{-0.245}$ with
$\Delta\av v\le10L^2$, $\Delta\av{v^2}\le \Delta^{-0.489}$, supported on low
sites and passing by finite approximation, \eqref{eq:critical-cut}
with $x=m,y=v$ and the pointwise bound on $\xi$ give
\eqref{crA:test} in Appendix~\ref{sec:tests}.

The estimates just established are precisely the inputs for the two
tests in Appendix~\ref{sec:tests}, which concludes Theorem~\ref{th:refine}.

\subsection{How to obtain a single witness}\label{sec:tests}
We now complete the proof, using the estimates just obtained. Write $\av{\cdot}$ for expectation at the uniform
root and $A$ for neighbor summation. We use $m$ locally for a field
of low marginals, unrelated to the size of an anchor. With a cutoff
$\tau_f\in[\Delta^{-0.245}/2,\Delta^{-0.245}]$ chosen at a nonatom, set
\[
 {\mathcal H}=\{p>\tau_f\},\quad \psi=p\one_{\mathcal H},\quad m=p\one_{{\mathcal H}^c},
 \qquad w=\Delta\av\psi,\quad M=\Delta\av m.
\]
Let $T=\{p>0.35\}$, $T_*=\{p>0.498\}$, and let $t,t_*$ be their root
probabilities multiplied by $\Delta$. Retain $u,J$ of \eqref{crit:second}.

Appendix~\ref{sec:refined} first rules out $\lambda<0.999$.
For the remaining case it gives $t\le s+2/(\Delta L)$,
$0<M<0.0002$ and the tail estimates \eqref{crit:second}. The
tree recursion on ${\mathcal H}^c$ takes the form
\[
 m_i=\lambda R_i\exp(-(Am)_i-\xi_i),\qquad
 R_i=\one_{\{i\notin {\mathcal H}\}}\prod_{j\sim i}(1-\psi_j).
\]
The product $R_i$ is the cost of avoiding the high sites. To use
it as a weight in an average, truncate at
$R'_i=\min(R_i,\Delta^{-0.247})$. Lemma~\ref{lem:critical-hit}
is used in the following form. For $Y\subseteq T_*$ obtained by
finite approximation, the two estimates are
\begin{align*}
 \Delta\av{R'}&=\Delta e^{-w}+O(\Delta^{-0.243}),\\
 \Delta\av{R'\min(\deg_Y,20L)}
 &\ge \Delta e^{-w}\,\Delta\av{\one_Y(1-p)}-\Delta^{-0.243}.
\end{align*}
The factor $1-p$ in the second estimate is essential. A neighbor
in $Y$ already contributes its vacancy probability to the product.
Counting hits as if they were independent of this weight would
change the activity inferred at the high sites.

We need one further estimate to control the effect of the low
sites on each other. On ${\mathcal H}^c$ the recursion error satisfies
$0\le\xi_i\le C\Delta^{-0.245}(L+(Am)_i)$. Appendix~\ref{sec:refined}
shows that $\Delta\av{m^2}\le\Delta^{-0.489}$ and that every
low-site test $0\le v\le\Delta^{-0.245}$ obtained by finite
approximation with $\Delta\av v\le10L^2$ and
$\Delta\av{v^2}\le\Delta^{-0.489}$ satisfies
\begin{equation}\label{crA:test}
 |\Delta\av{v(Am-M)}|+\Delta\av{v\xi}=O(L^4\Delta^{-0.244}) .
\end{equation}
Here finite approximation means that the marked local tests
arise as limits of tests on the finite graphs. This qualification
allows us to use the graph estimates after taking the local limit.

\paragraph{Total mass of low sites.}
First take $v=R'/(\Delta\av{R'})$. This is admissible since
$\Delta\av{R'}\ge L^{-2}/2$ by \eqref{eq:critical-mean},
$R'\le \Delta^{-0.247}$ and $\Delta\av{(R')^2}\le \Delta^{-0.492}$.
Jensen's inequality and $R\ge R'$ give
\[
 M\ge\lambda \Delta\av{R'}\exp(-M-O(L^4\Delta^{-0.244})).
\]
In particular $\Delta\av{R'}=O(1)$ and $M\ge cL^{-2}$.
For the other direction, $\log(R_i/R'_i)$ vanishes if
$\deg_{T_*}(i)\ge 0.36L$ on low sites and is at most $0.247L$
everywhere on low sites. Using \eqref{crA:test} with $v=m$,
the log-sum inequality gives, omitting zero terms,
\[
 M\log\frac{M}{\lambda \Delta\av{R'}}
 \le \Delta\av{m\log(m/(\lambda R'))}
 \le -M^2+O(L^5\Delta^{-0.244}).
\]
Together with \eqref{eq:critical-mean} these bounds imply
\begin{equation}\label{crA:match}
 \log M=b+L-w-M+O(\Delta^{-0.242}).
\end{equation}

\paragraph{Effective activity at high sites.}
For $Y\subseteq T_*$ passing by finite approximation, take
$v=R'\min(\deg_Y,20L)$. It is supported on low sites, with
$\Delta\av v\le20L\Delta\av{R'}=O(L)$ and
$v\le20L\Delta^{-0.247}\le\Delta^{-0.245}$. Moreover,
\[
 \Delta\av{v^2}\le400L^2\Delta\av{(R')^2}
 \le400L^2\Delta^{-0.492}\le\Delta^{-0.489},
\]
since $400L^2\le\Delta^{0.003}$ eventually. Thus \eqref{crA:test}
applies. Using $e^{-x}\ge1-x$ at
$x=Am-M+\xi$ gives
\begin{align*}
 \Delta\av{\one_Y Am}
 &=\Delta\av{\deg_Y m}
 \ge\lambda e^{-M}\big(\Delta\av v-O(L^4\Delta^{-0.244})\big)\\
 &\ge M \Delta\av{\one_Y(1-p)}-O(L\Delta^{-0.242})
\end{align*}
by \eqref{eq:critical-Y} and \eqref{crA:match}. On $T_*$,
\eqref{cr:bp} gives $(1-p_i)z_i\ge(Am)_i$. Put
$h(y)=e^y/(1+e^y)$ and take $Y=T_*\cap\{z<M\}$, approximating
$p>h(b-M)$ by nonatoms from above. As $1-p_i\ge.499$, we obtain
$\Delta\av{\one_{T_*}(M-z)_+}=O(L\Delta^{-0.242})$. Since $p_i=h(b-z_i)$,
\begin{align*}
 w&\le t_* h(b-M)+0.498(t-t_*)+0.35u+J
        +O(L\Delta^{-0.242})\\
  &\le s h(b-M)+O(\Delta^{-0.241}).
\end{align*}
Indeed $h(b-M)>0.499$ since $b\ge\log 0.999$ and $M<0.0002$.
By \eqref{crit:second} the positive corrections to $t_*h(b-M)$
are bounded by $0.498(t-t_*)+0.468(s-t)_+
+0.0001(s-t_*)_++O(\Delta^{-0.241})$. Now
$(s-t_*)_+\le(s-t)_++(t-t_*)$ and $t\le s+2/(\Delta L)$,
so both coefficients are absorbed. In particular \eqref{crA:match}
implies
\begin{equation}\label{crA:profile}
 g(M,b)=L-\log M+b-M-s h(b-M)\le O(\Delta^{-0.241}).
\end{equation}

\begin{proof}[Conclusion of Theorem~\ref{th:refine}]
The scaled total occupation is $\Delta\av p=w+M$. Rearranging
\eqref{crA:match} gives the second estimate in \eqref{fine:occupancy}
with the very same $M$ as in \eqref{crA:profile}. This avoids any
need to identify $M$ with the coarser variable $x$.
For $\log 0.999\le b\le 5\ell/L$ the function $g(\cdot,b)$ is
decreasing up to $1/L$ and increasing from $4/L$ to $0.04$ by its
derivative. On $[1/L,4/L]$ we have $g_b\le-L/3$.
If $b\le b_\star-\Delta^{-0.24}$, then $g(M,b)\ge (L/3)\Delta^{-0.24}$,
contradicting \eqref{fine:occupancy}. The entry argument already
excluded $\lambda<0.999$.
\end{proof}

\section{Insertion fields and sparse supports}\label{m:field}
On the fast side, Appendices~\ref{m:rig} and~\ref{app:refinement} identify the local spin limit
under a low-energy tilt. A small Rayleigh quotient could nevertheless come from
differences carried by very few vertices. To test for this possibility,
we separate coordinates of the gradient according to their size.
Keeping only some coordinates can violate the square identities of
a gradient. The following quadratic form accommodates that operation.

\subsection{A form on legal insertions}

Let $G$ be a simple graph on $n$ vertices with maximum degree at most
a fixed $\Delta\ge3$. Fix $\Lambda=1.05$ and $0<a\le1$, and on independent sets give the law
$\mu(X)\propto\prod_{i\in X}\lambda_i$ for $a\le\lambda_i\le\Lambda$.
A one-form $\omega $ assigns a real number $\omega _i(X)$ to every
$i\in V_X=V(G)\setminus N[X]$, with $N[X]$ the closed neighborhood.
We use $X+i=X\cup\{i\}$, $X-i=X\setminus\{i\}$. Define
\begin{align*}
 E(\omega )&=\E_\mu Q_\omega (X),\qquad
 Q_\omega (X)=\sum_{i\in V_X}\lambda_i \omega _i(X)^2,\\
 H(\omega )&=\E_\mu\sum_{i\in V_X}\sum_{j\in V_X\setminus N[i]}
       \lambda_i\lambda_j(\omega _i(X+j)-\omega _i(X))^2,\\
 K(\omega )&=\E_\mu\sum_{i\in V_X}(1+\lambda_i)\lambda_i \omega _i(X)^2
       +H(\omega )+\E_\mu\sum_{\substack{i\sim j\\i,j\in V_X}}
           \lambda_i\lambda_j \omega _i(X)\omega _j(X).
\end{align*}
The last sum counts both orientations. The generator $\cL$ inserts
at rate $\lambda_i$ on legal sites and removes at rate one on
occupied sites. For $\omega =\nabla f$, where
$\nabla_i f(X)=f(X+i)-f(X)$, the identities below give
$E(\omega )=\langle f,-\cL f\rangle_\mu$ and $K(\omega )=\|\cL f\|_2^2$.
The localized forms need not be gradients.

The algebra behind these identities is the weighted
version of the discrete Hodge identity (see~\cite[Section~2.3]{lim}
for the linear algebra and~\cite{dkm} for cubical complexes).
Here the faces are squares of compatible insertions. For gradients the identity is a generator-square calculation
as in~\cite{bochner,brgobel}. For a related first-order operator
in a continuum setting see~\cite{chan}. What we need in addition is a lower
bound after multiplying a gradient by a configuration-dependent
cutoff, which can create curl. Give the one-forms squared norm $E(\omega )$ and
write $U=\nabla^*$, so
\[
 U\omega (X)=\sum_{i\in X}\omega _i(X-i)-\sum_{i\in V_X}\lambda_i \omega _i(X).
\]
For each unordered nonedge $\{i,j\}$ with $i,j\in V_X$, order it
by its labels and put
\[
 (T\omega )_{ij}(X)=\omega _j(X+i)-\omega _j(X)-\omega _i(X+j)+\omega _i(X).
\]
The squared norm on these squares is the sum with weights
$\mu(X)\lambda_i\lambda_j$. Then
\begin{equation}\label{df:hodge}
 K(\omega )=\|U\omega \|_2^2+\|T\omega \|^2 .
\end{equation}
To see this, collect diagonal terms in $\|U\omega \|_2^2$ by deleting
the occupied site, giving the diagonal of $K$. Neighboring sites
contribute only when both are legal, giving the adjacency term.
For nonneighbors, collect the terms from $X,X+i,X+j,X+i+j$
with both $i$ and $j$ legal in $X$. They give twice the product
of the two differences in $T\omega $ with the same square weight. Adding
$\|T\omega \|^2$ leaves their squares, precisely $H(\omega )$.
Also $U\nabla=-\cL$ and $T\nabla=0$.

Bounding just the
adjacency term by the bottom eigenvalue of $A_G$ would discard $H$.
For homogeneous activities the resulting bound is
\[
 K(\omega )\ge (1+\lambda+\lambda\lambda_{\min}(A_G))E(\omega ).
\]
It explains the scale of the spectral criterion in~\cite{brchen,brgobel}.
To use the positive term $H$ we need to know where the energy lies.

\subsection{A lower bound on sparse supports}\label{df:graph-intro}

Use $E,H,K$ and $V_X$ as in Appendix~\ref{m:field}.
The sparse estimate allows arbitrary site activities in
$[a,\Lambda]$, with $0<a\le1$ and $\Lambda=1.05$.

Suppose that for each fixed $R$ and $\eta>0$ there is a
$\rho>0$ such that eventually
\begin{equation}\label{df:graph}
\begin{split}
 &\text{every radius-$R$ ball contains at most one cycle,}\\
 &|E(G[W])|\le(1+\eta)|W|\quad\text{whenever }|W|\le\rho n.
\end{split}
\end{equation}
The sparse support theorem below uses only one choice of $R,\eta,\rho$ for fixed
$\Delta,a$. For a uniform simple $\Delta$-regular graph the corresponding
event has probability tending to one as $n\to\infty$ with $n\Delta$ even.
Indeed in a pairing, exposing a ball, including all stubs at its
boundary, takes $O_{R,\Delta}(1)$ steps, each with conditional collision
probability $O_{R,\Delta}(1/n)$. Two collisions at any root have total
probability $O_{R,\Delta}(1/n)$ by a union bound. For $k\le\rho n$ and
$j=\lfloor(1+\eta)k\rfloor+1\le \Delta k/2$, a union bound for $j$ pairs
within a $k$-set is at most
\[
  \binom nk\binom{\Delta^2 k^2}j(2/(n\Delta))^j
      \le [C_{\Delta,\eta}(k/n)^\eta]^k
\]
if $\rho$ is small. Here each prescribed collection of disjoint
pairs has probability at most $(2/(n\Delta))^j$. The bounds are
geometrically summable for small enough $\rho$ and tend to zero
for each fixed $k$. Conditioning on simplicity costs a bounded
factor for fixed $\Delta$ by \cite[Corollary 1.2]{dfjan}.
Both graph estimates are hereditary if $n$ in the size cutoff
remains the number of vertices of the host.

\begin{thm}[Sparse support]\label{df:main}
There are $c=c(\Delta,a)>0$ and $\delta>0$, independent of $n$, such that
for all sufficiently large $n$, simultaneously for every such activity
vector and every one-form $\omega $,
\[
 \left|\{i\in V_X:\omega _i(X)\ne0\}\right|\le\delta n
 \quad\text{for every }X
 \qquad\Longrightarrow\qquad K(\omega )\ge c E(\omega ).
\]
The number $\delta$ may depend on the cutoff $\rho$ in
\eqref{df:graph}. A graph induced on a subset of the host is allowed
with the same cutoff $\delta n$.
\end{thm}

\subsection{Uniform local inputs}

\begin{lem}\label{df:local}
On every finite graph with at most one cycle, with the bounds on
degree and activities above, there are constants $C=C(\Delta,a)<\infty$
and $\gamma=\gamma(\Delta,a)>0$ such that
\begin{equation}\label{df:local-bounds}
 \Ent_\mu f^2\le C E(\nabla f),\qquad
 K(\omega )\ge\gamma E(\omega )
\end{equation}
for every function $f$ and every one-form $\omega $.
These constants are uniform under feasible pinnings after deleting
fixed and forced sites.
\end{lem}

\begin{proof}
We begin with a short proof of spectral independence in the range used
here. A wider range of homogeneous activities is studied in~\cite[Theorem 7]{dfcyyz}. On a tree put
$p_i=\mu(i\in X)$, $r_i=p_i/(1-p_i)$. Neighboring indicators have
correlation $\rho_{ij}=-\sqrt{r_i r_j}$. Given vacancy of the center,
the branches are independent, so
\[
 r_i=\lambda_i\prod_{j\sim i}
       \left(1-\frac{p_j}{1-p_i}\right),
 \qquad
 \sum_{j\sim i}\rho_{ij}^2
 \le (1+\Lambda)r_i\sum_{j\sim i} p_j
 \le (1+\Lambda)r_i\log(\Lambda/r_i)\le 0.793.
\]
Here $\Lambda(1+\Lambda)/e<0.793$ and $r_j\le\Lambda$ implies $r_j\le(1+\Lambda)p_j$.
Root the tree, and let $Y_i$ be the centered indicator divided by
its standard deviation. For nonroot $i$ let
$(BY)_i=\rho_{i,\mathrm{par}(i)}Y_{\mathrm{par}(i)}$, with root
row zero. The entries of $(I-B)Y$ are pairwise orthogonal of variance
at most one. Indeed, in any order with parents before children, the
conditional expectation of $Y_i$ given the past is its regression on
the binary parent by the tree Markov property. Since
$\|B\|\le\sqrt{0.793}$ by the column bound and disjoint column
supports, the correlation matrix has norm at most
$B_0=(1-\sqrt{0.793})^{-2}$. This applies componentwise on a forest.

If $v$ is on the one cycle, let $F=\sum_i b_i\one_{\{i\in X\}}$
and center it by its conditional mean given $v$ vacant. The
contribution from $v$ vacant to this centered square is at most
$B_0\sum_{i\ne v}p_i b_i^2$ by the forest estimate. Removing $v$
from states containing it maps injectively into this slice with
weight ratio $\lambda_v\le\Lambda$. Their contribution is at most
$2\Lambda$ times the first one plus $2p_v b_v^2$. Thus the normalized
correlation matrix has norm at most $(1+\Lambda)((1+2\Lambda)B_0+2)$ since $1-p_i\ge1/(1+\Lambda)$.
All these bounds hold under pinnings by applying them to the remaining
graph.

This is the required spectral independence bound for binary variables.
Explicitly, an influence matrix acting on functions of each spin
kills functions constant on each individual spin. Modulo those
functions, its off-diagonal coefficients are the pairwise covariances
divided by the variances of the conditioning spins. The resulting
matrix is similar to the correlation matrix minus the identity.
Each positive conditional marginal is bounded below by
$\min\{1/(1+\Lambda),a/(\Lambda+(1+\Lambda)^\Delta)\}$, by conditioning off a closed neighborhood.
Every feasible pinning has connected support by deletion to the empty
free set. Write $q$ for the preceding lower bound on positive
marginals. To accommodate varying activities we use the general
block version of Chen, Liu and Vigoda \cite[Lemma 2.5]{dfclv}.
Fix $\alpha=q^2/(8\Delta^2)$. For a graph of sufficiently large size $m$,
take $A$ uniform of size $\lceil\alpha m\rceil$. The lemma gives
\[
 \Ent_\mu f^2\le C(\Delta,a)\E_A\mu[\Ent_A f^2],
\]
where the entropy inside is conditional on the exterior of $A$.
The factor $m/|A|$ is included in the constant.
This law is a product over the components induced by $A$.
On a component of size $k$, each feasible atom has mass at least
$q^k$ by sequential conditioning. Comparing any two states by
deletions and then additions along a simple path of length at most $2k$
gives $\Var(f)\le k q^{-k}E(\nabla f)$ there, since each birth edge
has weight equal to its upper atom. Also
$\Ent(f^2)\le\Var(f^2)/\E f^2\le4q^{-k}\Var(f)$,
by $\log u\le u-1$ and the pair formula for variance.
After tensorization and averaging over the exterior, each coordinate
energy is therefore charged at most
\[
 \sum_{k\ge1}4k q^{-2k}\Delta^{2k-2}(2\alpha)^k<\infty .
\]
Indeed the number of connected $k$-sets at a given site is bounded
by the number of length $2k-2$ walks from it by tree traversal,
and each is included in $A$ with probability at most $(2\alpha)^k$.
For bounded sizes use the same path estimate on the full graph.
The first inequality in \eqref{df:local-bounds} gives a scalar
gap $\gamma_0>0$ for $-\cL$, by testing $1+\epsilon f$ and expanding
at zero.

For general one-forms use the identity \eqref{df:hodge} of
Appendix~\ref{m:field}, with $U=\nabla^*$ and $T$ the square curl.

For a forest, after multiplying all coordinates with index $i$ by
a bipartition sign $\sigma_i$, every off-diagonal coefficient of
$K$ is nonpositive. Indeed within $H$ the same sign occurs at both
ends, whereas adjacent indices have opposite signs. A minimum
Rayleigh vector can therefore be chosen nonnegative in this gauge
by taking absolute values. It has nonzero inner product with the
gradient of $\sum_{i\in X}\sigma_i$, since this gradient is strictly
positive in the gauge. The gradient subspace is invariant by
\eqref{df:hodge}, and on it the minimum Rayleigh quotient is at
least $\gamma_0$ by the scalar gap. The projection of the minimum
vector onto this subspace is a nonzero minimum vector, proving
the full one-form bound on forests.

For the graph with one cycle, the scalar gap still bounds $K$ on
the gradient subspace. To bound its orthogonal complement it
suffices to prove
\[
 \inf_f E(\omega -\nabla f)\le ((1+2\Lambda)/\gamma_0+2)\|T\omega \|^2 .
\]
On the slice where a chosen cycle vertex $v$ is absent, project
the restricted form onto gradients, writing the projection as
$\nabla f_0$. The residual has zero divergence on this forest, so
its energy in the original weights is at most $1/\gamma_0$ times
the squared curl norm on squares with $v$ absent, by the forest
bound. Extend $f_0$ by $f(X+v)=f_0(X)+\omega _v(X)$ at each legal
addition of $v$. The error is zero on edges adding $v$. On each
edge adding $i$ above the slice it equals the corresponding residual
below plus the signed curl on the intervening square. The upper
edge has weight $\lambda_v$ times the lower edge and precisely
the square weight. Bounding the square by twice the two squares
proves the claim. Orthogonal splitting now proves
\eqref{df:local-bounds}.
\end{proof}

\subsection{Local partitions of sparse sets}

\begin{lem}\label{df:part}
Given $\zeta>0$ there are $\eta>0$ and a finite integer $r$,
depending only on $\Delta,\zeta$, with the following construction for
each vertex set $W$. Using random seeds independent of $W$, it
partitions $W$ into blocks of graph diameter at most $r$. For each
$i$, membership of $i$ and the identity of its entire block are
determined by $W$ in the radius-$r$ ball about $i$, along with the
seeds and the fixed graph. Whenever $|E(G[U])|\le(1+\eta)|U|$ for
every $U\subseteq W$, the expected number of edges of $G[W]$
between distinct blocks is at most $\zeta |W|$.
\end{lem}
\begin{proof}
Take a large fixed integer $k$. From $W_0=W$ form $W_{t+1}$
by removing all vertices of degree at most one in $W_t$. Use the
core $W_t$ at a uniform random $t\in\{0,\ldots,k-1\}$. The expected
number of vertices there of degree at most one is at most $|W|/k$.
Under the edge assumption the number of core vertices of degree
at least three is at most $2\eta |W|$ plus twice the number of
vertices there of degree at most one, by summing degree minus two.
Cut all core edges incident to any of these higher-degree vertices.
In the resulting paths, cycles and isolated vertices, give each vertex
an independent continuous priority. Let each core vertex name the
minimum priority vertex within distance $k$ in this remaining core.
Cut an edge when its two endpoints name different vertices.
For adjacent vertices the two windows differ in at most two vertices,
and either are identical or have union of size at least $k$.
The conditional probability of a cut is at most $2/k$.
The expected number of all cuts is at most
$[2\Delta(\eta+1/k)+2/k]|W|$, as the remaining core has at most
$|W|$ edges. Choose $k$ large and $\eta$ small.

Take the connected components after all cuts, retaining every
edge involving stripped vertices. A component in the cut core
has ambient diameter at most $2k$ by its common name, and has
at most $2k+1$ vertices. The stripped forest cannot join distinct
core vertices. In reverse order of stripping, each reintroduced
vertex either attaches to at most one later vertex, or is paired
with a vertex removed in the same round, in which case neither
has a later neighbor. Thus at most $k$ further rounds of pendant
trees are attached, and components disjoint from the core have
diameter at most $2k+1$. These observations also bound the internal
diameter of every final component by $4k+2$. The peeling status
within any ball uses only $k+1$ more layers, and the choice of the
two names for an edge uses at most $k+2$ further layers. Exploring
a component and its incident edges thus needs radius at most
$r=10k+20$, regardless of whether the edge assumption holds.
\end{proof}

\subsection{Freezing the labels on the selected blocks}

Write $F_i(X)=\lambda_i\one_{\{i\in V_X\}}\omega _i(X)^2$ and
$Q=\sum_i F_i$, using zero off the domain. For a fixed integer
$R\ge2$ let
\[
 \overline F_i(X)=\E_\mu[F_i\mid X\text{ off } B_R(i)].
\]
The following estimate is uniform in the radius whenever the
corresponding balls have at most one cycle:
\begin{equation}\label{df:tail}
 \sum_i\E_\mu F_i\one_{\{\overline F_i<\alpha F_i\}}
 \le \frac{C_{\Delta,a}}{\log(1/\alpha)-1}\,[E(\omega )+H(\omega )]
       \qquad(0<\alpha<e^{-1}).
\end{equation}
Indeed condition on the exterior of each such ball. The law on
the remaining sites has at most one cycle and inherits the activity
bounds. Apply Lemma~\ref{df:local} to $\sqrt{F_i}$. An insertion of
$j\notin N[i]$ leaves legality at $i$ unchanged, so these energy
costs summed over $i$ are bounded by $H(\omega )$ by the reverse triangle
inequality. An insertion at $j\in N[i]$ can only destroy legality
at $i$, costing at most $\Lambda(\Delta+1)E(\omega )$ in total. The integrated
conditional entropies are consequently at most
$C_{\Delta,a}[E(\omega )+H(\omega )]$. Their pointwise integrands can be written as
$F_i\log(F_i/\overline F_i)-F_i+\overline F_i\ge0$, with zero terms interpreted by
continuity on the conditional support. On $\overline F_i<\alpha F_i$ this
is at least $F_i(\log(1/\alpha)-1)$. This proves \eqref{df:tail}.
Uniformity in $R$ permits the radius to be chosen after $\alpha$.

For thresholds $\tau>0$ mark vertices in
$W=\{i:\overline F_i\ge\alpha\tau^2\}$ and use Lemma~\ref{df:part} with
$R=3r+3$. For any particular set $B$ the event that $B$ is one
of the blocks, with seeds fixed, is determined by the configuration
off $B$. Indeed it suffices to take a fixed $i\in B$ and ask if
its block equals $B$. If $B$ has diameter greater than $r$ the
event is impossible. Otherwise for each $j$ queried by the
partition algorithm, $B\subseteq B_R(j)$, so none of the queried
labels changes when the spins in $B$ change.

Consequently for any one-form $h$, the part of $K(h)$ consisting of
diagonals in selected blocks, ordered adjacency pairs internal to them,
and differences in $H(h)$ with both indices in a common block, is at
least
\begin{equation}\label{df:inside}
 \gamma\,\E_\mu\sum_{i\in W\cap V_X}\lambda_i h_i(X)^2 .
\end{equation}
To verify this, sum over candidate blocks $B$ and fix the exterior
of $B$. If selected, its free subgraph lies in a ball with at most
one cycle. Apply the second bound in Lemma~\ref{df:local} to the
restricted form. A free legal insertion in the conditional graph is
exactly a legal insertion in $B$ in the original graph, so all terms
agree. Invariance under internal updates was needed here. No
conditioning on sparsity of $W$ is made. The estimate holds also
after averaging the seeds, and every excluded term of $H(h)$
is nonnegative.

\subsection{Proof of the sparse bound}
\begin{proof}[Proof of Theorem~\ref{df:main}]
The absolute value of the adjacency term is at most $\Delta\Lambda E(\omega )$
by $2|xy|\le x^2+y^2$ and $\lambda_i\le\Lambda$. We may assume
$H(\omega )\le\Lambda(\Delta+1)E(\omega )$.

We first localize by absolute amplitude. Define
$\chi(t)=\cos(\pi t/2)$ for $|t|\le1$ and zero otherwise.
For $u>0$ let $p(u)$ be the unit vector with entries
$\chi((\log u)/W_0-k)$ for $k\in\mathbb Z$, where $W_0\ge1$.
Its Euclidean speed in $\log u$ is at most $\pi/(2W_0)$.
Set $\omega _i^k(X)=\omega _i(X)p_k(\sqrt{\lambda_i}|\omega _i(X)|)$, using
zero when $\omega _i(X)=0$, and $\tau_k=e^{(k-1)W_0}$. Whenever $\omega _i^k\ne0$
we have
\[
 \tau_k^2\le F_i\le e^{4W_0}\tau_k^2.
\]
Then
\begin{equation}\label{df:ims}
 \sum_k E(\omega ^k)=E(\omega ),\qquad
 \sum_k K(\omega ^k)\le K(\omega )+C_\Delta W_0^{-2}(H(\omega )+E(\omega )).
\end{equation}
For the kinetic terms, the change in a squared difference of values
$x,y$ is $xy\|p(|x|)-p(|y|)\|^2$ using the values
$x=\sqrt{\lambda_i}\omega _i(X)$, $y=\sqrt{\lambda_i}\omega _i(X+j)$.
This costs at most $C W_0^{-2}(x-y)^2$ because
$uv\log^2(u/v)\le(u-v)^2$ for $u,v>0$. The inequality follows
by writing $u/v=e^{2t}$ and using $|\sinh t|\ge |t|$.
For adjacency terms the same calculation, using the scaled values
at $i,j$, costs $C W_0^{-2}(F_i+F_j)$ per ordered pair. Zero
values give no change. Summing proves \eqref{df:ims}.

For each $k$ apply \eqref{df:inside} to $h=\omega ^k$ on the marks
$W_k=\{i:\overline F_i\ge\alpha \tau_k^2\}$ computed from the \emph{original}
form. Write $U_k(X)=\sum_{i\notin W_k,\,i\in V_X}\lambda_i(\omega _i^k)^2$.
Then
\[
 \sum_k \E_\mu U_k
 \le\sum_i\E_\mu F_i\one_{\{\overline F_i<\alpha F_i\}}
 \le C_{\Delta,a} E(\omega )/(\log(1/\alpha)-1).
\]
Indeed the first inequality uses $F_i\ge \tau_k^2$ whenever
$\omega _i^k\ne0$. All ordered adjacency terms touching an unmarked
vertex together cost at most
$2\Delta\Lambda\sqrt{U_k Q_{\omega ^k}}$ in absolute value at a configuration,
by Cauchy--Schwarz. Their summed expected cost is at most
$2\Delta\Lambda\sqrt{E(\omega )\sum_k \E_\mu U_k}$.

It remains to estimate the adjacency terms between distinct selected
blocks. On $|W_k|\le\rho n$, Lemma~\ref{df:part} bounds their
conditional expected cost, in absolute value, by
$2\Lambda\zeta e^{4W_0}\tau_k^2 |W_k|$. The geometric sum satisfies pointwise
\[
 \sum_k \tau_k^2 |W_k|\le
  \frac{\sum_i \overline F_i}{\alpha(1-e^{-2W_0})}.
\]
The expected numerator equals $E(\omega )$. On $|W_k|>\rho n$
use the bound $\Delta\Lambda Q_{\omega ^k}$ instead. By the hypothesis of the
theorem this is at most $\Delta\Lambda\delta n e^{4W_0}\tau_k^2$, which in turn
is at most $(\Delta\Lambda\delta/\rho)e^{4W_0} \tau_k^2 |W_k|$.
We used sparsity only to estimate errors after
\eqref{df:inside}.

Choose $W_0$ large enough to make the last error in
\eqref{df:ims} at most $\gamma E(\omega )/8$. Choose $\alpha$ small
enough that the lost mass times $\gamma$ and the terms touching
unmarked vertices together cost at most $\gamma E(\omega )/8$.
Choose $\zeta$ so that
$2\Lambda\zeta e^{4W_0}/[\alpha(1-e^{-2W_0})]\le\gamma/8$.
By the geometric sum this bounds the expected cost for
$|W_k|\le\rho n$ by $\gamma E(\omega)/8$ for any $\rho$.
Now fix $\eta,r,R$ in Lemma~\ref{df:part} and \eqref{df:inside},
then $\rho$ in \eqref{df:graph}. Finally choose $\delta$ so that
$\Delta\Lambda\delta e^{4W_0}/[\rho\alpha(1-e^{-2W_0})]\le\gamma/8$.
The same sum bounds the cost for $|W_k|>\rho n$ by $\gamma E(\omega)/8$.
Together the four errors give $K(\omega)\ge\gamma E(\omega)/2$.

\end{proof}

\subsubsection{A version with distances truncated}
Write $H_{\le k}$ for the restriction of $H$ to pairs at graph
distance at most $k$, with $H_{\le\infty}=H$. Put
$K_{\le k}=K-H+H_{\le k}$. The proof of Theorem~\ref{df:main}
gives the same estimate with $K_{\le k}$ for all $k\ge k_0(\Delta,a)$,
including infinity. Indeed assume $H_{\le k}\le\Lambda(\Delta+1)E$ or the
result is immediate. The amplitude split is valid for any
selection of kinetic terms. The proof of \eqref{df:tail} only uses
those with the second index in $B_R(i)$, and \eqref{df:inside}
only needs those inside one block. The parameters through the
choice of $R$ depend only on $\Delta,a$. Take $k_0\ge R$.
Thus none of the estimates requires more distant pairs.

\subsubsection{Separating concentrated coordinates}

Use $x_i=\sqrt{\lambda_i}\,\one_{\{i\in V_X\}}\omega _i$,
$R=\|x\|_2$, and $v=x/R$ with $v=0$ at $R=0$. For a prime
denoting the value after the indicated addition, define
\begin{equation}\label{br:angular}
 I(\omega )=\E_\mu\sum_{j\in V_X}\lambda_j R R'\|v-v'\|_2^2 .
\end{equation}

Choose $B\ge1/\sqrt\delta$, $W\ge1$ and let
$p(t)=(\cos\beta(t),\sin\beta(t))$, where $\beta$ is zero up to
zero, linear of slope $\pi/(2W)$ on $[0,W]$, and constant thereafter.
Split $\omega _i$ into $h_i,l_i$ by multiplying by the two entries of
$p(\log(\sqrt n\,|v_i|/B))$, respectively, taking both outputs
zero at a zero coordinate. At each configuration $l$ has at most
$\delta n$ nonzero entries and $\lambda_i h_i^2\le B^2 e^{2W}R^2/n$.
For any $k$ we have
\begin{equation}\label{br:ims}
 E(h)+E(l)=E(\omega ),\qquad
 K_{\le k}(h)+K_{\le k}(l)
 \le K_{\le k}(\omega )+C_\Delta W^{-2}\big(I(\omega )+E(\omega )\big).
\end{equation}
Indeed for a kinetic pair the extra cost, before weighting the
insertion, is bounded by
\[
 C W^{-2}RR'|v_i v_i'|\log^2(|v_i|/|v_i'|)
\le C W^{-2}RR'(v_i-v_i')^2,
\]
by the argument of
\eqref{df:ims}. When either value vanishes the extra cost is zero.
At an adjacency pair the common denominator cancels and the
proof of \eqref{df:ims} applies directly. An important feature of
\eqref{br:ims} is that its error only charges changes of direction
of the vector, even if its length has large energy.

\section{Tree coercivity and local limits of insertion fields}\label{app:transfer}

\subsection{Concentrated and spread coordinates}
Write $H_{\le k}$ for the terms of $H$ with $i,j$ at distance at most
$k$, and $K_{\le k}=K-H+H_{\le k}$. We include $k=\infty$.
Recall the norm $R$, direction $v$ and $I(\omega )$ from \eqref{br:angular}.

From now on take the activity on the host to be homogeneous.
Use the events $\mathcal G_n$ constructed in Appendix~\ref{sec:bridge}.
They impose the local sparsity conditions \eqref{df:graph}, a
vanishing fraction of nontree balls at each fixed radius, the adjacency
bound and the empirical estimates, independently of the activity.
The default interval is
$[1/(2\Delta),\exp(b_\star-\Delta^{-0.24})]$.
We allow any sequence on these events with activities converging
in that interval.

For the restricted interval $[1/(2\Delta),1]$ the graph event
of Theorem~\ref{th:refine} can be omitted throughout this appendix
and Appendix~\ref{m:entropy}. Indeed, on $[1/L,4/L]$ we have
$g(x,0)=2\ell+O(1)$ and $|g_b|=O(L)$ for $0\le b\le b_\star$,
so $b_\star>\Delta^{-c}$ eventually for every fixed $c>0$.
Theorem~\ref{th:critical-rigidity} therefore supplies the required
homogeneity on this shorter interval. All other graph conditions
are retained.

\begin{prop}[Compactness of insertion fields]\label{br:compact}
Suppose $k_n\to\infty$ (infinity is allowed) and $E(\omega )=1$.
With the notation of \eqref{br:angular}, suppose
$D(R)=o(n)$ and $I(\omega )=O(1)$, where
$D(R)=\E_\mu\sum_{j\in V_X}\lambda(R(X+j)-R(X))^2$.
Then $\liminf_n K_{\le k_n}(\omega )>0$.
The same conclusion holds for any convergent sequence in
$[1/(2\Delta),\Lambda]$ if the empirical spin law under $R^2\mu$ converges
in probability to the homogeneous Markov law at the limiting
activity, in place of the assumption of empirical rigidity.
\end{prop}

Here is why there are two hypotheses on a field. The condition on
$R$ gives the Gibbs property under $R^2\mu$ by Appendix~\ref{m:rig}.
Theorem~\ref{th:refine} then forces the homogeneous limit in the
default interval. In the second assertion of the proposition the
limit is supplied directly. The condition on $I(\omega )$ instead pays
for dividing the field into two parts.

Specifically, rotate each coordinate into two copies by an angle
depending on $\log(\sqrt n\,|v_i|)$, varying from $0$ to $\pi/2$
over a long interval of length $W$. Start the rotation at
$\log B$ for $B$ large. The second field is supported on at most
$n/B^2$ coordinates in each configuration. For the first field $h$,
$\lambda h_i^2\le B^2 e^{2W}R^2/n$. The sum of the two energies is
one and the increase of $K_{\le k}$ is at most
$C_\Delta W^{-2}(I(\omega )+1)$ by \eqref{br:ims}.

On the sparse part Theorem~\ref{df:main} and its truncated version
apply. The support may change when a spin is toggled, so a partition
of one fixed vertex set would not suffice. The proof freezes the
choice of the local blocks during the conditional comparison.
On the spread part one takes a local limit of the bounded marks
$\sqrt n\,h_i/R$ under $R^2\mu$. Each mark has to record its values
after finite lists of toggles. With only its current value, even the
cost of a second difference could be lost in the limit. The tree
estimate of Theorem~\ref{thm:ef-coercive} gives \eqref{br:diff}.
Choosing $B$ and then $W$ gives the proposition. We prove the tree comparison and the transfer below.

\subsection{A sharp empty-layer estimate and a tree coercivity theorem}
\label{sec:ef-main}
For $\Delta\ge3$ let $\kappa=\Delta-1$ denote the branching number.
Take $0<\lambda\le\Lambda$, allowing it to depend on $\Delta$.
We use the homogeneous tree-indexed hard-core Markov law on the
$\Delta$-regular tree. The occupancy of a child conditional on the parent
vacant has probability $q$ solving
$q/(1-q)=\lambda(1-q)^\kappa$. The root occupancy is $p=q/(1+q)$.
Testing $(1\pm\epsilon)L/\Delta$ in the monotone equation gives
$\kappa q\sim L$ uniformly for $\lambda\ge L^{-2}$.
Indeed the logarithm of the activity is then $O(\log L)$.
For smaller activities we use just $\Delta q=O(L)$ by monotonicity
of the defining equation in $\lambda$. An infinite branch with parent fixed vacant is denoted
by $\mathcal T$ and its law by $\pi$. Its root has occupation
probability $q$. Dirichlet forms $\mathcal D$ throughout this
section use rate $\lambda$ for legal births and rate one for deaths,
so
\[
 \mathcal D(f)=\sum_x \E\,\lambda\mathbf1_{\{x\in V_X\}}
              (f(X+x)-f(X))^2.
\]
Here $V_X$ is the set of sites whose closed neighborhood is vacant.
All inequalities apply on the full finite-energy domain, without a
cylinder-function restriction.

\subsubsection{The same induction on infinite trees}
On the branch and the full homogeneous Markov tree we have
\begin{equation}\label{eq:ef-gap}
 \mathcal D(f)\ge c\Var f+\alpha\Var(\E[f\mid X_o]),
 \qquad c=0.001,\quad\alpha=0.1 .
\end{equation}
For $\lambda\ge L^{-2}$ and sufficiently large degree we may also take
$c=L^{-1/4}$ and $\alpha=1-2L^{-1/4}$. Indeed on cylinder functions
the proof of Lemma~\ref{lem:finite-forest-gap} applies verbatim by
induction on the greatest depth of any spin used, starting with
constants. A vacant root leaves independent branches, while an
occupied root leaves independent branches two levels down.
For the second choice the variable $Y$ there is binomial with
$\kappa$ or $\Delta$ trials and success probability $q$ in the
branch notation here. Its mean is asymptotic to $L$, so
$M=O(1/L)$ by the lower tail below half the mean. This implies
$(c+\alpha)(1+\lambda M/\alpha)\le1$, as required in the induction.

We justify extension to the full domain. The norm squared
$\|f\|_2^2+\mathcal D(f)$ is complete: each individual energy is
a bounded quadratic form by detailed balance, and a Cauchy sequence
converges in this norm by taking its $L^2$ limit in finite partial
sums first. Suppose $u$ is orthogonal to cylinders for this norm.
For a cylinder $f$, set $A f=(1+\lambda)\sum_i(I-P_i)f$ with $P_i$
the one-site conditional expectation. Only sites on which $f$
depends contribute. Polarization gives $\langle u,(I+A)f\rangle_2=0$.
The operator $A$ preserves the cylinder space and is nonnegative there.
For a cylinder on $m$ sites,
\[
 \|A^j f\|_2\le (1+\lambda)^j\|f\|_2
                   \prod_{r=0}^{j-1}(m+r\Delta).
\]
Indeed in each word of the expansion each new factor, of norm at
most one after removing $1+\lambda$, adds at most $\Delta$ neighbors
to its support. Thus
$T_t f=\sum_{j\ge0}(-t)^j A^j f/j!$ and its derivative converge
in $L^2$ for $0<t<1/((1+\lambda)\Delta)$, independently of $m$.
The derivative of $\|T_t f\|_2^2$ is nonpositive, since it equals
$\lim_k -2\langle S_k,A S_k\rangle_2$ with $S_k$ the partial sums.
Hence $\|T_t f\|_2\le\|f\|_2$. But iteration of orthogonality gives
$\langle u,T_t f\rangle_2=e^t\langle u,f\rangle_2$.
Taking the supremum over cylinder functions of unit $L^2$ norm,
dense in the unit sphere, gives $u=0$. This proves density in the
energy norm and extends \eqref{eq:ef-gap}. Every exterior tail event
has zero energy by one-site conditioning, hence probability zero
or one on both trees.

\subsubsection{A product calculation}
Take $\kappa$ independent copies of $\mathcal T$, with product law
$\Pi=\pi^{\otimes \kappa}$, and let $A$ be the event of vacancy of all
$\kappa$ roots. Denote the sum of branch birth energies by
$\mathcal D_\Pi$.
\begin{lem}\label{lem:ef-trace}
For every mean-zero $h$,
\[
  \E_\Pi[\mathbf1_A h^2]\le
       \frac{1+o_\Delta(1)}{L}\,\mathcal D_\Pi(h).
\]
This display holds uniformly for $\lambda\ge L^{-2}$.
For $\lambda<L^{-2}$ use the constant $1/c$ in place of
$(1+o_\Delta(1))/L$, immediately by \eqref{eq:ef-gap} and tensorization.
\end{lem}
\begin{proof}
Assume $\lambda\ge L^{-2}$ for the sharp estimate.
Put $a=(1-q)^\kappa$. On one branch split $L^2(\pi)$ into constants, the span of the
standardized root bit $e=(X_o-q)/\sqrt{q(1-q)}$, and the orthogonal
complement $Q$ of all functions of the root bit. Use $P_e,P_Q$
for the projections. Suppose the single-branch form dominates
$\alpha P_e+\gamma P_Q$ in quadratic form. Then the product form
dominates the sum of these operators over the coordinates, by
applying the bound separately in each variable. Multiplication by
the indicator of root vacancy preserves $Q$ and is an orthogonal
projection there. In the basis $1,e$ it is rank one with unit
vector $(\sqrt{1-q},-\sqrt q)$. Decompose the product orthogonally
according to the subset of coordinates in $Q$. Each subspace is
preserved by $\mathbf1_A$. On a subspace with $k$ such coordinates
the squared norm of multiplication by $\mathbf1_A$ relative to
the form on mean-zero vectors is bounded by
\begin{equation}\label{eq:ef-product}
 \E\left[\frac{\mathbf1_{\{k+Y>0\}}}{k\gamma+\alpha Y}\right],
 \qquad Y\sim{\rm Bin}(\kappa-k,q),
\end{equation}
with $0/0=0$. Indeed expand the other coordinates in $1,e$.
For a subset of $j$ factors $e$ the diagonal cost is
$k\gamma+\alpha j$, while the squared coefficient of the product
vacancy vector is $q^j(1-q)^{\kappa-k-j}$. Use weighted Cauchy--Schwarz
for this sum of vectors in the $Q$ coordinates and use contraction
on those coordinates. For $k=0$ omit the all-constant coefficient,
as the mean is zero.

Use the second choice in \eqref{eq:ef-gap}. Since
$\Var(\E[f\mid X_o])=\|P_e f\|^2$, we can take
$\alpha=1-2L^{-1/4}$ and $\gamma=L^{-1/4}$ in \eqref{eq:ef-product}.
In \eqref{eq:ef-product} the case $k\ge L^2$ is now $o(1/L)$.
Otherwise the mean of $Y$ is $(1+o_\Delta(1))L$ uniformly. Below
$1-L^{-1/4}$ times this mean the probability is at most
$\exp(-\Omega(\sqrt L))$, and the positive reciprocal is at most
$O(L^{1/4})$. On the complement the reciprocal is at most
$(1+o_\Delta(1))/L$. This proves the lemma.
\end{proof}
For $\lambda\ge L^{-2}$ the coefficient is sharp to first order. For $h=\mathbf1_A-a$,
the left side is $a(1-a)^2$ and
$\mathcal D_\Pi(h)=\kappa q(1-q)^{\kappa-1}$ by detailed balance, giving
ratio asymptotic to $1/L$.

\subsubsection{Equivariant fields with an independent environment}
Let $\pi_{\mathbb T}$ denote the homogeneous Markov law of the spins
$X$ on the full tree. Work on a probability space with a
measure-preserving action of tree automorphisms under which $X$
transforms by relabelling. Let $\mathcal Z$ be a complete sigma field
independent of $\sigma(X)$ and preserved by this action as a sigma
field. Its events need not be fixed individually. We require
\begin{equation}\label{eq:ef-friedman}
 \mathbb E\sum_{j\sim o} m_o m_j
        \ge-3\sqrt \Delta\,\mathbb E m_o^2
\end{equation}
for every equivariant real vertex field $m$ with entries in
$L^2(\mathcal Z)$. Equivariance means that relabelling the sample
relabels the field, with equality in $L^2$ for each automorphism.
For trivial $\mathcal Z$ the inequality is automatic.

Let $\pi_i$ be the spin law given $i\in V_X$, and $\mathbb E_i$
expectation on the entire space given this event. Consider an
equivariant real field $\omega _i$ on these legal slices, square integrable
and measurable there with respect to $\sigma(X)\vee\mathcal Z$.
The spin differences below leave the environment fixed. More precisely,
on the slice at $i$ the map $u\otimes v\mapsto u(X)v$, with
$u\in L^2(\pi_i)$ and $v\in L^2(\mathcal Z)$, extends to an isometry
from the Hilbert tensor product onto the indicated $L^2$ space.
Independence gives the inner products, and products of indicators
span a dense subspace by the monotone class theorem. Thus one can
integrate any collection of independent branches while keeping
$\mathcal Z$ and the other branches fixed.

Write $\overline{\mathcal D}_i$ for the sum of the single-site birth
energies outside $N[i]$ under $\mathbb E_i$, with the difference
operator acting on the spin factor alone. Each such weighted difference
is bounded on $L^2$ by detailed balance. Hence the definition extends
from finite sums of products one site at a time. Equivalently, expand
$\omega _i$ in an orthonormal basis of the environment factor. The energy
is the sum of $\mathcal D_{\pi_i}$ over its spin coefficients by
Parseval and nonnegativity. This also extends the branch inequality
of Lemma~\ref{lem:ef-trace} with all other factors held fixed, even
for fields of infinite expansion. Define
\[
 E=p\,\mathbb E_o \omega _o^2,\qquad
 H=p\,\overline{\mathcal D}_o(\omega _o),\qquad
 K=(1+\lambda)E+H+
 p\lambda\,\mathbb E_o\sum_{j\sim o}
        \mathbf1_{\{j\in V_X\}}\omega _o \omega _j .
\]
These are the birth energy, second energy and one-form quadratic
form per vertex, since $\lambda\pi_{\mathbb T}(o\in V_X)=p$.
\begin{thm}\label{thm:ef-coercive}
For all sufficiently large fixed $\Delta$, let $\mathcal Z$ be any
complete, automorphism-stable sigma field independent of the spins
and satisfying \eqref{eq:ef-friedman}. Every equivariant field
measurable in $\sigma(X)\vee\mathcal Z$ on its legal slices and of
finite energy satisfies
\[
 K\ge(1+\lambda-o_\Delta(1))E+(1-o_\Delta(1))H
     -(2\sqrt\lambda+o_\Delta(1))\sqrt{EH}
 \ge\tfrac14(E+H).
\]
No closedness, gradient or zero-mean assumption is required.
\end{thm}
\begin{proof}
First take $\lambda\ge L^{-2}$ and let $a=(1-q)^\kappa$.
Under $\pi_i$, the $\Delta$ branches $Z_{ij}$ beyond the neighbors $j$
of $i$ are independent, each with law $\Pi$ of the product
calculation. Let $A_{ij}$ be vacancy of all the $\kappa$ roots in
$Z_{ij}$. This is exactly $j\in V_X$ on the slice $i\in V_X$,
with probability $a$. Write
\[
 B_{ij}=\mathbb E_{Z_{ij}}\omega _i,\qquad
 R_{ij}=\omega _i-B_{ij},\qquad
m_i=\mathbb E_i[\omega _i\mid\mathcal Z].
\]
The first expectation integrates only the branch $Z_{ij}$, conditioning
on $\mathcal Z$ and all other branches. Lemma~\ref{lem:ef-trace} applied
conditionally yields
\[
 \mathbb E_o\sum_{j\sim o}\mathbf1_{A_{oj}} R_{oj}^2
 \le \frac{1+o_\Delta(1)}{L}\frac Hp,\qquad
 \mathbb E_o\sum_{j\sim o}\mathbf1_{A_{oj}} B_{oj}^2
 \le \Delta a\, E/p .
\]
The first inequality uses that the sum over the branches counts
each single-site energy exactly once. The second uses independence
of $A_{oj}$ and $B_{oj}$ given the other variables, then Jensen.

On the double-vacancy slice $o,j\in V_X$ the law can be obtained
by conditioning either $\pi_o$ on $A_{oj}$ or $\pi_j$ on $A_{jo}$.
Exchanging the endpoints preserves the joint law.
Thus both displayed bounds also apply to the reversed indices
in the same oriented-edge sums. Moreover $B_{oj}$ and $B_{jo}$
depend on disjoint independent collections of subtrees there,
conditional on $\mathcal Z$, with means $m_o,m_j$. Their contribution
to the last term of $K$ is therefore
\[
 p\lambda a\,\mathbb E\sum_{j\sim o}m_o m_j
       \ge -3\sqrt \Delta\,\lambda a E=-o_\Delta(1)E
\]
by \eqref{eq:ef-friedman}. Cauchy--Schwarz bounds the two mixed
terms together by
$2\lambda\sqrt{(1+o_\Delta(1))\Delta a/L}\sqrt{EH}$,
and the product of remainders by $(1+o_\Delta(1))\lambda H/L$.
Since $\lambda \Delta a=\Delta q/(1-q)\sim L$, this proves the first inequality.
When $\lambda<L^{-2}$, use the coarse trace $1/c$.
The mean cost is still at most $3\sqrt \Delta\,\lambda aE=O(L/\sqrt \Delta)E$,
the mixed coefficient is at most $2\lambda\sqrt{\Delta a/c}
=O(\sqrt{\lambda L})=o_\Delta(1)$ and the remainder coefficient
is at most $\lambda/c=o_\Delta(1)$. This implies the same lower bound.
The leading two by two form has determinant one and trace
$2+\lambda\le3.05$, so its least eigenvalue is at least $1/3.05$,
proving the second inequality for all sufficiently large $\Delta$.
\end{proof}

\subsection{Taking local limits of spread one-forms}\label{sec:bridge}
We now prove the Poincar\'e bound on the homogeneous host. We give the
transfer rather carefully because a spin-dependent mark need not remain
fixed when taking a difference. 
For this and the following sections on the fast bound take the activities on the host
to be homogeneous. We work on graph sequences satisfying
\eqref{df:graph} for every fixed integer radius and every positive
rational $\eta$, with the corresponding fixed $\rho(\Delta,\eta)>0$,
a vanishing fraction of nontree balls at every fixed radius,
$\lambda_{\min}(A_G)\ge-3\sqrt \Delta$, and the graph events of
Theorems~\ref{th:critical-rigidity} and \ref{th:refine}. By default we restrict to the
closed fast interval $[1/(2\Delta),\exp(b_\star-\Delta^{-0.24})]$. In all arguments by
contradiction one may pass to a subsequence of activities converging
to $\lambda$ in this interval. In finite identities $\lambda$ then
denotes the current activity. In limiting identities it denotes its
limit. All bounded cylinder resampling coefficients are continuous
in this parameter, and bounds on ratios use the positive lower
endpoint $a=1/(2\Delta)$. For each positive integer $k$ intersect the first $k$
graph requirements and require the nontree fractions for the first
$k$ radii to be at most $1/k$. Call this event $\mathcal G_{n,k}$,
taking nested intersections in $k$. Choose strictly increasing $n_k$
so that $\Pr(\mathcal G_{n,k})\ge1-2^{-k}$ for all admissible
$n\ge n_k$. On $\mathcal G_n=\mathcal G_{n,k(n)}$ with
$k(n)=\max\{k:n_k\le n\}$, every deterministic sequence of graphs,
even along a subsequence of sizes, satisfies all limiting requirements.
The choice of $\mathcal G_n$ is independent of the activity and of
the test field.

\begin{proof}[Proof of Proposition~\ref{br:compact}]
First consider any fields $h$ with $E(h)\le1$ and
$\lambda h_i^2\le M R^2/n$ for a fixed finite $M$, with the same
external envelope $R$ as in the proposition. We claim
\begin{equation}\label{br:diff}
 \liminf_n\big(K_{\le k_n}(h)-E(h)/4\big)\ge0.
\end{equation}
For this claim pass to a subsequence on which $E(h)\to e$ and
the difference approaches its liminf. We may suppose
$H_{\le k_n}(h)$ bounded by passing to a further subsequence or
the result follows from the trivial adjacency bound $\Delta\Lambda E(h)$.
In the next paragraphs only, denote this field $h$ by $\omega $,
keeping $R$ as the external envelope with $\mu R^2=1$.

\paragraph{Sampling the rooted tables.}
Extend $\omega _i$ by zero when $i$ is not legal.
Put $z_i(X)=\sqrt n\,\omega _i(X)/R(X)$, zero if $R=0$.
These marks are bounded by $\sqrt{M/\lambda}$.

Sample $X$ with law $R^2\mu$ and root the graph at a uniform vertex,
using the random covering by the regular tree (uniform neighbor
bijections at the root and independent uniform continuations).
Record the spins and, at each site, the value of its mark after
\emph{each finite list of specified site toggles} on the tree,
projected onto the graph. A toggle exchanges zero and one if
allowed and otherwise leaves the configuration alone. The empty
list is included. The state space is a countable product of compact
spaces. On nontree neighborhoods the projected list is still a
well-defined list of operations. Any fixed finite computation sees
an injectively lifted ball with probability tending to one. The
rooted laws are invariant under tree automorphisms by uniformity of
a directed edge and its outward continuations. Pass to a weak limit
$\mathbb P$. A toggle at $x$ updates the spins and acts on all
tables by prepending $x$ to the queried lists, defining a map $T_x$ continuous in the product topology since each output coordinate uses only finitely many inputs. Identities between lists that give the same final spins
hold almost surely: each finite list affects only its indicated
sites, so equality of final spins is a cylinder test and implies
equality of the resulting tables on injective lifts. Thus $T_x$ is
an involution and leaves the tables unchanged when the move is blocked.

For every fixed site $x$ on the cover its image is uniform on the
finite graph. The total variation error in the local detailed balance
identity after multiplying the finite law by $R^2$ is $o(1)$,
uniformly against bounded tests of norm at most one. Indeed the error
is bounded up to a fixed factor by
\[
 \frac1n \E_\mu \sum_{j\in V_X}
       \lambda|R(X+j)^2-R(X)^2|
 \le \frac{\sqrt{D(R)}}n
       \left(\E_\mu\sum_{j\in V_X}\lambda(R(X+j)+R(X))^2\right)^{1/2},
\]
where the expectation under the square root is $O(n)$ by detailed
balance. The bound applies on the finite graph before lifting.
For each fixed cylinder test a noninjective lift can contribute
an additional $o(1)$. Consequently on the limiting space
\begin{equation}\label{br:db}
 \mathbb E[\one_{\{x\in X\}} F]
   =\lambda\mathbb E[\one_{\{x\in V_X\}} F\circ T_x]
\end{equation}
for all bounded measurable $F$ by cylinder approximation.
In particular finite toggles preserve null sets.

\paragraph{The spin marginal and invariant information.}
The spin marginal of $\mathbb P$ is $\pi_{\mathbb T}$. To use empirical rigidity
for a mixture we verify concentration of the resampling identities.
For a bounded rooted spin cylinder $\chi$, average over rooted
symmetries, write $\chi_i$ for its covering average and $b_i=\chi_i-P_i\chi_i$
where $P_i$ resamples at $i$. Put $B=n^{-1}\sum_i b_i$.
One resampling changes $B$ by at most $C_{\chi,\Delta}/n$.
With $X^{[i]}$ the resampled state,
$\E_\mu b_i R(X^{[i]})^2 B(X^{[i]})=0$ by conditioning off $i$.
Subtracting this term, summing and applying Cauchy--Schwarz as
above gives
$\E_\mu R^2 B^2=o(1)$.
Indeed $\sum_i\E_\mu(R(X^{[i]})-R(X))^2\le 2D(R)$.
For countably many cylinders the random empirical spin law therefore
has subsequential distributional limits supported on laws satisfying
all the single-site identities. Transfer to the tree uses the
vanishing fraction of nontree balls. Invariance transfers each
identity to every site. The conditional law on each finite set is then
Gibbs by irreducibility of the finite heat bath. In the second version of the proposition
the identification of the marginal already follows from the
hypothesis. In the first version rigidity applies
to each limit point in the support, since it is approximated by
deterministic configurations along a subsequence. This proves the
assertion.

Let $\mathcal Z$ be the completed sigma field of events invariant
under all finite toggles, modulo null sets. Tree automorphisms
conjugate a toggle to the toggle at the image vertex. Thus they
preserve $\mathcal Z$ as a sigma field. Conditional on any event of positive
probability in $\mathcal Z$, \eqref{br:db} shows the spin law is
Gibbs. It equals $\pi_{\mathbb T}$ since $\pi_{\mathbb T}$ has trivial tail by \eqref{eq:ef-gap} on the full tree in Appendix~\ref{sec:ef-main}. Explicitly, for a spin cylinder
average its conditional Gibbs expectation in larger and larger balls.
The resulting functions converge in $L^1(\pi_{\mathbb T})$ to the constant mean,
and hence also under this conditional law whose density relative to
$\pi_{\mathbb T}$ is bounded. Thus the entire spin process is independent of
$\mathcal Z$.

\paragraph{Transfer of energy.}
Write $z_i$ for the limiting empty-list marks. Normalization and
the bound on marks give
\[
 \mathbb E[\lambda\one_{\{o\in V_X\}}z_o^2]=e,\quad
 \lim_n \E_\mu\sum_{i\sim j}\lambda^2 \omega _i \omega _j
   =\mathbb E\lambda^2\sum_{j\sim o} z_o z_j .
\]
For the second energy take only insertion sites at distance at most
a fixed $k$ from the coordinate in question, excluding its closed
neighborhood. In the finite difference replace
$\sqrt n\,\omega _i(X+j)=R(X+j)z_i(X+j)$ by $R(X)z_i(X+j)$.
In the squared norm with measure $\mu(X)/n$ and weights
$\lambda^2$, the squared error summed over all such $i,j$ is
at most $C_{k,\Delta}M D(R)/n$. This follows by counting possible $i$
for each $j$. The triangle inequality in that norm, followed by
local convergence (eventually $k_n\ge k$) and monotone
convergence as $k\to\infty$, gives
\begin{equation}\label{br:H}
 \mathbb E\lambda^2\one_{\{o\in V_X\}}
   \sum_{j\in V_X\setminus N[o]}(z_o\circ T_j-z_o)^2
       \le\liminf_n H_{\le k_n}(\omega ).
\end{equation}
Finite energy here is essential even though each individual mark
is bounded.

\paragraph{Eliminating dependence on the tables.}
Work first on the slice $o\in V_X$. The field $z_o$ is measurable,
up to null sets, with respect to $\sigma(X)\vee\mathcal Z$ on this
slice. To prove this, let $B_r$ be the radius-$r$ ball about $o$,
$r\ge1$, and average $z_o$ conditionally on the information invariant
under all toggles in $B_t\setminus B_r$, $t>r$. Every orbit there
is finite and, given its exterior and tables up to these changes,
there is exactly one table state per feasible choice of inner spins.
Indeed one can clear all the spins in the annulus and then insert
a desired pattern. The list identities above ensure uniqueness.
Equation~\eqref{br:db} gives precisely the conditional hard-core
weights on this orbit (equivalently test against each invariant event).
The free graph is a forest. By Lemma~\ref{df:local} the mean square
projection error is at most a fixed $C_\Delta$ times the
insertion energy in that annulus. Let $t\to\infty$ by the reverse
martingale theorem. The limiting projection is invariant under
every finite change outside $B_r$. Any such function on the slice
is measurable in $\mathcal Z\vee\sigma(X_{B_r})$ there. Indeed for
each allowed pattern on $B_r$ first clear $B_{r+1}$ and then insert
the pattern. The vacant shell $B_{r+1}\setminus B_r$ separates the
prescribed spins from the rest of the tree. After two finite
modifications the reset exteriors differ on only finitely many sites.
Delete down to their common occupied sites, then insert the remaining
sites of the target exterior, keeping $B_r$ fixed throughout.
The table identities ensure this also connects the two reset tables.
Evaluating the invariant function after this reset therefore gives
a globally toggle-invariant variable for each prescribed pattern.
The resets preserve null sets in the sense of inverse images, being
piecewise finite sequences of toggles. Write $Y_r$ for the limiting
projection and $Y_{r,\eta}$ for its value after resetting to
pattern $\eta$. On $\{X_{B_r}=\eta\}$ the same final spins can be
obtained simply by deleting the occupied sites of
$B_{r+1}\setminus B_r$. Each deletion is legal and outside $B_r$.
The list identities give the same final table, so invariance under
these deletions gives $Y_r=Y_{r,\eta}$ on this event. Hence on
the legal slice
\[
 Y_r=\sum_{\eta}\one_{\{X_{B_r}=\eta\}}Y_{r,\eta}
 \quad\text{almost surely},
\]
where the sum is over the finitely many patterns on that slice.
Now let $r\to\infty$.

The energy outside the ball tends to zero by \eqref{br:H}, which
proves the measurability assertion.

Extend each $z_i$ by zero off the legal slice. We have just
verified the measurability required by Theorem~\ref{thm:ef-coercive}.
Since the slice is a spin event independent of $\mathcal Z$, its mean
field is $m_i=\mathbb E[z_i\mid\mathcal Z]/\pi_{\mathbb T}(i\in V_X)$.
The branch projections are conditional expectations given
$\mathcal Z$ and the remaining spins. Their equivariance in $L^2$
follows from uniqueness of conditional expectation. A version of
a $\mathcal Z$-measurable variable is fixed almost surely by each
finite toggle. Nonsingularity and countability let us use these
identities simultaneously on all finite toggle lists.
For products of a spin function and such a variable, the toggle
difference in \eqref{br:H} thus acts on the spin factor alone.
By the single-site $L^2$ bound it does so also for $z_o$.
Since $\lambda\pi_{\mathbb T}(o\in V_X)=p$, the left side of
\eqref{br:H} is precisely $p\,\overline{\mathcal D}_o(z_o)$,
the second energy in Theorem~\ref{thm:ef-coercive}.

For any square-integrable equivariant scalar field on the limiting
marked space the lower adjacency inequality in
\eqref{eq:ef-friedman} holds. Approximate its root value by bounded
continuous cylinder functions, symmetrized under the compact root
stabilizer. Such a function is a finite rooted test of spin and table
entries. On the finite graph the symmetrization averages over the
covering choices, giving a well-defined scalar at each vertex:
two covering maps with the same root image differ by a rooted tree
automorphism, with all table entries transported accordingly.
The finite adjacency inequality therefore passes to the limit.
The $L^2$ approximation is legitimate since neighbor summation has
norm at most $\Delta$. In particular the inequality holds for the
conditional mark means required in Theorem~\ref{thm:ef-coercive}.

Apply that theorem with the limiting energy $e$ and use
\eqref{br:H}. The liminf of the truncated form is at least $e/4$,
which proves \eqref{br:diff} even when $e=0$.

Return to the original field $\omega $, normalized by $E(\omega )=1$.
Apply \eqref{br:ims}. The concentrated field $l$ satisfies the
truncated sparse bound $K_{\le k_n}(l)\ge c E(l)$ eventually.
The field $h$ satisfies \eqref{br:diff} with $M=B^2 e^{2W}$.
The lower limit for the original field is therefore at least
$\min(c,1/4)-C_\Delta W^{-2}(1+\limsup I(\omega ))$.
Take $W$ sufficiently large. This proves the proposition.
\end{proof}

\subsection{The Poincar\'e inequality}

\begin{thm}[Coercivity on the finite graph]\label{thm:gapfull}
Uniformly on the stated events and in the default fast interval for all sufficiently large $n$,
$K(\omega )\ge c_\Delta E(\omega )$ for every one-form with a constant
$c_\Delta>0$. In particular the discrete heat-bath chain has
gap at least $c_\Delta/((1+\Lambda)n)$.
\end{thm}
\begin{proof}
If the assertion fails, take $E(\omega )=1$ and $K(\omega )\to0$ along a
sequence. Then $H(\omega )\le \Delta\Lambda+1$ and
\[
 D(R)+ I(\omega )=\E_\mu\sum_{j\in V_X}\lambda_j \|x'-x\|^2
       \le H(\omega )+\Lambda(\Delta+1)E(\omega ),
\]
by expanding the squared norm, and summing the losses of legality.
Proposition~\ref{br:compact} at $k_n=\infty$ is a contradiction.
For scalar functions use \eqref{df:hodge} with the gradient of a
nonconstant eigenfunction of $-\cL$. The generator equals
$n(1+\lambda)(P-I)$, giving the claimed discrete gap.
\end{proof}

\section{Entropy decay and the optimal number of updates}\label{m:entropy}
The gap alone, used with the smallest stationary probability, gives
only a quadratic bound at a fixed activity. We upgrade it to the
classical log-Sobolev inequality \eqref{ls:target} on the default
interval. The essential point is that the compactness estimate
survives truncation.

\subsection{Localizing the Euler equation}\label{sec:closing}
We work on a sequence as in Theorem~\ref{thm:gapfull}.
Let $D(h)=\langle h,-\cL h\rangle_\mu$ and $D_B(h)$ denote the
same sum of birth costs with insertion site in $B$.
For general chains, Salez and Youssef~\cite[Theorem~1]{sy}
control log-Sobolev extremizers in terms of the smallest positive
transition probability. Here that probability has order $1/n$
at fixed degree in our interval. We need ratios bounded independently
of $n$, and obtain them directly from the local Euler equation.
Our target is the inequality
\begin{equation}\label{ls:target}
                 \Ent_\mu(f^2)\le C_\Delta D(f).
\end{equation}
Suppose along a subsequence the best quotient
$\alpha=\inf D(f)/\Ent_\mu(f^2)$ tends to zero, the infimum
being over functions of positive denominator. We may normalize
$\mu f^2=1$ and take $f\ge0$ by the contraction under absolute values.
At each sufficiently large index a minimizer exists. On this finite
space, as $f$ approaches the constant one, Taylor expansion gives
$\Ent_\mu f^2=(2+o(1))\Var_\mu f$. The positive uniform scalar
gap just proved keeps the quotient away from zero in this limit.
Compactness therefore gives a nonconstant minimizer. It is an
unconstrained minimizer of $D(f)-\alpha\Ent_\mu(f^2)$ by homogeneity.
The derivative of $s^2\log s^2$ extends continuously to zero.
The Euler equation and connectedness of the state space imply
strict positivity, since at a zero all the neighboring values
would have to vanish. Put
\begin{equation}\label{ls:euler}
     t=-\cL f/f=\alpha\log f^2,\quad
     \rho=f^2\mu,\quad \omega _i(X)=f(X+i)-f(X),\quad
     r_i(X)=f(X+i)/f(X).
\end{equation}
Here $\rho$ is a finite-volume tilt, distinct from the tree law
used above. Use $\lambda_i=\lambda$ and extend by zero the fields
\[
 x_i=\sqrt{\lambda_i}\one_{\{i\in V_X\}}\omega _i,\qquad
 u_i=x_i/f,\qquad Q=\sum_i u_i^2,\qquad
 A=\rho Q=D(f)=E(\omega )>0.
\]

\begin{lem}\label{ls:regular}
Uniformly along this sequence, with constants depending only on
$\Delta$ (using $1/(2\Delta)\le\lambda\le\Lambda$), we have
\begin{align}
 c\le r_i\le C,\qquad &|t(X+i)-t(X)|\le C\alpha,\quad
                   \|t\|_\infty\le C n\alpha,\label{ls:ratio}\\
 \mathcal J(u):=\E_\mu\sum_{j\in V_X}\lambda_j f(X) f(X+j)
       \|u(X+j)-u(X)\|_2^2&\le C A,\label{ls:J}\\
 D(f\sqrt Q)=o(nA),\qquad &\rho Q^2=o(n A).\label{ls:Q2}
\end{align}
\end{lem}
Appendix~\ref{sec:euler} proves these estimates. In particular its
integration by parts gives $K(\omega )=\sum_i\mu(t x_i^2)+O(\alpha A)$
in \eqref{ls:cancel}. Our two further inputs are the smoothing
bound of Lemma~\ref{et:smoothing} and the uniform local second
moment in Lemma~\ref{dm:local}. In the former, $\partial^{R_0}B$
denotes all sites within distance $R_0$ of either endpoint of
a boundary edge of $B$.

\subsection{The entropy minimizer and its relative gradients}\label{sec:euler}
We keep the notation of \eqref{ls:euler} from Appendix~\ref{sec:closing},
including $A=D(f)$ and $Q=\sum_i u_i^2$.
\begin{proof}[Proof of Lemma~\ref{ls:regular}]
Subtract the two values of $t$ on a legal birth edge. The result is
\[
 2\alpha\log r_i=
 1-1/r_i+\lambda_i(r_i-1)
 +\sum_{j\sim i,\,j\in V_X}\lambda_j(r_j-1)
 +\sum_{Y} c(X,Y)\frac{f(Y)}{f(X)}
               \left(1-\frac{r_i(Y)}{r_i(X)}\right),
\]
where the final sum runs over moves common to both states, other
than the move at $i$, with their generator rates $c(X,Y)$.
At a maximum $M\ge1$ of the ratios this sum is nonnegative, so
$\lambda(M-1)\le2\alpha\log M+\Delta\lambda$. Eventually
$2\alpha\le\lambda/2$, giving $M\le1+2\Delta$. At a minimum $r_{\min}\le1$
the sum is nonpositive, so $1/r_{\min}\le1+2\Delta^2\lambda+2\alpha\log(1/r_{\min})$,
again a uniform bound. If the corresponding extremum is on the
other side of one, that side of the bound is automatic.
The oscillation estimate now follows from \eqref{ls:euler}, the
diameter at most $2n$ and the normalization.

We use the identity, for any scalar $v$,
\begin{equation}\label{ls:picone}
 D(fv)-\mu(t f^2v^2)
   =\E_\mu\sum_{j\in V_X}\lambda_j f(X)f(X+j)
                      (v(X+j)-v(X))^2=:\mathcal J(v).
\end{equation}
It follows by expansion, using $-\cL f=tf$ and reversibility.
In particular $D(h)\ge\mu(t h^2)$ for every $h$.
By \eqref{df:hodge} and integration by parts,
\begin{equation}\label{ls:cancel}
 K(\omega )=\langle-\cL f,tf\rangle_\mu
     =\mu(t f^2 Q)+2\alpha\E_\mu\sum_{i\in V_X}
                   \lambda_i \omega _i f(X+i)\log r_i
     =\mu(t f^2 Q)+O(\alpha A).
\end{equation}
The last step uses boundedness of $r\log r/(r-1)$ on the ratio
interval. Summing \eqref{ls:picone} with $v=u_i$, using
$\sum_i D(x_i)\le H(\omega )+\Lambda(\Delta+1)A$ from the changes of legality,
and $H(\omega )\le K(\omega )+\Delta\Lambda A$, proves \eqref{ls:J}.
Since $\mathcal J(\sqrt Q)\le\mathcal J(u)$ by the triangle
inequality, \eqref{ls:picone} gives $D(f\sqrt Q)\le(Cn\alpha+C)A$.
Finally on each legal birth edge
\[
 \sqrt{Q(X)}\,\omega _j(X)=
   (f\sqrt Q)(X+j)-(f\sqrt Q)(X)
       -f(X+j)(\sqrt{Q(X+j)}-\sqrt{Q(X)}).
\]
Squaring and summing, the left side contributes $\rho Q^2$,
and the right side costs at most $2D(f\sqrt Q)+C\mathcal J(u)$
by the ratio bound. This proves \eqref{ls:Q2}.
\end{proof}

\subsection{Smoothing on an arbitrary union of trees and unicyclic graphs}
\label{sec:et-smoothing}

Use the activity and degree bounds of Lemma~\ref{df:local}. For
$S\subseteq V$ write
\[
 D_S(h)=\sum_{i\in S}\E_\mu\lambda_i\one_{\{i\in V_X\}}
                      (h(X+i)-h(X))^2,\qquad D=D_V.
\]
Let $\partial^{R_0} B$ be the set of all vertices at distance at most
${R_0}$ from some endpoint of an edge between $B$ and $B^c$.
\begin{lem}\label{et:smoothing}
For each $\epsilon>0$ there are ${R_0},C<\infty$, depending only on
$\Delta,a,\epsilon$, with the following property. Suppose each component
of $G[B]$ has at most one cycle. For every real $h$, let
$m=\E_\mu[h^2\mid X_{B^c}]$. Then
\[
 D(\sqrt m)\le D_{B^c}(h)+\epsilon D_B(h)+C D_{\partial^{R_0} B}(h).
\]
\end{lem}
The proof uses the exact contraction of the square-root mean square
away from the cut, and a bound on the response of boundary observables
to the deep interior. We give the details for arbitrary shapes of $B$.

\subsubsection{Boundary response by finite propagation}
For any conditional free graph here, write $\pi$ for its hard-core
law and $\delta_i f$ for the supremum of the absolute change under
a feasible flip at $i$ (zero for a fixed spin). For $C_0<\infty$
and $\theta<1$ depending only on $\Delta,a$ we have
\begin{equation}\label{et:covsmall}
 |\Cov_\pi(f,g)|\le C_0\theta^k\|\delta f\|_2\|\delta g\|_2
\end{equation}
if the two oscillation vectors have supports at ambient distance
at least $k$. Indeed use the continuous heat bath $P_s$ with rate
one per site, Dirichlet form $\mathcal E$ and gap at least $\kappa>0$
by Lemma~\ref{df:local}, tensorization and rate comparison.
With $A$ the free adjacency matrix,
$\delta(P_s g)\le e^{sA}\delta g$ entrywise.
To see this, couple two copies differing initially at $i$ by common
clocks and uniforms. Their disagreement probabilities $d_j$ obey
$d'_j\le-d_j+\sum_{\ell\sim j}d_\ell$, since agreement of the
neighbors forces agreement at an update. Thus $d(s)\le e^{sA}d(0)$.
Two legal states can be joined by flipping just their discrepancies
once, deleting before inserting. This proves the oscillation bound.
Now $|\mathcal E(f,h)|\le\delta f\cdot\delta h$ by conditional variance
and Cauchy--Schwarz. For unit oscillation norms,
\[
 |\Cov_\pi(f,g)|\le\kappa^{-1}e^{-\kappa t}
       +\int_0^t |\mathcal E(f,P_s g)|\,\dd s
 \le\kappa^{-1}e^{-\kappa t}+\int_0^t e^{e\Delta s-k}\,\dd s .
\]
The first term bounds $|\Cov_\pi(f,P_t g)|$ by the gap.
Only powers of $A$ of order at least $k$ contribute, and
$\|A\|\le\Delta$. Take $t=k/(2e\Delta)$.

Fix the exterior of $B$ and now let $\pi$ be its conditional law.
For exterior sites $j$ adjacent to $B$, let $A_j$ denote vacancy
of all neighbors of $j$ in $B$, and put $F=\sum_j a_j\one_{A_j}$
with $\sum a_j^2=1$. Set $U=B\setminus\partial^{R_0}B$,
$R=B\setminus U$, and $F_U=\E_\pi[F\mid X_U]$.
We claim, for $R_0\ge4$,
\begin{equation}\label{et:subgauss}
 \log\E_\pi e^{t(F_U-\pi F)}\le C_0\theta^{2R_0}t^2,\qquad
 \log\E_\pi[e^{t(F-F_U)}\mid X_U]\le C_0t^2\quad(t\in\mathbb R).
\end{equation}
At a fixed $X_U$ let $\xi$ denote the law on the current free
sites in $R$. For each feasible flip $i\in U$ the change in $F_U$
is $\Cov_\xi(F,h_i)$ with $h_i$ a uniformly bounded function of
free sites within distance two of $i$. Indeed for a birth use the
normalized indicator of vacancy of its free neighbors, an event of
probability at least $(1+\Lambda)^{-\Delta}$. For a death, sum over
all legal subsets of newly freed sites among its neighbors. The
sum $W_i$ of weights of compatible subsets is between one and
$(1+\Lambda)^\Delta$. The density on the old free sites is $h_i=W_i/(\xi W_i)$.
It depends only on neighbors of those sites, and $F$ itself ignores
the newly freed sites. Take $h_i=0$ for infeasible flips.
For any unit vector $c$, $\|\delta(\sum_i c_i h_i)\|_2\le C_0$
by bounded ball sizes and multiplicities, and $\|\delta F\|_2\le\Delta$
by the same incidence bound. Apply \eqref{et:covsmall} on this one
free graph with $k=R_0-2$ and take the supremum over $c$.
The squared changes of $F_U$ sum to at most $C_0\theta^{2R_0}$
at every configuration. Those of $F$ sum to at most $\Delta^2$.

For the first bound we apply the local inequality on all of $B$ to
$F_U$, which is constant under changes in $R$. For the second we
condition on $X_U$ and work on $R$. In general a pointwise bound $K$ on the sum of squared feasible
single-site changes of a function $G$ gives
$\log\E e^{t(G-\E G)}\le C_0 K t^2$ under any of these laws.
Indeed Lemma~\ref{df:local}, tensorized over independent components,
applied to $e^{tG/2}$ gives
$\operatorname{Ent}(e^{tG})\le C_0 K t^2\,\E e^{tG}$ using
$(e^{u/2}-e^{v/2})^2\le (u-v)^2(e^u+e^v)$, detailed balance and
the rate bound. Integrate the resulting bound on the derivative of
$t^{-1}\log\E e^{t(G-\E G)}$ from zero for $t>0$, and use $-G$
for $t<0$. This proves \eqref{et:subgauss}.

\begin{boundaryclaim}
With $\pi,U,R,A_j$ as above, write $m=\pi h^2$ and
$\xi=h^2\pi/m$ for $m>0$. Then
\begin{equation}\label{et:boundary}
 m\sum_j(\xi A_j-\pi A_j)^2
 \le C_0\big(\theta^{2{R_0}} D^\pi_B(h)+D^\pi_R(h)\big).
\end{equation}
Here the superscript denotes the conditional Dirichlet form and
$\xi A_j,\pi A_j$ denote probabilities. The left side is set to
zero if $m=0$.
\end{boundaryclaim}
\begin{proof}
For $m>0$ apply the entropy variational inequality to
\eqref{et:subgauss}, first to the marginal on $U$,
then to the conditional laws on $R$, and optimize in $t$. This
bounds $|\xi F_U-\pi F|$ by
$C_0\theta^{R_0}\sqrt{D_{\rm KL}(\xi\Vert\pi)}$ and
$|\xi(F-F_U)|$ by
$C_0\sqrt{\E_{\xi_U}D_{\rm KL}(\xi_{R\mid U}\Vert\pi_{R\mid U})}$,
using Jensen's inequality for the latter. Multiplying the squares
by $m$, applying Lemma~\ref{df:local} on $B$ and conditionally on
$R$, and taking the supremum over $a$ gives
$m\|\big(\xi A_j-\pi A_j\big)_j\|_2^2$ on the left by Euclidean
duality. This proves \eqref{et:boundary}, with the two squared
bounds absorbed into $C_0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{et:smoothing}]
There are no internal differences of $\sqrt m$. Exterior additions
not adjacent to $B$ leave the conditional law unchanged, so their
energy contracts by the reverse triangle inequality in conditional
$L^2$. For a boundary addition at $j$, consider an exterior $Y$ with
$j$ and all its exterior neighbors vacant. Given $Y$, let
$q=\pi A_j\ge(1+\Lambda)^{-\Delta}$. The new conditional law is $\pi(\cdot\mid A_j)$.
With $h'$ the slice at $Y+j$, one has
\[
 \sqrt q\,|\sqrt{m(Y+j)}-\sqrt{m(Y)}|
 \le \big(\pi[\one_{A_j}(h'-h)^2]\big)^{1/2}
       +\sqrt m\,|\sqrt{\xi A_j}-\sqrt q|.
\]
The second term is zero for $m=0$. Its square is at most
$(1+\Lambda)^\Delta m(\xi A_j-q)^2$. The left-hand square times the exterior mass
and $\lambda_j$ is exactly the contribution to $D(\sqrt m)$.
Let $J$ consist of the vertices outside $B$ adjacent to $B$.
Squaring with $(a+b)^2\le2a^2+2b^2$ charges the first term twice
only for $j\in J$. One copy joins the nonadjacent contributions
in $D_{B^c}(h)$. The extra copy costs $D_J(h)$, and
$J\subseteq\partial^{R_0}B$. For the second term, sum over $j$
at fixed exterior, dropping the exterior availability indicators
in this nonnegative bound. Apply \eqref{et:boundary} and average
over the exterior. Since $R\subseteq\partial^{R_0}B$, this gives
\[
 D(\sqrt m)\le D_{B^c}(h)+D_J(h)
    +C_1\theta^{2R_0}D_B(h)+C_1D_{\partial^{R_0}B}(h).
\]
Here $C_1$ is independent of $R_0$. Choose $R_0$ with
$C_1\theta^{2R_0}\le\epsilon$ and take $C=1+C_1$. The coefficient
of the exterior energy remains exactly one, as needed in
Appendix~\ref{sec:cancel}.

\end{proof}

\subsection{Random marks and bounded local second moments}\label{dm:sec}
We mark sites with probabilities proportional to $u_i^2$.
Once the marks are fixed, the smoothing blocks can be chosen from
the marked set alone. Summing over the marks then recovers the
configuration-dependent weights.
We use the notation of Appendix~\ref{sec:euler} along the putative
sequence with $\alpha\to0$. The object here is to control the part
of the second energy at bounded graph distance, with constants
independent of this distance. We use \eqref{df:graph},
Lemma~\ref{ls:regular} and the smoothing estimate
of Lemma~\ref{et:smoothing}.
\begin{lem}\label{dm:local}
There is a constant $C_*$ independent of the radius such that
for every fixed ${r_{\rm loc}}\ge 1$,
\begin{equation}\label{dm:goal}
 \limsup_{n\to\infty}\frac1A
 \E_\rho\sum_i u_i^2\sum_{j\in B_{r_{\rm loc}}(i)}u_j^2\le C_*.
\end{equation}
Consequently for $\omega =\nabla f$ the restriction $H_{\le {r_{\rm loc}}}(\omega )$
of $H(\omega )$ to ordered pairs at distance at most ${r_{\rm loc}}$ satisfies
$\limsup_{n\to\infty} H_{\le {r_{\rm loc}}}(\omega )/A\le C'_*$
with $C'_*$ independent of ${r_{\rm loc}}$.
\end{lem}

\begin{proof}
Use primes to denote values after a legal addition at $j$.
Choose $0<\theta\le\theta_0$ so small that $\theta u_i^2\le1/2$
everywhere. Given $X$, mark each site $i$ independently with
probability $\theta u_i(X)^2$. Denote the random set of marks by
$M$, the square root of its probability mass at $M$ by $p_M(X)$,
and $f_M=fp_M$. The vector $p=(p_M)_M$ has norm one and
\begin{equation}\label{dm:cost}
 \sum_M\mathcal J(p_M)\le C\theta\mathcal J(u)\le C\theta A .
\end{equation}
To verify this, $p$ is the tensor product of the unit vectors
$(\sqrt{1-\theta u_i^2},\sqrt\theta\,|u_i|)$.
Each factor is $C\sqrt\theta$-Lipschitz in $u_i$.
The squared distance between the two product vectors is at most
the sum of the squared factor distances, by
$1-\prod_i z_i\le\sum_i(1-z_i)$ on $[0,1]$ applied to their
factor inner products.

For vertex sets $S_M$ chosen using only $M$, the graph and
auxiliary seeds independent of $X,M$, define
\[
 D_{\rm sum}(S)=\sum_M D_{S_M}(f_M),\qquad
 U(S)=\E_{\rho}\E_{M\mid X}\sum_{j\in S_M}u_j(X)^2 .
\]
We include averaging over seeds in both definitions whenever used.
Uniformly over all these choices,
\begin{equation}\label{dm:transfer}
 D_{\rm sum}(S)\le2U(S)+C\theta A,\qquad U(S)\le2D_{\rm sum}(S)+C\theta A.
\end{equation}
In fact $\nabla_j f_M=p_M\nabla_j f+f'\nabla_j p_M$.
The summed squared norm of the last terms with the Dirichlet
weights is at most $C\theta A$ by \eqref{dm:cost} and the ratio
bound. The squared triangle estimates give both assertions.

\begin{markclaim}
Let $B_M$ depend only on the marks and the independent seeds, with
at most one cycle per induced component and $|B_M|\le {B_*}|M|$ for
a fixed ${B_*}$. Put $T_M=\partial^{R_0} B_M$ with ${R_0}$ chosen in
Lemma~\ref{et:smoothing} at error $1/2$. Then
\begin{equation}\label{dm:bound}
 U(B)\le C U(T)+C(1+{B_*}\alpha)\theta A ,
\end{equation}
where $C$ is independent of ${B_*}$ and of the diameters of the
components.
\end{markclaim}
\begin{proof}[Proof of the claim]
For fixed $M$ and seeds put
$\overline F_M=\E_\mu[f_M^2\mid X\text{ off }B_M]$.
The oscillation of $t$ in each such fiber is at most
$C\alpha |B_M|$, since deletion followed by insertion connects
any two states in the fiber. By \eqref{ls:picone} with
$p=\sqrt{\overline F_M}/f$ and then smoothing,
\begin{align*}
 \mu[t f_M^2]
 &\le D(\sqrt{\overline F_M})+C\alpha |B_M|\mu f_M^2\\
 &\le D(f_M)-\tfrac12D_{B_M}(f_M)
      +CD_{T_M}(f_M)+C\alpha |B_M|\mu f_M^2 .
\end{align*}
Subtracting and summing, \eqref{ls:picone} and \eqref{dm:cost}
control the total deficit
$\sum_M(D(f_M)-\mu[t f_M^2])$ by $C\theta A$.
Also $\sum_M|B_M|\mu f_M^2\le {B_*}\theta A$.
Rearranging gives
$D_{\rm sum}(B)\le C D_{\rm sum}(T)+C(1+{B_*}\alpha)\theta A$.
Apply \eqref{dm:transfer} first to $B$ and then to $T$ to obtain
\eqref{dm:bound}. In particular the ${B_*}\alpha$ term vanishes after
division by $A$ and passage to the limit at fixed ${B_*},\theta$.
\end{proof}

\noindent\emph{Continuation of the proof of Lemma~\ref{dm:local}.} Put $W_r(M)=\{i:\operatorname{dist}(i,M)\le r\}$, with
$W_r(\varnothing)=\varnothing$. Define
\[
 a_r=\frac{U(W_r)}{A}
 =\frac1A\E_\rho\sum_i u_i^2
       \left(1-\prod_{j\in B_r(i)}(1-\theta u_j^2)\right).
\]
These numbers are increasing in $r$ and lie in $[0,1]$.
Fix ${r_{\rm loc}},\theta$, and an integer $J\ge1$. Put $k={R_0}+2$ and
consider $J$ radii $r_\ell={r_{\rm loc}}+(2\ell-1)k$, $1\le\ell\le J$.
For each $n$ at least one of these radii $r$ satisfies
$a_{r+k}-a_{r-k}\le1/J$ by telescoping. This choice is
deterministic given the graph and the function.
Let ${B_*}$ bound the size of any ball of radius ${r_{\rm loc}}+2Jk$, so
$|W_r|\le {B_*}|M|$.

Apply Lemma~\ref{df:part} to $W_r$ with error $\zeta>0$.
Take the graph parameters for this choice, including its size
cutoff $\delta_0 n$ and the required fixed local radius. When
$|W_r|>\delta_0 n$ set $B_M=\varnothing$. Otherwise remove from
$W_r$ the endpoints of every edge joining distinct partition
blocks and call the remaining set $B_M$. Its components are
contained in single blocks and hence have at most one cycle
each. The cost of the size exception, measured using $U$,
is negligible since
\[
 \E_\rho[Q\Pr(|W_r|>\delta_0 n\mid X)]
    \le \frac{{B_*}\theta}{\delta_0 n}\rho Q^2=o(A)
\]
by \eqref{ls:Q2}. On the other outcomes the removed endpoints
and all sites within distance ${R_0}+1$ of them have expected
number at most $C_{\Delta,{R_0}}\zeta\,\E_\rho\E_{M\mid X}|W_r|
\le C_{\Delta,{R_0}}\zeta {B_*}\theta A$, including the seed average.
Their $U$ cost is at most a constant multiple of this bound
by boundedness of $u_i$. All other sites of $T_M$ are in
$W_{r+k}\setminus W_{r-k}$. Consequently
\begin{align*}
 a_{r_{\rm loc}} A&\le U(B)+C\zeta {B_*}\theta A+o(A),\\
 U(T)&\le A/J+C\zeta {B_*}\theta A .
\end{align*}
The constants here are independent of $J,{r_{\rm loc}},\theta,\zeta$.
Combining with \eqref{dm:bound} gives
$\limsup_n a_{r_{\rm loc}}\le C(\theta+1/J+\zeta {B_*}\theta)$.
First send $\zeta$ to zero for fixed $J,{r_{\rm loc}},\theta$ and then
send $J$ to infinity. Thus
\begin{equation}\label{dm:mark}
 \limsup_n a_{r_{\rm loc}}\le C\theta
\end{equation}
uniformly in the fixed radius ${r_{\rm loc}}$.

For fixed ${r_{\rm loc}}$, the sum $z_i=\sum_{j\in B_{r_{\rm loc}}(i)}u_j^2$ has a
deterministic upper bound depending only on ${r_{\rm loc}}$ and the fixed
parameters. The expression in parentheses in $a_{r_{\rm loc}}$ is at
least $1-e^{-\theta z_i}\ge\theta z_i-\theta^2 z_i^2/2$.
Divide \eqref{dm:mark} by $\theta$ and send $\theta\downarrow0$
at fixed ${r_{\rm loc}}$ to get \eqref{dm:goal}.

Finally for compatible legal $i,j$ we have
\[
 \sqrt{\lambda_i}\nabla_j \omega _i
   =f(X+j)\nabla_j u_i+u_i(X)\nabla_j f .
\]
Squaring and summing over pairs at distance at most ${r_{\rm loc}}$ yields
$H_{\le {r_{\rm loc}}}(\omega )\le C\mathcal J(u)+2\E_\rho\sum_i u_i^2 z_i$
by the ratio bound. This proves the second conclusion.
\end{proof}

The cancellation using these estimates appears in Appendix~\ref{sec:cancel}.

\subsection{Removing the remote energy}\label{sec:cancel}
Let $H_{\le {r_{\rm loc}}}$ retain only the pairs at distance at most ${r_{\rm loc}}$ in
$H$, and put $K_{\le {r_{\rm loc}}}=K-H+H_{\le {r_{\rm loc}}}$. Local control of the
second differences is enough to contradict the Euler equation.
The full second energy divided by $A$ need not stay bounded.
We smooth on a ball so that the energy outside the ball enters with
coefficient exactly one. It can then be subtracted from the Euler
identity at finite $n$ before any limit is taken.
Indeed for every fixed integer $k\ge2$ we claim that
\begin{equation}\label{ls:truncated}
                  \limsup_n K_{\le k}(\omega )/A\le0.
\end{equation}

To see this, choose $\epsilon>0$ and take ${R_0},C$ in
Lemma~\ref{et:smoothing}. Recall $x_i=\sqrt{\lambda_i}\omega _i$
on the legal slice and zero elsewhere. At each fixed radius ${r_{\rm loc}}\ge2$,
\begin{equation}\label{ls:local}
 \sum_i D_{B_{r_{\rm loc}}(i)}(x_i)
       \le H_{\le {r_{\rm loc}}}(\omega )+\Lambda(\Delta+1)A .
\end{equation}
Indeed at any insertion of a site in $N[i]$ the only possible cost
is loss of the coordinate itself. By Lemma~\ref{dm:local} the
limsup of \eqref{ls:local} divided by $A$ is bounded by a constant
$C_1$ independent of ${r_{\rm loc}}$.

For $B=B_{r_{\rm loc}}(i)$ let $\overline F_i$ be the conditional mean of $x_i^2$ off
$B$. Within the conditional fiber, the oscillation of $t$ is at
most $C_2\alpha |B|$ by \eqref{ls:ratio}. Using \eqref{ls:picone}
and Lemma~\ref{et:smoothing} gives
\[
 \mu(t x_i^2)
 \le \mu(t\overline F_i)+C_2\alpha |B|\mu x_i^2
 \le D_{B^c}(x_i)+\epsilon D_B(x_i)+C D_{\partial^{R_0} B}(x_i)
                   +C_2\alpha |B|\mu x_i^2 .
\]
Each such ball has at most one cycle eventually. Sum in $i$,
then average over $J$ fixed radii ${r_{\rm loc}}=k+\ell(2{R_0}+4)$,
$1\le\ell\le J$. The first sum at each radius is exactly
$H(\omega )-H_{\le {r_{\rm loc}}}(\omega )$, at most $H(\omega )-H_{\le k}(\omega )$.
For a given $i$ the $J$ boundary layers are disjoint and contained
in the ball of largest radius enlarged by ${R_0}+2$. By
\eqref{ls:local} the other energy costs divided by $A$ have limsup
at most $C_1(\epsilon+C/J)$. The last term divided by $A$ tends to
zero for fixed radii. Substitute in \eqref{ls:cancel}, cancelling
the same remote energy on both sides \emph{before} taking limits.
Send $J\to\infty$, then $\epsilon\downarrow0$, proving
\eqref{ls:truncated}. In particular no uniform bound on $H(\omega )/A$
has been used.

Choose integers $k_n\to\infty$ sufficiently slowly that
$K_{\le k_n}(\omega )/A\le o(1)$ by \eqref{ls:truncated}.
For the normalized form $\omega /\sqrt A$, the root envelope
$\|x\|/\sqrt A=f\sqrt{Q/A}$ has energy $o(n)$ by \eqref{ls:Q2}.
Its angular energy in \eqref{br:angular} is bounded because
\[
 \|u\|\,\|u'\|
       \left\|\frac{u}{\|u\|}-\frac{u'}{\|u'\|}\right\|^2
     \le \|u-u'\|^2
\]
for nonzero vectors, and the left side is taken as zero otherwise.
Indeed the common factors $f,f'$ enter exactly as in
$\mathcal J(u)/A$ in \eqref{ls:J}. Proposition~\ref{br:compact}
gives a strictly positive liminf of $K_{\le k_n}(\omega )/A$.
This contradiction proves \eqref{ls:target}.
\subsection{The discrete clock}

\begin{proof}[Proof of Theorem~\ref{main:lsi}]
Let $C(G,\lambda)$ be the best constant in \eqref{ls:target}.
If no eventual uniform bound existed on $\mathcal G_n$ in the
closed fast interval of Appendix~\ref{app:transfer}, we could choose
increasing admissible sizes $m_k\ge n_k$, graphs
$G_k\in\mathcal G_{m_k}\subseteq\mathcal G_{m_k,k}$ and activities
$\lambda_k$ there with $C(G_k,\lambda_k)>k$. A convergent activity
subsequence would retain every fixed graph condition and yield the
vanishing quotient just ruled out. This gives one $C_\Delta$ for the
whole event, uniformly in the activity.

For any nonnegative density $h$ of mean one, write $P_i$
for conditional expectation off $i$, so $P=n^{-1}\sum_i P_i$.
By reversibility the updated density is $Ph$. Convexity and the
entropy chain rule give
\begin{align*}
 \Ent_\mu h-\Ent_\mu Ph
 &\ge n^{-1}\sum_i \mu[\Ent_i h]
 \ge n^{-1}\sum_i \mu[\Var_i\sqrt h]\\
 &=D(\sqrt h)/(n(1+\lambda))
 \ge\Ent_\mu h/(C_\Delta n(1+\lambda)).
\end{align*}
Here the one-site entropy dominates the variance of the square
root since $x\log(x/y)-x+y\ge(\sqrt x-\sqrt y)^2$.
For clarity, fix the configuration $Y$ off $i$. A blocked fiber
contributes zero. Otherwise, writing $p_i=\lambda/(1+\lambda)$
and $u=\sqrt h$, the variance and birth cost on this fiber satisfy
\[
 \Var_i u=p_i(1-p_i)(u(Y+i)-u(Y))^2,\quad
 P_i[\lambda\one_{\{i\in V_X\}}(\nabla_i u)^2]
   =\lambda(1-p_i)(u(Y+i)-u(Y))^2 .
\]
The second is $(1+\lambda)$ times the first since $p_i=\lambda/(1+\lambda)$. Averaging over the
exterior and the uniform site thus gives the discrete Dirichlet form
$\mathcal E_P(u,u)=\langle u,(I-P)u\rangle_\mu=D(u)/(n(1+\lambda))$.
The initial relative entropy of any point mass is at most
$n\log((1+\lambda)/\min(1,\lambda))$. Iteration and Pinsker's inequality
give the asserted time. The same computation gives approximate
tensorization of entropy on this measure. Finally the test function
$X_i$ for any fixed site shows that the heat-bath spectral gap is
at most $1/n$ by total variance. Its matching lower bound was
proved in Theorem~\ref{thm:gapfull}.

For $0<\lambda<1/(2\Delta)$ use common update sites and coins.
For configurations differing at one site, that discrepancy
disappears on updating the site and a new discrepancy is possible only
at a neighbor with a successful coin. Thus the expected Hamming
distance is at most $1-(1-\Delta\lambda/(1+\lambda))/n\le1-1/(2n)$.
The Hamming distance is a path metric on independent sets by
deleting before inserting. Gluing couplings along a shortest path
gives the same contraction factor for every pair. Iterate from a
point and stationarity to obtain distance at most $ne^{-t/(2n)}$.
This also bounds the gap below by $1/(2n)$ in this small-activity
case: applying the contraction to a nonconstant eigenfunction
contracts its Hamming Lipschitz seminorm.

\smallskip\noindent\emph{Matching time lower bound.}
Hayes and Sinclair~\cite[Theorem~1.1]{hs} give a general
single-site lower bound. We include an argument uniform even as $\lambda$ tends to
zero. Set $t=\lfloor n\log n/(100\Delta)\rfloor$.
If $\lambda<n^{-1/8}$, start from an independent set of size at
least $n/(\Delta+1)$ obtained greedily. The number of its unvisited
sites has mean at least $n(1-1/n)^t/(\Delta+1)$ and variance at most
its mean by negative pairwise correlation. It lower bounds the
particle count. The stationary expected count is at most $n^{7/8}$,
so Chebyshev's and Markov's inequalities separate the two laws
with distance $1-o(1)$.

Otherwise let $Y_i$ be the centered coordinate indicators.
Conditioning off a closed neighborhood gives
$\Var_\mu Y_i\ge\lambda/[(1+\Lambda)(\Lambda+(1+\Lambda)^\Delta)]
\ge c_\Delta n^{-1/8}$. Each has Rayleigh quotient at most $1/n$
for $I-P$. Jensen's inequality for the nonnegative spectrum gives
\[
 \sum_i \langle Y_i,P^tY_i\rangle_\mu
 \ge (1-1/n)^t\sum_i\Var_\mu Y_i .
\]
Averaging over the initial state shows that for some $x$, the
observable $F=\sum_i Y_i(x)Y_i$ has time-$t$ mean from $x$ at least
$c_\Delta n^{7/8}(1-1/n)^t$. It has stationary mean zero and variance
$O_\Delta(n)$ by the gap bound, since each update changes it by at most one.
Its variance at time $t$ from $x$ is at most $4t e^{2\Delta t/n}$.
Indeed the common update coupling increases expected Hamming distance
by a factor at most $1+\Delta/n$, so $P^jF$ has Lipschitz constant at
most $e^{\Delta j/n}$. Put $M_j=P^{t-j}F(X_j)$. Given the past,
$X_j$ differs from $X_{j-1}$ at most at one site, so $M_j$ lies
within $e^{\Delta t/n}$ of $P^{t-j}F(X_{j-1})$. Its conditional mean
$M_{j-1}$ lies in the same interval. Orthogonality of the martingale
increments thus gives $\Var_x F(X_t)\le\sum_{j=1}^t4e^{2\Delta t/n}$.
Both variances are little-oh of the squared

mean difference. Testing at the midpoint proves the same separation.
Finally a second eigenfunction started at its largest absolute value
gives worst-case distance at least $(1-1/n)^u/2$ at time $u$.
Combining these lower bounds yields $\Omega_\Delta(n\log(n/\varepsilon))$
uniformly for $0<\varepsilon\le1/2$.
\end{proof}

\section{The gap exponent from the two stationary points}\label{sec:barrier}
The upper bound in this section uses the local compactness of
one-forms, without logarithmic Sobolev inequalities on the slow side.
Its main point is to distinguish the law seen by the squared
eigenfunction from the law seen by its squared differences.
The latter cannot charge the homogeneous tree state when the gap
vanishes.

Use $0\le b\le b_{\max}=\log(1.05)$, $\lambda=e^b$, and write
$\gamma_n(b)$ for the gap of the birth-and-death generator $-\cL$.
The discrete gap is $\gamma_n(b)/(n(1+e^b))$.
Use $c$ of Theorem~\ref{th:critical-rigidity}, decreasing it if
necessary so that $c<0.01$, and, for a target $b\in[0,b_{\max}]$, set
\[
 \delta=\begin{cases}
 \Delta^{-0.2405},& b\le5\ell/L,\\
 \Delta^{-2c},& b>5\ell/L .
 \end{cases}
\]
For each target we hold this choice fixed on the whole integration
interval from zero to the target.
Take $\Delta$ so large that $b_{\max}+\delta<0.049$ and $\delta<b_\star$. All graph sequences below satisfy the graph conditions in
Appendix~\ref{sec:bridge}, including the events for
Lemma~\ref{lem:critical-profile}, and the profile estimate of
Theorem~\ref{th:profile} and Lemma~\ref{fine:layer}. None of this requires empirical rigidity
on the slow side.

\subsection{Integrating only where the gap vanishes}\label{r:response}
\begin{prop}[Response of reversible forms]\label{r:ode}
On finite connected networks of at least two vertices with positive vertex masses $m_b$
and positive undirected edge conductances $c_b$ on fixed supports,
let $\gamma_n$ be the minimum of
$\sum_{xy}c_b(xy)(f_x-f_y)^2/\min_z\sum_x m_b(x)(f_x-z)^2$
over nonconstant functions (each edge once).
On a fixed interval $[0,B]$ assume both families are $C^1$ with
absolute log derivatives at most $C N$, $N\to\infty$.
For any minimizer let $\rho,\sigma$ be the probability weights
of the denominator and numerator summands, respectively, at the optimal center.
Put
\[
 R_n=N^{-1}\big(\rho(\partial_b\log m_b)-\sigma(\partial_b\log c_b)\big).
\]
Suppose $[\log(1/\gamma_n(0))]_+=o(N)$ and for almost every fixed $b$
every subsequence with $\gamma_n(b)\to0$ and every choice of minimizers
has $\limsup R_n\le w(b)$ with $w\ge0$ integrable. Then uniformly
\[
 N^{-1}[\log(1/\gamma_n(b))]_+\le\int_0^b w(t)\,\dd t+o(1).
\]
\end{prop}
\begin{proof}
Comparing weights, including minimization over centers, makes
$J=N^{-1}\log(1/\gamma_n)$ $2C$-Lipschitz. At differentiability
points $J'=R_n$ for every minimizer by contact from below with
the log inverse quotient at the fixed function. The center term
vanishes by centering. This includes multiple eigenvalues.
Let $P=(J-N^{-1/2})_+$. Almost everywhere simultaneously for all
$n$, $P'=J'\one_{\{J>N^{-1/2}\}}$. Whenever this indicator is one,
$\gamma_n<e^{-\sqrt N}$. Thus $(P'-w)_+\to0$ almost everywhere.
Its integral tends to zero by domination by $2C$, proving the result
on all initial subintervals.
\end{proof}

Apply this to the unnormalized masses $e^{b|X|}$ and conductances
$e^{b(|X|+1)}$ on insertions from $X$. For bounded $b\ge0$,
$\gamma_n=n(1+\lambda)\operatorname{gap}(\Pgd)$, and for a
mean-zero unit eigenfunction put $\omega=\nabla f/\sqrt{\gamma_n}$.
Projecting each edge to its lower end gives
\[
 \rho=f^2\mu,\qquad \sigma=Q_\omega\mu,\qquad
 NR_n=\E_\rho|X|-\E_\sigma|X|-1 .
\]
Here $E(\omega)=1$, $K(\omega)=\gamma_n\le1+\lambda$ by a
single-spin test and \eqref{df:hodge}. Hence $H(\omega)\le\Delta\lambda$
by $2|uv|\le u^2+v^2$ in the adjacency term. We have
$D(|f|)\le\gamma_n$ and
$D(\sqrt{Q_\omega})\le H(\omega)+(\Delta+1)\lambda$ by the
reverse triangle inequality on the vector of weighted coordinates.
Surviving entries cost $H$ and an entry can be lost at only its
closed neighborhood. This uses only algebra for $\lambda>1.05$.
Thus by Appendix~\ref{m:rig} every limiting distribution of empirical
laws under either tilt is supported on empirical Gibbs laws. Their
scaled root occupancies average to the corresponding limits of
$\E |X|/N$ by bounded continuity at fixed degree.

On every sequence in the graph events of Theorem~\ref{thm:gapfull}
the initial gap condition holds at $b=0$. The same uniform upper
estimate applies to $N^{-1}\log(1/\operatorname{gap}(\Pgd))$ and
$N^{-1}\log\tm(\Pgd)$ up to $o_n(1)$: the clock costs $O(\log n)$
in the logarithm and so does mixing by $L^2$ contraction, since the
heat bath is an average of projections and
$\mu_{\min}\ge(1+e^B)^{-n}$. Deterministic conclusions on every
sequence in the indicated events are uniform there by contradiction.
\subsection{A localization in the space of empirical laws}
Let $\mathcal P_X$ denote the empirical spin law of $X$ as in
Appendix~\ref{m:rig}. Give this compact space of laws
a metric of the form
$\mathfrak d(P,Q)=\sum_l w_l |P C_l-Q C_l|$,
where $C_l$ enumerate all cylinder events, of radii $r_l$, and the
positive weights satisfy $\sum_l w_l |B_{r_l}^{\rm tree}|<\infty$.
A change of one spin changes this metric by at most $C_\Delta/n$.

\begin{lem}[Exclusion of homogeneous gradient mass]\label{ba:exclude}
Let $b_n\to b$ in the indicated interval and
$\gamma_n(b_n)\to0$. Take any real gap eigenfunction $f$ with
$\mu f=0$, $\mu f^2=1$ at $b_n$, and put
$\omega =\nabla f/\sqrt{\gamma_n(b_n)}$. Form the two probability laws
\[
             \rho=f^2\mu,\qquad \sigma=Q_\omega \mu .
\]
Under either law every distributional limit of $\mathcal P_X$
is supported on empirical Gibbs laws at $e^b$.
Under $\sigma$ the probability assigned by such a limit
to the homogeneous Markov law is zero.
\end{lem}
\begin{proof}
The first assertion follows from the energy estimates in
Section~\ref{r:response}, valid also along convergent activities.
Suppose a limit for $\sigma$ has an atom of mass $p>0$ at the
homogeneous law $\pi$. Multiply $\omega $ by
$\chi(X)=(1-\mathfrak d(\mathcal P_X,\pi)/r_n)_+$.
By weak convergence we can decrease $r_n$ to zero so slowly that
$\sigma(\chi^2)\ge p/2$ and $nr_n^2\to\infty$.
For example, first fix a positive radius, use convergence of the
bounded continuous square cutoff, then diagonalize.
With $K(u,v)$ the polarized form,
\[
 K(\chi \omega )-K(\omega ,\chi^2\omega )=
 \E_\mu\sum_{i\in V_X,\ j\in V_X\setminus N[i]}
 \lambda^2 \omega _i(X)\omega _i(X+j)(\chi(X+j)-\chi(X))^2 .
\]
Indeed the coordinate interactions have identical scalar multipliers.
The right side is $O_\Delta(1/(nr_n^2))$ by $2|uv|\le u^2+v^2$
and detailed balance. Moreover
$K(\omega ,\chi^2\omega )=\gamma_n(b_n) E(\chi \omega )$:
the curl of $\omega $ vanishes and $\nabla\nabla^*\omega =\gamma_n(b_n)\omega $.
Consequently after normalization $h=\chi \omega /\sqrt{E(\chi \omega )}$
has $K(h)=o(1)$, $H(h)=O_\Delta(1)$, whence its envelope has bounded
energy and its angular energy is bounded as well. Its envelope
square now samples empirical laws converging to $\pi$.
The second version of Proposition~\ref{br:compact}, with
$k_n=\infty$, gives a contradiction. The cutoff need not preserve
the gradient subspace.
\end{proof}

\subsection{Geometry of the derivative}
For $0\le b\le 0.049$ put
\[
 \mathcal B_\Delta(b)=\int_0^{0.09}[-g(x,b)]_+\,\dd x,
 \quad
 g(x,b)=L-\log x+b-x-s h(b-x).
\]
This is zero up to $b_\star$. Beyond $b_\star$ the negative set in
$(0,0.15]$ is exactly $(x_-(b),x_+(b))\subset(0,0.09)$.
In fact $g_x<0$ up to $1/L$, $g_{xx}\asymp L^2$ on
$[1/L,4/L]$, and $g_x>0$ from $4/L$ through $0.15$ since
$h'(b-x)>0.24$ there. Also $g(0.09,b)=\Omega(L)$
and $g_b\le-L/3$ on this whole domain for large $\Delta$.
The minimum thus crosses zero once. By \eqref{eq:profile}
\[
 \mathcal B_\Delta(b)=F_1(x_-,b)-F_1(x_+,b),\qquad
 \mathcal B_\Delta'(b)=\log(x_+/x_-)=:W(b)
 \quad (b>b_\star).
\]
Indeed $\partial_b F_1(x,b)=x+s h(b-x)-s h(b)$,
and at a stationary point $x+s h(b-x)=L+b-\log x$.
Set $W=0$ for $b\le b_\star$. Continuity at the turning point
follows by coalescence of the two roots. The interval expands with
$b$, so $W$ is nondecreasing, and $W=O(L)$ by the root equation.

Uniformly for $0<v\le 0.01/L$ we have
\begin{equation}\label{ba:power}
 W(b_\star+v)\asymp\sqrt{Lv},\qquad
 \mathcal B_\Delta(b_\star+v)\asymp\sqrt L\,v^{3/2}.
\end{equation}
Indeed the endpoint values of $g$ at $b_\star$ tend respectively to
$\log 2-1/2$ and $1-\log 2$ by comparison to the value at $2/L$,
so both roots stay in $[1/L,4/L]$. At either root $x$,
$g(x,b_\star)\asymp Lv$ by the derivative in $b$.
The curvature estimate at $b_\star$ gives distance
$\asymp\sqrt{v/L}$ from the minimizing point on each side.
Integrate $W$ for the second assertion.
More precisely, along $Lv\to0$,
\begin{equation}\label{ba:asymp}
  W(b_\star+v)=(2+o_\Delta(1))\sqrt{Lv},\qquad
  \mathcal B_\Delta(b_\star+v)=(4/3+o_\Delta(1))\sqrt L\,v^{3/2}.
\end{equation}
On the intervening intervals $g_{xx}\sim L^2/4$ and
$-g_b\sim L/2$ uniformly, as the minimizer is
$(2+o_\Delta(1))/L$. This gives the stated coefficients by Taylor's
formula and integration.

\subsection{Integrating a spectral derivative}
\begin{thm}[Barrier bounds]\label{ba:rate}
With high probability, simultaneously for $0\le b\le b_{\max}$,
each of
\[
  U_n(b)=N^{-1}\log \tm(\Pgd(e^b),1/4),\qquad
  V_n(b)=N^{-1}\log(1/\operatorname{gap}(\Pgd(e^b)))
\]
lies between
\begin{align*}
 &\mathcal B_\Delta(b)-C \Delta^{-0.302}-o_n(1),\\
 &\mathcal B_\Delta(b+\delta)+3\delta(b-b_\star+\delta)_++o_n(1).
\end{align*}
Here $o_n(1)$ is uniform at each fixed $\Delta$.
In particular on $b_\star+\Delta^{-0.24}\le b\le b_{\max}$ both quantities
equal $(1+o_\Delta(1))\mathcal B_\Delta(b)+o_n(1)$ uniformly.
\end{thm}
\begin{proof}
Apply Proposition~\ref{r:ode} on each of $[0,5\ell/L]$ and
$[0,b_{\max}]$ with its fixed shift. For any fixed running $b$
and any subsequence with $\gamma_n(b)\to0$ take weak limits under
both tilts. Lemma~\ref{ba:exclude} applies. For every
nonhomogeneous component use Theorem~\ref{th:refine} (writing $x=M$)
on the shorter range or Lemma~\ref{lem:critical-profile} on the full
range. These give
$g(x,b)\le\delta$ and scaled occupation $L+b-\log x\pm\delta$
at the limiting parameter. Hence $g(x,b+\delta)<0$ and all these
occupations lie between
$L+b-\log x_+(b+\delta)-\delta$ and
$L+b-\log x_-(b+\delta)+\delta$. A homogeneous component
can occur only under $\rho$. For this Markov law the branches are independent given
the state at their parent, so its common marginal satisfies
$z(p_0)=\Delta\phi(p_0,p_0)$ directly. If $p_0$ satisfied
$\Delta p_0>L$, then \eqref{cr:bp} and
$\phi(p_0,p_0)\ge p_0$ would give
\[
 \Delta p_0\le\log\frac{\lambda(1-p_0)}{p_0}
 <L+\log(1.05/L)<L,
\]
a contradiction. Since $b\ge0$ and $x_-(b+\delta)<0.09<1$,
the upper endpoint exceeds $L$. The limiting difference is at most
$W(b+\delta)+2\delta$. For $b+\delta\le b_\star$
no such subsequence exists since the gradient law must have a
nonhomogeneous component. Thus we can use
$w(b)=W(b+\delta)+3\delta\one_{\{b+\delta>b_\star\}}$.
Its integral is the claimed upper endpoint because
$\mathcal B_\Delta(\delta)=0$.
For $b>b_\star$ take an independent $m_0$-set $S$ and the region
$|X\setminus S|\le\lfloor x_+ N\rfloor$. Its mass is exponentially
small by the partition function bound in Appendix~\ref{sec:overlap}:
the numerator is at most
$(2.05)^{m_0}\sum_{j\le 0.09 N}\binom nj1.05^j=\exp(O(NL))$.
The relative one-step flow is bounded by the last layer divided by
the layer at $\lfloor x_-N\rfloor$. By Theorem~\ref{th:profile}
this is at most
$\exp\{N[-\mathcal B_\Delta(b)+O(\Delta^{-0.302})+o_n(1)]\}$,
with uniform rounding by continuity on a compact interval.
Test the indicator in the Rayleigh quotient and start the
chain from stationarity conditioned on the region. A union bound
on exits and convexity of total variation give both lower bounds.
When the lower estimate is negative it is automatic.

For $0<v=b-b_\star\le \Delta^{-1/10}$ we have a second lower estimate
$\mathcal B_\Delta(b)-C\zeta-o_n(1)$, where $\zeta=(\Delta L)^{-1/2}$.
Indeed $b\le b_\star+\Delta^{-1/10}$ and both stationary points belong
to $[1/L,4/L]$ for large $\Delta$ by \eqref{ba:power} and its proof.
Use an $m_1$-set instead of an $m_0$-set in the last cut, and
Lemma~\ref{fine:layer} at both radii. The same estimate for its
stationary mass holds since $m_1=O(NL)$.

For $\Delta^{-0.24}\le v\le 0.005/L$ the target is below $5\ell/L$
for large $\Delta$. The upper shift costs a relative $O(\delta/v)$
by \eqref{ba:power}, including the additive term
$3\delta(v+\delta)$. This tends to zero since
$\delta=\Delta^{-0.2405}$. For the lower bound,
\[
 \frac{\zeta}{\sqrt L\,v^{3/2}}\le \Delta^{-0.14}/L
 \quad (v\ge \Delta^{-0.24}),\qquad
 \frac{\Delta^{-0.302}}{\sqrt L\,v^{3/2}}\le \Delta^{-0.152}/\sqrt L
 \quad(v\ge \Delta^{-1/10}).
\]
Use the first error up to $\Delta^{-1/10}$ and the second above it.
For $v\ge 0.005/L$ the barrier is at least a constant times $1/L$
and either shift costs $O(L\delta)$, which suffices.
This proves the relative estimate.
\end{proof}

Part 2 of Theorem~\ref{main:slow} now follows from
Theorem~\ref{ba:rate} and \eqref{ba:asymp}.

\section{The leading exponential rate at fixed activity}\label{sec:critical-rate}
Retain $L=\log \Delta$, $\ell=\log L$, $N=n/\Delta$, $s$ and $m_0$ from
Appendix~\ref{sec:overlap}. Put $\theta=\lambda/(1+\lambda)$, $b=\log\lambda$
and $I_\lambda=2\log((1+\lambda)/2)-\log\lambda$.
\begin{thm}[Uniform bounds on compact intervals]\label{thm:critical-rate}
Fix $B>1$. For all sufficiently large fixed $\Delta$, with high probability,
simultaneously for $1\le\lambda\le B$,
\[
 \max\left\{
 \left|\frac{\log\tm(\Pgd(\lambda),1/4)}{N}-L I_\lambda\right|,
 \left|\frac{\log(1/\operatorname{gap}(\Pgd(\lambda)))}{N}-L I_\lambda\right|
 \right\}\le C_B(1+b\ell).
\]
In particular the coefficient of $n\log \Delta/\Delta$ is $I_\lambda+o_\Delta(1)$
for every fixed $\lambda>1$. For any such $\lambda$ and any
$0<r<I_\lambda$, at time $\lceil e^{r n\log\Delta/\Delta}\rceil$ every maximum
independent start has distance at least $1-e^{-\Omega_{\lambda,r}(NL)}$
for all sufficiently large fixed $\Delta$, with high probability.
\end{thm}
We use the response formula. Only the gap at
one from Theorem~\ref{thm:gapfull} is needed to start integration.
Its restricted proof in Appendix~\ref{app:transfer} needs neither
the refined estimate in Appendix~\ref{app:refinement} nor the
localization in Appendix~\ref{sec:barrier}. Above one, tree Gibbs limits need not agree.
The key estimate controls the width of their possible occupancies.

\subsection{Occupancies under the empirical constraint}
Write $A=A_G$ for adjacency, or neighbor summation on the tree, and
$\av{x}$ for vertex average or root expectation.
\begin{lem}\label{lem:critical-band}
Fix $B>1$. For sufficiently large fixed $\Delta$ there are graph events
of probability tending to one on which every empirical Gibbs limit
at any $1\le\lambda\le B$ has root occupancy $p_{\rm av}$ satisfying
\[
 L-O_B(\ell)\le \Delta p_{\rm av}\le 2\theta L+O_B(\ell).
\]
\end{lem}

We prove this uniform estimate before using it. It permits a homogeneous component under either
tilt, at the cost of a wider occupancy interval.

Use the notation of Lemma~\ref{lem:critical-band} and
$\theta=\lambda/(1+\lambda)$.

\begin{proof}[Proof of Lemma~\ref{lem:critical-band}]
Let $p_i$ be the occupation probability given the occupation tail.
The tree identities needed here are
\[
 0<\lambda/(\lambda+(1+\lambda)^\Delta)\le p_i\le\theta,\qquad
 z_i:=\log\frac{\lambda(1-p_i)}{p_i}
 =\sum_{j\sim i}-\log(1-p_j/(1-p_i))\ge (Ap)_i.
\]
These are \eqref{cr:bp} and its immediate consequence. The proof
and finite local approximation in Appendix~\ref{m:rig} work unchanged
for $1\le\lambda\le B$, since joint vacancy at an edge is at least
$(1+B)^{-2}$. We use no rigidity conclusion in this range.
We use $\Delta\av{p}\le 2L$ from the independence-number bound
of Appendix~\ref{sec:overlap}.

Here are the graph tests, all simultaneous on one event. We provide
details to track the error as $\Delta$ increases. For $t=L^{-4}$
and $0\le x,y\le a$ we use
\begin{equation}\label{rate:cut}
 |\av{xAy}-\Delta\av{x}\av{y}|
 \le t \Delta\av{x}\av{y}+C(L/t)a(\av{x}+\av{y}).
\end{equation}
This is \eqref{cr:weighted} with $M=a$. Its graph event is independent
of the activity.

The next test counts sparse induced subgraphs. For every set with
$uN$ vertices and $vN$ unoriented internal edges, $0\le u\le 8L$,
\begin{equation}\label{rate:thin}
 u\le 2L+C\ell(1+v)/L.
\end{equation}
Only $u\ge 2L$ needs proof. In the two-color version of the slot
experiment the internal-edge count before conditioning is binomial
of mean $Nu^2/2$. For $v\le u^2/2$, the expected count of such sets
is bounded by a polynomial in $n$ times
\[
 \exp N\left[u\log(e\Delta/u)-u^2/2+
 v\log(eu^2/(2v))\right],
\]
using a binomial lower tail, with the last term zero at $v=0$.
The first two terms sum to at most $-L(u-2L)$, the last is
$O(\ell)(1+v)$. The inequality follows by summing over the
polynomial number of possible counts with a sufficiently large $C$.
For $v>u^2/2$ it holds automatically.

Finally, for ${\mathcal H}$ of size at most $5NL^{11}$ and $0\le \psi_i\le B/(1+B)$
supported on ${\mathcal H}$, put $a_0=\Delta\av{\psi}\le 3L$ and
\[
 R_i=\one_{\{i\notin {\mathcal H}\}}\prod_{j\sim i}(1-\psi_j).
\]
Then
\begin{equation}\label{rate:R}
 \av R\le 2e^{-a_0}+L^{15}/\Delta,\qquad
 \av R\ge \tfrac12 e^{-a_0}\quad (a_0\le L-17\ell).
\end{equation}
To check this uniformly, first round weights down at mesh $\Delta^{-3}$.
By \eqref{rate:cut} the number of stubs internally paired in ${\mathcal H}$
is $O(N L^{22})$. Expose the internal pairs, including the condition
that all remaining ${\mathcal H}$ stubs must pair externally. On every exposure
satisfying this count, assign the colors (rounded weights) of the
remaining ${\mathcal H}$ stubs uniformly without replacement to outside slots.
Equivalently use independent colors, including a blank of weight zero,
at the prescribed proportions, conditioning their totals at polynomial
cost for fixed $\Delta$. Before conditioning the products are independent
on exterior vertices, with common mean
\[
 (1-\bar \psi)^\Delta=\exp(-a_0+o_\Delta(1)),
 \quad
 \bar \psi=\frac{\text{sum of colors on remaining }{\mathcal H}\text{ stubs}}
                  {\Delta(n-|{\mathcal H}|)}.
\]
Indeed $\Delta\bar \psi=a_0+O(L^{22}/\Delta)$; this also accounts for rounding.
For the upper bound in \eqref{rate:R} a Chernoff bound with deviation
half the mean plus $NL^{15}/2$ on the sum costs at most
$\exp(-cNL^{15})$. In the lower-bound regime the mean sum is at
least $(1-o_\Delta(1))NL^{17}$, so a relative deviation of one third is
also negligible. These bounds beat the $\exp(O(NL^{12}))$ choices
of supports and colors. We apply them after averaging over exposures,
charging any excessive internal count once to failure of
\eqref{rate:cut}. Undoing rounding costs a multiplicative factor
$\exp(O_B(\Delta^{-2}))$. All tests transfer to simple graphs at fixed $\Delta$.

Now choose a nonatom $\tau\in[L^{-10}/2,L^{-10}]$ for the root law
of $p$, and put ${\mathcal H}=\{p>\tau\}$, $\psi=p\one_{\mathcal H}$, $q=p-\psi$,
$W_{\mathcal H}=\Delta\av{\psi}$, $M=\Delta\av{q}$. Thus $\av{\one_{\mathcal H}}\le4L^{11}/\Delta$.
On ${\mathcal H}$, $z_i\le C_B\ell$. We first prove
\begin{equation}\label{rate:h}
 W_{\mathcal H}\le 2\theta L+O_B(\ell/L).
\end{equation}
Independently retain high sites with probabilities
$r_i=(\psi_i/\theta)(1+c\min(z_i,1))$, say $c=1/(2(1+B))$. Set $r_i=0$ off ${\mathcal H}$, including
at sites marked zero for nontree balls in finite approximations.
Indeed $\theta/p_i-1=(e^{z_i}-1)/(1+\lambda)$, so these are
probabilities. In the finite approximants the normalized vertex
and edge counts converge to $u=\Delta\av r$ and $v=\Delta\av{rAr}/2$:
conditionally on the vertex data the auxiliary sampling has
variances $O_\Delta(n)$ in raw counts by bounded degree. Thus we can
apply \eqref{rate:thin} since $u\le 6L$. Put $a=u-W_{\mathcal H}/\theta$.
Since $r\le 3\psi$ and $A\psi\le z$ on ${\mathcal H}$,
\[
 v\le (9\Delta/2)\av{\psi z}\le C_B\ell\, a .
\]
Inserting this in \eqref{rate:thin} and absorbing
$O_B(\ell^2/L)a$ proves \eqref{rate:h}. The excess in the sampling
probabilities pays for residual edges among the high sites.

On the remaining sites the tree identities give
\[
 \log(\lambda R_i/q_i)=(Aq)_i+\xi_i,\qquad
 0\le\xi_i\le C_B L^{-10}(\ell+(Aq)_i).
\]
In fact the cost of changing the first argument in
$-\log(1-t/(1-s))$ from zero to $p_i$ is $O_B(p_i t)$,
and $p_i z_i=O_B(L^{-10}\ell)$ for $p_i\le\tau$.
Replacing $-\log(1-q_j)$ by $q_j$ costs $O(\tau q_j)$.
All bounds in \eqref{rate:R} hold for this field, with the lower
bound used only at $W_{\mathcal H}\le L-18\ell$ to allow passage to the limit.

For $M\ge1$, use Jensen with weights $q/\av{q}$ and apply
\eqref{rate:cut} to $q,q$. This gives
\[
 M-o_\Delta(1)\le \frac{\av{qAq}}{\av{q}}
 \le \log(\lambda \Delta\av R/M)\le (L-W_{\mathcal H})_++O_B(\ell).
\]
The last upper bound on $M$ also holds when $M<1$.
Consequently $W_{\mathcal H}+M\le \max(L,W_{\mathcal H})+O_B(\ell)$.
For the reverse bound we need only treat $W_{\mathcal H}\le L-18\ell$.
Here $M>0$ by positivity off ${\mathcal H}$, and the vector
$x=(L/\Delta)R/\av R$ has maximum at most $2L^{-17}$.
Jensen with weights $R/\av R$ and \eqref{rate:cut} on $x,q$ give
\[
 L-W_{\mathcal H}-O_B(\ell)\le\log(\lambda \Delta\av R/M)
 \le\frac{\av{R(Aq+\xi)}}{\av R}\le M+o_\Delta(1).
\]
Both uses of \eqref{rate:cut} have error $O(L^{-3})$ after
division by the first vector's mean, by $W_{\mathcal H},M\le 2L$ and
the displayed ceilings. Combining with \eqref{rate:h} and
$\theta\ge1/2$ proves the lemma.
\end{proof}

\subsection{The two changes of density}
\begin{proof}[Proof of Theorem~\ref{thm:critical-rate}]
Intersect the graph events for the anchors and layer counts, the
occupancy band, local tree convergence and the gap at one. Apply
Proposition~\ref{r:ode} on $[0,\log B]$. By Lemma~\ref{lem:critical-band}
every limiting component under either tilt has scaled mean in
$[L-O_B(\ell),2\theta L+O_B(\ell)]$. Consequently we may use
$w(b)=L(2\theta-1)+C_B\ell$ for sufficiently large $C_B$.
Its integral to $b$ equals $LI_{e^b}+C_B b\ell$.
\smallskip\noindent\emph{Matching lower bound.}
Use $\mathcal A=\{X:|X\setminus S|\le j\}$ for any independent
$m_0$-set $S$ of Appendix~\ref{sec:overlap}, with $j=\lfloor bN\rfloor$.
Set $a=j/N$. With $\sigma=0$, $e^{bj}H_j=(1+\lambda)^{m_0} W^0_j$.
The first inequality of \eqref{r:first} multiplied by $e^{bj}$
holds coefficientwise for $j\le N\log B$, by fixing $|T|=t$
for the coefficient of $\lambda^{j+t}$. Apply Markov with
factor $e^{N/4}$ to each coefficient of the sum over anchors and
take a union bound over $j,t$. Sum with positive weights. This
works simultaneously at every positive activity. The anchor
error is uniform since $|\log((1+e^{b-a})/(1+e^b))|\le a$,
and the remaining slack absorbs it for large $\Delta$ and then $n$.
Thus for all the indicated $j,S,\lambda$,
\[
 N^{-1}\log W^0_j(S,\lambda)\le F_0(j/N,b)+1 .
\]
Specializing to $j=\lfloor bN\rfloor$ gives
$N^{-1}\log W^0_j(S,\lambda)\le -LI_\lambda + C_B(1+b\ell)$.
Here $b\log b=0$ at zero. Indeed rounding $b$ to $j/N$ in the first argument costs $o_n(1)$
by uniform continuity of $F_0$ on $[0,\log B]^2$ at fixed $\Delta$
(the term $a\log a$ extends continuously to zero), and
\[
 F_0(b,b)=-LI_\lambda+(2L-s)\log((1+\lambda)/2)
                   +b(1+b-\log b).
\]
The original stationary mass of $\mathcal A$ is at most
$e^{-\Omega_B(NL^2)}$ by the partition lower bound of
Appendix~\ref{sec:overlap}, since its unnormalized mass is at most
$(1+B)^{m_0}\sum_{i\le j}\binom ni B^i=\exp(O_B(NL))$.
After division by $(1+\lambda)^{m_0}$, subsets of $S$ contribute one, hence the relative departure mass is at most $W_j^0$.
The indicator test bounds the gap by $2W_j^0$. The stationary
union bound from equilibrium conditioned on $\mathcal A$ gives
worst-case distance at time $t$ at least $1-\mu(\mathcal A)-tW_j^0$,
giving the claimed time lower bound as well.

Finally fix $\lambda>1$. Every maximum start $X_0$ contains an
$m_0$-set $S$. By Appendix~\ref{sec:overlap}, $D_0=X_0\setminus S$ satisfies
\[
 |D_0|\le\lceil(s+\Delta^{-0.33}/2)N\rceil-\lfloor(s-\Delta^{-0.33})N\rfloor
 \le\tfrac32\Delta^{-0.33}N+2\le 2\Delta^{-0.33}N .
\]
Since $b>0$ is fixed, choose $\Delta$ with $2\Delta^{-0.33}<b$,
then $n$ large. Thus $|D_0|\le j=\lfloor bN\rfloor$.
This comparison uses the fixed-activity exit radius $b$ in place of the
stationary points of the near-critical profile.

Apply Lemma~\ref{lem:relax}. In the relaxation the vertices
of $D_0$ are isolated. Start the relaxed chain in equilibrium
conditioned on $\mathcal A$ and inclusion of $D_0$. The weight of
this conditioning event divided by $(1+\lambda)^{m_0}$ is at least
$\lambda^{|D_0|}\ge1$ by adjoining $D_0$ to subsets of $S$.
The order of that lemma on all bits is valid at time zero and
persists. Thus the probability that the original chain exits by time
$t$ is at most $tW_j^0$ by the same stationary union bound on the
relaxed chain. This proves the deterministic-start assertion.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{intro:fixed}]
We have $b_\star-\Delta^{-0.24}>0$ for large $\Delta$, so Theorem~\ref{main:lsi}
includes the entire fast range in Theorem~\ref{intro:fixed}.
For this range the entropy argument in Appendix~\ref{m:entropy}
uses only the restriction of Appendix~\ref{app:transfer} to $\lambda\le1$.
For fixed $\lambda>1$, Theorem~\ref{thm:critical-rate} gives the
error $O_\lambda((1+\ell)/L)$ in the normalized log time and the
claimed estimate from every maximum independent set. The identity
$(1+\lambda)^2-4\lambda=(\lambda-1)^2$ gives $I_\lambda>0$.
\end{proof}

\section{A degree-independent bound on finite forests}\label{app:tree}

We prove the root projection estimate used in \eqref{eq:ef-gap}. The
degree dependence in Lemma~\ref{df:local} would be insufficient there.
We retain the projection onto the root spin in a variance induction.
\begin{lem}\label{lem:finite-forest-gap}
For a hard-core measure $\mu$ on any finite forest with site activities
$0<z_i\le1.05$ there is an absolute $C$ such that
\[
 \Var_\mu f\le C\mathcal D_\mu(f),\qquad
 \mathcal D_\mu(f)=\E_\mu\sum_{i\in X}(f(X)-f(X-i))^2 .
\]
By detailed balance this is the form with birth rates $z_i$ and death
rates one. The bound holds after feasible pinning on the remaining forest.
\end{lem}

\begin{proof}
We prove a stronger inequality by induction on rooted trees. Write
$R(f)=\Var(\E[f\mid X_o])$ for the variance explained by the root.
For $\alpha=1/10$, $c=1/1000$ we claim
\[
 \mathcal D(f)\ge c\Var f+\alpha R(f).
\]
Given root vacancy the child subtrees are independent with their
original activities. Denote this product law by $\Pi$, the child
root probabilities by $q_j$, and the event of their joint vacancy by
$A$. Write $a=\Pi(A)$ and $q=\Pr(X_o=1)$, so $q/a=z_o(1-q)$.
Given root occupancy the law is $\Pi(\cdot\mid A)$, a product of
free grandchild subtrees after deleting the vacant children.
Write $f_0,f_1$ for the root slices. Tensorization of variance
and induction on both products show that the energy off the root
dominates
\[
 c(\Var f-R(f))+(1-q)\alpha S,\qquad
 S=\sum_j\E_{\Pi_{-j}}\Var_{\Pi_j}
          (\E_{\Pi_j}[f_0\mid X_j]).
\]
Here $\Pi_j$ integrates only subtree $j$ with the others fixed.
The root energy is $D_o=q\E_\Pi[(f_1-f_0)^2\mid A]$.

Let $Y$ be the sum of independent Bernoulli bits with probabilities
$q_j$, and $M=\E[\one_{\{Y>0\}}/Y]$ with $0/0=0$. Then
\[
 |\E_\Pi[f_0\mid A]-\E_\Pi f_0|^2\le (M/a) S .
\]
Indeed project $f_0$ onto the child root bits and expand in products of
standardized bits with coefficients $b_J$. By Jensen,
$\sum_J |J| b_J^2\le S$, since summing the squared coefficients
containing $j$ gives the expected variance in bit $j$ after averaging
the other descendants. At joint vacancy the squared basis values
are $\prod_{j\in J}q_j/(1-q_j)$. Weighted Cauchy--Schwarz over
nonempty $J$ gives the estimate, since their sum weighted by
$1/|J|$ equals $M/a$.

Split the root mean difference at $\E_\Pi[f_0\mid A]$. Cauchy--Schwarz
now gives
\[
 R(f)\le (1-q)(1+z_o M/\alpha)\,[D_o+(1-q)\alpha S].
\]
Each $q_j\le 1.05/2.05=:u$. By multiaffinity $\Pr(Y=1)$ is bounded
by its maximum when each probability is zero or $u$. With $k\ge1$
nonzero probabilities this is $ku(1-u)^{k-1}\le u$ since $u\ge1/2$.
Thus $M\le(1+u)/2$ and
$(c+\alpha)(1+1.05 M/\alpha)<1$.
This closes the induction, including a single vertex by empty products.
Tensorize over components. Feasible pinning leaves another forest.
\end{proof}

\section*{Author contributions and verification}

\paragraph{Research direction and scope.}
I chose the open question of Chen et al.~\cite{brchen} as the starting
point for this project. I directed the investigation toward both sides
of the mixing transition. In particular, I wanted to understand how far
rapid mixing extends and which initial configurations can delay mixing
once rapid mixing fails. I chose to focus the paper on single-site
Glauber dynamics on the completed random regular graph and organized
the results around the location of the transition, the exponential
mixing rate above it and the growth of the barrier near its onset.

\paragraph{Formalization and review.}
I coordinated the Lean~4 formalization and the comparison of formal
statements with the manuscript. For an earlier version, proofs
corresponding to all 31 numbered results passed Lean kernel replay.
Some use alternative arguments. The correspondence with this revised
version remains under review. I followed the initial derivations and
understand the overall proof strategy. I have not independently verified
all the later technical arguments.

\paragraph{Use of AI.}
I wrote or substantially revised parts of the final manuscript.
I used OpenAI ChatGPT and Codex for mathematical exploration, literature
searches, drafting and Lean formalization. These tools generated much
of the later proof development and manuscript text.
\end{document}